\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{titlesec}
\titlespacing*{\section}{0pt}{2.0ex plus .5ex minus .2ex}{.8ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .4ex minus .2ex}{.5ex}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}\setlength{\abovedisplayshortskip}{4pt plus 1pt}\setlength{\belowdisplayshortskip}{4pt plus 1pt}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\G}{\mathcal{G}}

\newcommand{\cP}{\mathcal{P}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\He}{\operatorname{He}}

\newcommand{\F}{\mathrm F}

\newcommand{\dd}{\mathrm d}

\newcommand{\opnorm}[1]{\norm{#1}_{\op}}
\newcommand{\fnorm}[1]{\norm{#1}_{\F}}
\newcommand{\smalltitle}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\title{Gaussian Smoothing and Degree-Four\texorpdfstring{\\}{ }Sum-of-Squares Thresholds}
\author{Hossein Esfandiari\\Google Research\\\texttt{esfandiari@google.com}
	\and
	Mohammad Hajiaghayi\\Google Research \& University of Maryland, College Park\\\texttt{hajiagha@umd.edu}}
\date{}
\begin{document}
	\maketitle
\begin{center}
\begin{minipage}{.9\textwidth}
\begin{center}\textbf{Abstract}\end{center}
For a normalized Gaussian orthogonal ensemble matrix of order $n$, how much does degree-four sum of squares improve the spectral upper bound for Boolean quadratic optimization? We prove that the loss from the semicircle edge is $n^{-1/3}$ up to logarithmic factors. The lower bound holds with every affine-square multiplier on the objective, and the upper bound holds even for the expected objective alone. Both estimates hold for either sign of the matrix. They persist after fixed Gaussian smoothing of an arbitrary input law with bounded degree-$D$ low-degree advantage, for $D$ at least the integer part of $\log^2 n$.

The proof connects the width of a spectral interval to the number of directions needed for consistent fourth moments. We construct exact degree-four pseudoexpectations for nearly quadratically many Gaussian affine-plane equations. In the converse, the Boolean identities force the spectral remainder to recover a matrix of quadratic features. Two exchanges of indices bound the resulting correlation. A comparison theorem transfers the required tests with arbitrary square-integrable spectral weights. We also give separate bounds without smoothing and a quantitative tradeoff for adaptive scalar observations of eigenvectors.

\end{minipage}
\end{center}

\section{Introduction}
Let $n$ denote the dimension of the matrices and Boolean vectors in this paper. Semidefinite relaxations make quadratic optimization over the Boolean cube computationally accessible, but their behavior on random instances can be substantially different from their behavior in worst-case approximation. In the Gaussian orthogonal ensemble, the spectral edge provides an immediate upper bound. Determining how much the sum-of-squares hierarchy improves this bound requires understanding the geometry of an entire moment matrix, rather than a single eigenvalue. A second question is whether the same behavior persists for a matrix distribution whose low-degree polynomial advantage over the Gaussian law is merely bounded.

These questions concern different kinds of information. A polynomial test examines a specified function of the entries. A semidefinite program optimizes over a family of feasible moments whose dimension grows with the input. Even a complete description of the eigenvalues does not describe the Boolean constraints: the orientation of the eigenvectors relative to the coordinate cube also matters. A useful comparison theorem must therefore control more than scalar spectral statistics while remaining explicit about the observables it permits.

This paper develops such a comparison and applies it to Boolean sum-of-squares thresholds. The principal conclusion identifies the exponent of the degree-four loss below the spectral edge: the loss is of order $n^{-1/3}$, up to logarithmic factors. Earlier degree-four constructions establish convergence to the spectral value~\cite{kb,mrx}; the bounds here quantify the vanishing gap on both sides. The statement holds both for a normalized Gaussian orthogonal ensemble matrix and after fixed Gaussian smoothing of an arbitrary matrix law satisfying the stated moment comparison. No independence or rotational invariance is assumed for that input law.

The exponent comes from the dimension of the spectral subspace needed to support feasible fourth moments. Up to logarithmic factors, the construction needs the top $\sqrt n$ eigenvectors, and the converse shows why fewer directions cannot carry the required moments. Near the semicircle edge, an interval of width $w$ contains on the order of $nw^{3/2}$ eigenvalues at the relevant scales. Equating this count to $\sqrt n$ gives $w=n^{-1/3}$. The two bounds thus identify the scale of the first correction to the spectral value.

The objective convention is consequential. We require the objective inequality to remain nonnegative after multiplication by every square of an allowed polynomial. At degree four, this includes every square of an affine linear polynomial. A pseudoexpectation with large objective merely in expectation need not satisfy these objective constraints with square multipliers. Our lower-bound construction includes a separate step that establishes them with a quantitative positive-definiteness margin. The upper bound is stronger in the opposite direction: it already applies to the relaxation that constrains only the expected objective.

Three ingredients account for the result. First, Gaussian smoothing extends a moment comparison to matrix polynomials with a controlled number of matrix-power entries, even when their total degree is much larger than the supplied moment degree. A second smoothing step and eigenvalue rigidity extend the comparison to arbitrary square-integrable spectral weights. Second, a polynomial test certifies that Gaussian affine-plane equations admit suitable pseudoexpectations; at degree four, centering and a correction argument permit almost quadratically many equations in the dimension of the auxiliary space. Third, Boolean fourth-moment identities impose an obstruction at the matching cube-root scale. The proof of this obstruction uses commutativity twice, with the second use expressed as invariance under a partial transpose. The relation between index symmetries of pseudoexpectations and partial transpose also appears in the comparison of sum-of-squares and tensor semidefinite relaxations in Barak et al.~\cite[Section~9.3]{bbhksz}.

The resulting comparison also controls a restricted adaptive eigenvector-access model. An observer may inspect the entire spectrum and choose successive scalar measurements of an eigenvector frame based on earlier answers. The restriction is to the total number of scalar observations; the result is not a statement about arbitrary access to a full eigenvector. This distinction is consistent with existing examples separating eigenvalue-based and eigenvector-based tests.

\section{Model and notation}\label{sec:model}
All matrices are real unless stated otherwise. The integer $n$ is the matrix dimension, and limits are taken as $n$ tends to infinity. We write $\|\cdot\|_{\op}$ and $\|\cdot\|_{\F}$ for the operator and Frobenius norms, respectively; $\tr$ denotes the unnormalized trace. The notation $\succeq$ denotes the positive-semidefinite order. An unsubscripted vector norm is Euclidean, and an unsubscripted matrix norm is the operator norm unless a different norm is explicitly declared. We use $\one$ for the indicator of its subscripted condition, and $\lambda_{\max}$ and $\lambda_{\min}$ for the extreme eigenvalues of a symmetric matrix. For a probability law $\mu$ and a real square-integrable function $f$, $\|f\|_{L^2(\mu)}$ is the square root of the expectation of $f^2$ under $\mu$. An index on a declared vector, matrix, or tensor ranges over the corresponding coordinate set; restrictions written on sums or products refine that range. Indices of a polynomial sequence are nonnegative integers unless a different range is stated. An identity matrix has the dimension of the space on which it acts. Constants denoted by $c$ and $C$ are positive and may change from one occurrence to the next; their dependence on fixed parameters is specified in each statement.

Let $W$ be a normalized Gaussian orthogonal ensemble matrix: its upper-triangular entries are independent centered Gaussian variables, with variance $1/n$ off the diagonal and variance $2/n$ on the diagonal. Let $Q$ denote its law. Let $P$ be any law on symmetric matrices of the same dimension, and let $Y$ have law $P$. For a positive integer $D$, let $f$ range over real polynomials in the upper-triangular coordinates of a symmetric matrix. Define the low-degree advantage by
\[
 \chi_D=\sup_{\substack{\deg f\le D\\ \E_Q f=0,\;\E_Q f^2=1}}|\E_P f|.
\]
Centering removes constants and unit variance puts the tests on a common scale. We will repeatedly use the following consequence. For any polynomial $B$ of degree at most $D$,
\[
 |\E_P B-\E_Q B|
 \le \chi_D\|B-\E_Q B\|_{L^2(Q)}
 \le \chi_D\|B\|_{L^2(Q)}.
\]
The first inequality normalizes the centered polynomial, and the second is orthogonal projection off the constants. A polynomial of zero Gaussian variance is constant everywhere because the Gaussian law has full support. If $B$ also uses independent random variables with the same law in both experiments, average over them first. Jensen's inequality bounds the resulting null norm by the joint null norm. In particular, the variance estimate for the joint polynomial need not hold conditional on every auxiliary draw.
We assume that all expectations in this definition exist. For a nonzero scalar $a$, let $P_a,Q_a$ be the images of the two laws under multiplication by $a$. Then $\chi_D(P_a,Q_a)=\chi_D(P,Q)$, since composing a test with the scaling map preserves its degree and transports its centering and normalization under the reference law. The inverse scaling supplies the reverse inclusion. Rescaling $P$ alone generally changes the advantage. For example, if initially $P=Q$, a centered and normalized square of one entry detects any change in its variance once degree two is allowed. Throughout, bounded advantage means a constant bound independent of dimension. It need not tend to zero.

Fix a real correlation $\rho$ strictly between zero and one, take $W$ independent of $Y$, and define the smoothed input
\[
 A=\rho Y+\sqrt{1-\rho^2}\,W.
\]
The reference law $Q$ is invariant under the same operation when $Y$ also has law $Q$, by addition of independent centered Gaussian variables and addition of their variances. Constants involving smoothing may depend on the fixed correlation. Corollary~\ref{cor:rho} isolates the uniformity that follows from the comparison theorem.

Let $r$ be a positive integer, called the relaxation level. Write $x$ for a vector of $n$ real indeterminates, with coordinates $x_1,\ldots,x_n$. The polynomial ring for the Boolean problem is
\[
 \mathbb R[x_1,\ldots,x_n]\big/\langle x_1^2-1,\ldots,x_n^2-1\rangle .
\]
This quotient enforces every Boolean equation before moments are taken. For each subset $S$ of the coordinate index set $\{1,\ldots,n\}$, the monomial with index set $S$ is represented by $x_S$, the product of the variables indexed by $S$, with the empty product interpreted as one. Exponents are reduced modulo two, so multiplication of reduced monomials corresponds to symmetric difference of their index sets. A degree-$2r$ pseudoexpectation is a linear functional $\ell$ on reduced monomials through degree $2r$, normalized at the constant and nonnegative on squares of polynomials of degree at most $r$.

For a real threshold $t$, we require in addition the objective inequality with square multipliers for the quadratic objective. Let $q$ range over real polynomials in the coordinates of $x$. The complete feasibility conditions are
\begin{equation}\label{feas}
 \ell(1)=1,\qquad
 \ell(q^2)\ge0\quad(\deg q\le r),\qquad
 \ell\bigl[(x^\top Ax/n-t)q^2\bigr]\ge0\quad(\deg q\le r-1).
\end{equation}
The first two conditions normalize the functional and impose positivity on squares. In the last condition, reserving two degrees for the quadratic objective leaves degree at most $r-1$ for the multiplier before squaring.
All products are reduced in the Boolean quotient before the functional is applied. The moment matrix is the matrix of pairwise products of reduced monomials through degree $r$; the matrix of the objective constraint uses products through degree $r-1$ multiplied by the objective minus its threshold. The two inequalities are exactly positive semidefiniteness of these matrices.

Let $V_r(A)$ denote the supremum of feasible thresholds. In particular $V_2$ denotes the degree-four relaxation. At that level the objective condition with square multipliers runs over squares of all affine linear polynomials. For the unnormalized matrix $\sqrt n A$, the unnormalized threshold is $n^{3/2}t$, by multiplying the normalized quadratic objective by that factor. For a symmetric matrix $A$, let $\mathsf E_2(A)$ denote the maximum expected quadratic objective over normalized degree-four Boolean pseudoexpectations:
\[
 \mathsf E_2(A)=\sup_{\ell}\ell(x^\top Ax/n).
\]
The equality defines the expected-objective relaxation; the supremum includes positivity on every square of degree at most two and the Boolean quotient, but no objective multiplier constraint. Taking the constant multiplier in \eqref{feas} gives
\[
 V_2(A)\le\mathsf E_2(A).
\]
Indeed every feasible threshold is at most the expected objective of its witnessing functional.

\section{Transfer for Boolean sum of squares}\label{sec:theorem}
\begin{thm}[Degree four and higher levels after smoothing]\label{main16}
Fix a correlation $\rho$ strictly between zero and one and a slack parameter $\delta$ strictly between zero and $1/12$. Suppose $\chi_D\le1$. There are positive constants $a,c,C$ such that the following hold with probability tending to one under both the smoothed law and the Gaussian reference law, simultaneously for both signs of the objective.

\smallskip\noindent\emph{Degree four.} If $D\ge\lfloor\log^2 n\rfloor$, then for a sufficiently large absolute exponent $C'$,
\begin{equation}\label{matched}
   2-\frac{(\log n)^{C'}}{n^{1/3}}\le V_2(A)\le\mathsf E_2(A)\le
    2-\frac{1}{n^{1/3}(\log n)^{C'}} .
\end{equation}
The lower bound uses Theorem~\ref{sharp}, the top eigenspace construction, and Lemma~\ref{flip}. The middle inequality takes the constant objective multiplier. The final inequality is Theorem~\ref{thm:fourupper}, which uses only the expected objective. Restricting any higher-level functional to degree four therefore gives the same upper bound. All three inequalities hold on the same event.

\smallskip\noindent\emph{Logarithmic input degree.} If $D\ge C\log n$, then
\[
 2-n^{-1/3+\delta}\le V_2(A),\qquad
 2-n^{-2/9+\delta}\le V_r(A)\le2-n^{-1/3-\delta}
 \quad\bigl(2\le r\le c\min\{D/\log n,n^a\}\bigr).
\]
The first inequality uses the fixed-power version of the degree-four construction. The next two follow from the growing-degree construction in Section~\ref{sec:flip} and restriction to degree four. The range of levels respects both the input moment budget and the dimension required by the construction.

At each lower threshold the reduced moment matrix and the matrix for the objective constraint have smallest eigenvalues at least $n^{-O(r)}$ for a suitable witness. Thus for fixed $r$ the conclusion permits inverse-polynomial numerical precision.
\end{thm}

For example, under the degree hypothesis of \eqref{matched}, the two probabilities of accepting a common degree-four threshold differ by $o(1)$ if
\[
 t\le 2-2(\log n)^{C'}n^{-1/3}
 \qquad\text{or}\qquad
 t\ge 2-\frac{n^{-1/3}}{2(\log n)^{C'}} .
\]
The first choice lies below both feasible values, and the second lies above both expected-objective upper bounds. The extra factor of two leaves room for numerical error. No comparison of the two acceptance probabilities inside the intervening window is implied.

\begin{thm}[Without smoothing]\label{raw}
There are absolute $a_0,c_0,C_0>0$ such that for $\chi_D\le1$, $D\ge C_0\log n$, and positive integer levels $r$ and filter degrees $L$ satisfying $2\le r,L\le n^{a_0}$ with $r L\le c_0 D$, with probability $1-o(1)$,
\[
  2\cos\frac{\pi}{L+2}-n^{-a_0}\le V_r(Y)
 \le 2+C_0\big((\log n)/D\big)^2+n^{-a_0}.
\]
The lower inequality follows from the Chebyshev filter and repair of the matrix of the objective constraint. The upper inequality follows from the Chebyshev trace test; the product condition ensures that its moments are available.

Thus even without smoothing the lower side has loss $O((r/D)^2)+n^{-\Omega(1)}$ in the polylogarithmic regime. Both theorems remain true if the bound one on $\chi_D$ is replaced by any fixed constant. Constants in the estimates may then depend on that bound, and in the smoothed case on $\rho$.
\end{thm}

\smalltitle{Interpretation.}
A test that merely certifies an upper outlier would miss the lower bound. The latter requires near-optimal feasible pseudoexpectations under \emph{every} alternative passing the moment condition. At degree four, for instance, $q=1$ alone would impose only the energy in expectation. The estimate for the matrix of the objective constraint is proved in Section~\ref{sec:flip}. These statements allow arbitrary dependence among the entries of $Y$. They do not rule out statistics using different constraints or a threshold inside the stated interval.

\section{Related work}\label{sec:related}
\subsection{The spectral value and the finite-dimensional loss}
Montanari and Sen~\cite[Theorem~5(a) and Appendix~F]{ms} proved that the basic semidefinite relaxation for the normalized Gaussian orthogonal ensemble approaches the upper spectral edge. Their construction rescales the diagonal of a projector onto a top eigenspace to obtain a correlation matrix. Thus the relaxation value depends on the geometry of an entire eigenspace, rather than only on the largest eigenvalue.

Two subsequent constructions extended this limiting conclusion to degree four. Kunisky and Bandeira~\cite[Theorem~2.1 and Corollary~2.2]{kb} extend a small perturbation of that correlation matrix to a positive-semidefinite matrix of fourth moments. Mohanty, Raghavendra, and Xu~\cite[Theorems~1.2 and~1.4]{mrx} give a general lifting procedure and apply it to the Sherrington--Kirkpatrick model, random regular graphs, and positive-semidefinite Grothendieck optimization. In our normalization, both Gaussian results say that the expected-objective relaxation approaches two. Theorem~\ref{main16} instead quantifies the vanishing difference from two on both sides, and transfers the bounds under fixed Gaussian smoothing and moment comparison.

The objective convention matters. Those degree-four results maximize the expected quadratic objective. Our lower construction also imposes the objective inequality after multiplication by squares of affine linear polynomials. Conversely, our upper bound already holds for the expected-objective relaxation. The same exponent therefore bounds both formulations, without assuming that their feasible sets coincide.

\subsection{Affine-plane equations and exact moments}
Ghosh, Jeronimo, Jones, Potechin, and Rajendran~\cite[Theorems~1.2 and~1.4]{gj} obtained polynomial-degree lower bounds through Gaussian affine-plane equations. Translating their dimensions to our notation, the unknown vector has dimension $p$ and the number of sampled rows is $n$. Their growing-degree result permits the number of equations to be a fixed power below the three-halves power of the auxiliary dimension. This remains stronger in relaxation degree than our specialized degree-four construction. Theorem~\ref{sharp}, however, permits almost quadratically many equations at degree four. Its centered moment matrix and correction on squarefree fourth moments are tailored to that regime.

There is also a necessary condition from ellipsoid fitting. The sharp Gaussian threshold of Misiakiewicz and Wen~\cite[Theorem~1.2(b)]{mw2026} and the Gaussian specialization of Koehler and Sohn~\cite[Corollary~1.3]{ks} rule out even a positive semidefinite fit above the one-quarter threshold. Proposition~\ref{prop:papbound} gives the reduction. A fit below the threshold supplies neither the prescribed diagonal nor a consistent fourth-moment extension.

Pseudocalibration, introduced by Barak, Hopkins, Kelner, Kothari, Moitra, and Potechin~\cite[Sections~2 and~5]{bhkkmp}, supplies approximate moments by projecting planted conditional expectations onto low-degree functions of the input. The Gaussian construction of Ghosh et al.~\cite[Sections~4--5]{gj} and its elimination of paired leaves supply our starting point. We additionally need a nonnegative polynomial that bounds the event of failure and has a small Gaussian second moment. This polynomial can be transferred after the auxiliary rows become dependent through their placement in a spectral subspace.

Diakonikolas, Karmalkar, Pang, and Potechin~\cite[Remark~9.33 and Appendix~D]{ngca} discuss conversion from approximate affine-plane constraints toward Boolean constraints in a sketch of an application to the Sherrington--Kirkpatrick model. Their approximate setting reaches almost quadratic sample sizes. Theorem~\ref{sharp} supplies exact degree-four moments, including all permitted multiples of the row equations. Section~\ref{sec:flip} separately enforces the objective inequality with square multipliers. Positivity, exact constraint satisfaction, and the objective inequality are distinct obligations.

\subsection{Consequences of low-degree moment comparison}
Hsieh, Kane, Kothari, Li, Mohanty, and Tiegel~\cite[Theorems~1.2--1.3]{hk} prove that Gaussian smoothing converts low-degree moment comparison into distributional comparison for structured polynomial statistics. Their matrix theorem concerns a fixed connected signed-subgraph count in a symmetric Gaussian matrix with independent unit-variance entries on and above the diagonal; their vector theorem treats symmetric polynomials. Neither is a comparison for all functions of a matrix. Their matrix normalization also differs from our normalized Gaussian orthogonal ensemble.

Chen and Li~\cite[Theorem~1.1 and Remark~1.2]{cl} prove qualitative total-variation convergence of the full ordered spectrum under fixed Gaussian smoothing when the centered low-degree advantage vanishes at logarithmic degree. No symmetry assumption on the input law is needed, and it suffices to control spectral polynomials. Their eigenvector examples~\cite[Theorem~1.4]{cl} explain why the conclusion cannot extend to unrestricted eigenvector observations. Their single-eigenvector example is not asserted to be efficient; their efficient example uses the span of a fixed fraction of the leading eigenvectors at sufficiently small fixed noise.

Theorem~\ref{angular} serves a different quantitative purpose: an $L^2$ comparison on one common event, with exponentially small exceptional probability, admitting spectral weights times products of a controlled number of projector entries. Bounded advantage suffices to transfer events whose Gaussian probability vanishes, even when the advantage itself does not vanish. Theorem~\ref{adapt} gives a separate total-variation statement for restricted adaptive scalar observations. These conclusions concern specified observations and do not assert general computational hardness.

\subsection{Optimization and other certificate systems}
Finding high-value configurations and certifying upper bounds are different tasks. Jekel, Sandhu, and Shi~\cite[Assumption~1.4 and Theorem~1.5]{jss} analyze an iterative spectral algorithm for the Sherrington--Kirkpatrick model. Their near-optimal guarantee assumes full replica symmetry breaking and access to the specified Parisi data. It concerns actual configurations, and does not yield a stronger upper certificate from the Boolean relaxation studied here.

Sandhu and Shi~\cite[Sections~1.1--1.2 and~4]{ss} use a different sum-of-squares system whose variables describe moments of distributions generated in successive steps, with additional entropy and conditional-covariance requirements. Their certificates bound average energy over that distributional class. Our lower bound does not automatically apply to their framework, nor does their result identify our degree-four Boolean threshold. The exact constraint system must remain explicit when considering stronger certificates.

\subsection{Analytic inputs}
The comparison proof uses Gaussian orthogonal polynomials and smoothing~\cite{od}, eigenvalue rigidity for generalized and deformed Wigner matrices~\cite{eyy,lssy}, and free convolution with a semicircle distribution~\cite{biane}. Auxiliary matrix estimates use Gaussian concentration~\cite{blm}, matrix concentration~\cite{tropp}, and graph-matrix methods~\cite{bhkkmp,gj,mrx}. Their interfaces and normalizations are checked at their applications. The logarithmic gap, fluctuations of the relaxation value, and uniformity under vanishing smoothing remain open.

\section{Our Approach and Techniques}\label{sec:approach}
\subsection{Separate the information in a test from its polynomial degree}
The supplied information is the moment comparison through degree $D$. A direct use of that comparison cannot evaluate a high-degree polynomial approximation to a spectral projector: its degree may already exceed $D$ before it is substituted into a moment matrix. The remedy is to track a second parameter. A product of matrix-power entries can have high total degree but only a few pairs of exposed matrix indices. Trace factors have no exposed indices. We prove that Gaussian smoothing permits high total degree when the number of exposed pairs is small enough. In this accounting, powers of the same matrix can be long without creating further exposed pairs.

The proof uses Chebyshev polynomials for the semicircle law and Hermite polynomials for Gaussian coordinates. The leading action of the Ornstein--Uhlenbeck generator is diagonal in the resulting coordinates. Its remaining terms come with an inverse-dimension factor and lower the weighted degree. The tensor coefficient estimate is important here: it controls arbitrary endpoint coefficients by the Gaussian second norm of the polynomial itself. Without this estimate, a monomial expansion could introduce a coefficient loss much larger than the benefit from smoothing.

The comparison is proved after restricting the input to a single event, common to every allowed polynomial. This restriction cannot be dropped without justification. The input law has controlled moments only through the specified degree, and its higher moments may be arbitrarily large on a rare event. The common-event formulation is nevertheless sufficient for the applications: a nonnegative failure polynomial has small expectation on the event, and Markov's inequality controls its failure probability there. The exceptional probability is then added once.

\subsection{Pass from polynomials to spectral projectors}
The next step removes the total-degree restriction while keeping the same control of exposed indices. Merely appealing to polynomial density would not suffice, because a bound on finite-degree polynomials need not be uniform along an approximating sequence. We instead split the Gaussian expansion into a finite part and a tail. An intermediate Gaussian perturbation places the eigenvalues close to the semicircle quantiles. A second perturbation makes the remaining high-degree tail exponentially small on that set.

The tail argument compares transition densities at two matrices with nearly matching spectra. Haar averaging controls an averaged bound; a finite-dimensional estimate for polynomials on the orthogonal group turns that averaged bound into a uniform bound over the allowed angular components. Only at this point do we pass to the $L^2$ closure. In particular, the proof admits an arbitrary square-integrable function of the ordered spectrum as a coefficient. It does not assert a comparison for arbitrary measurable functions of the entire eigenvector frame.

\subsection{Construct exact moments before imposing the objective}
For the lower bound, the auxiliary variables live in a lower-dimensional space. Gaussian row equations ask that their images be Boolean. Pseudocalibration supplies approximate moments, but the construction needs both positivity and accurate equations. These are separate obligations. The polynomial failure test controls the correction errors and certifies positive semidefiniteness without assuming that a constraint matrix has a uniformly bounded inverse.

At degree four, the even moments consist of a constant, pair moments, and fourth moments. Centering the pair block removes contributions whose two boundaries lie in different connected components. The remaining leading term is the negative Gram matrix of the constraints. The correction map on fourth moments has algebraic dependencies because multiplication of two constraints commutes. We identify those dependencies first and prove invertibility only on their orthogonal complement. Correcting moments on that complement then enforces the equations without destroying positivity.

To impose the objective inequality, the auxiliary Gaussian space is placed near the upper spectral edge. In the smoothed setting we use the actual top eigenspace and an independent Gaussian radial factor. In the raw setting we use a polynomial spectral filter, whose degree is charged explicitly to the available moment budget. Substitution carries the auxiliary moments to Boolean moments. We bound the error from reducing repeated Boolean variables, add a small uniform-sign component, and apply independent sign flips. The final operation gives positive-definiteness margins for both the moment matrix and the matrix of the objective constraint.

\subsection{Use commutativity to obtain the upper bound}
The degree-four upper bound starts from a hypothetical pseudoexpectation with objective too close to the spectral edge. Spectral localization decomposes the Boolean vector into a component in a narrow top eigenspace and a small remainder. Centered quadratic features of Gaussian rows are well conditioned when the number of rows is larger than the squared dimension of that eigenspace. The Boolean equations force a large correlation between these quadratic features and products of the remainder with the main component.

The same correlation has a different representation in fourth moments. In the first exchange, commuting linear factors aligns the coefficient vectors with a matrix built from two Gaussian blocks. In the second exchange, the Gram matrix of the quadratic monomials is invariant under a partial transpose. This permits a sharper bound than the ordinary operator norm of the original matrix. The repeated-row terms must be separated from the terms with four distinct row indices; otherwise the independence required by the Gaussian matrix estimate is absent.

The eigenspace dimension is chosen just below the square-root scale, while the feasible construction uses a dimension just above it. The semicircle edge converts these two dimension choices into the same cube-root exponent for the objective loss. The logarithmic losses in the construction and the matrix estimates are retained explicitly; the argument does not identify a sharp leading constant.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex, every node/.style={font=\small},box/.style={draw,rounded corners=2pt,align=center,text width=3.3cm,minimum height=1.0cm}]
\node[box] (mom) {Low-degree moment\\comparison};
\node[box,right=0.8cm of mom] (smooth) {Gaussian smoothing\\and spectral closure};
\node[box,right=0.8cm of smooth] (tests) {Transfer of polynomial\\failure tests};
\node[box,below=1.1cm of mom] (pap) {Affine-plane moments\\and exact correction};
\node[box,below=1.1cm of smooth] (local) {Boolean reduction\\and matrix of the objective constraint};
\node[box,below=1.1cm of tests] (upper) {Fourth-moment identities\\and index exchanges};
\draw[->] (mom)--(smooth);\draw[->] (smooth)--(tests);
\draw[->] (pap)--(local);\draw[->] (tests)--(local);
\draw[->] (tests)--(upper);
\end{tikzpicture}
\caption{The proof has two separate uses of transferred failure tests. The lower bound corrects auxiliary moments and establishes the full objective inequality. The upper bound applies fourth-moment identities to every feasible pseudoexpectation. The arrows indicate dependence of arguments, not a sampling algorithm.}
\label{fig:proof}
\end{figure}

\subsection{Proof organization}
Figure~\ref{fig:proof} separates the two uses of the comparison proved in Sections~\ref{sec:smooth} and~\ref{sec:angular}. The lower bound proceeds from the affine-plane test and spectral placement to exact degree-four moments and square multipliers in Sections~\ref{sec:pap}--\ref{sec:flip}. Section~\ref{sec:fourupper} proves the matching exponent by index exchange. The adaptive-access extension follows in Section~\ref{sec:oracle}. The appendices give the graph estimates, the density and Fourier arguments, and the joint choice of parameters.

\section{When smoothing controls higher degrees}\label{sec:smooth}
Let $X$ be a real symmetric matrix of dimension $n$, and let $k$ be a nonnegative integer. Matrix powers below have nonnegative integer exponents $b$, and their indices $i,j$ belong to $\{1,\ldots,n\}$. We consider linear combinations of products of at most $k$ matrix-power entries $(X^b)_{ij}$ and any number of trace factors $\tr X^b$. Count total degree in the entries of $X$ before evaluation. Coefficients and index choices are arbitrary. In the expansion of a matrix-power entry, the two endpoint indices remain unsummed; a trace sums those endpoints as well.

\begin{thm}[Smoothing for products of matrix-power entries]\label{smooth}
Fix $0<\rho<1$. There are constants $a_1,b,c,C>0$ and, for each dimension $n$ and input degree $D$, a measurable set $\G=\G_{n,D}$ of matrices such that the following holds. Set $d=\min\{\lfloor D/8\rfloor,\lfloor n^{a_1}\rfloor\}$, and suppose $d\ge C\log n$ and $\chi_D\le1$. Then $P(\G^c)\le e^{-bd}$ by the trace and coordinate moment tests in Section~\ref{sec:smooth}. For every polynomial $F$ of degree at most $n^{a_1}$ with at most $k$ matrix-power factors, where $k\le cd/\log n$,
\begin{equation}\label{smoothineq}
 \left|\E[\one_{\G}(Y)F(A)]-\E_Q F\right|
      \le (\chi_D+e^{-bd})\norm{F}_{L^2(Q)} .
\end{equation}
The proof separates low, intermediate and high Gaussian degrees. The lower bound on $d$ pays for the union bounds, and the restriction on $k$ lets the smoothing decay absorb the number of exposed indices. The cost of the exceptional event enters only once.

The set is common to all these polynomials. Independent auxiliary randomness is allowed by averaging the polynomial first and using Jensen's inequality. The restriction to $\G$ is essential in this argument since high moments on exceptional inputs need not be controlled.
\end{thm}

\subsection{Trace coordinates}
Let $T_j$ and $U_j$ be the first- and second-kind Chebyshev polynomials, respectively, and let $x$ be their real scalar argument. Write $\tau=n^{-1}\tr$, $V_j(x)=U_j(x/2)$, $C_j(x)=2T_j(x/2)$ for their matrix-scaled versions, $V_0=1$, $V_{-1}=0$. For $j\ge1$, $C_j=V_j-V_{j-2}$ by the standard first- and second-kind Chebyshev identity at the rescaled argument. Set
\[
 u_j=\tr C_j(X)+n\one_{j=2}-\one_{2\mid j},\qquad
 z_j=\frac{u_j}{\sqrt{2j}},\qquad b_j=\tr V_j(X)-n\one_{j=0}.
\]
The first equality defines the trace coordinate with its explicit semicircle and order-one shift. Its indicator selects the second trace, the only positive-order first-kind trace with a nonzero semicircle mean. The next equality defines its Gaussian normalization. The last definition subtracts the semicircle contribution to the second-kind trace. This is not exact Gaussian expectation centering. The last indicator selects its constant polynomial, the only second-kind polynomial with nonzero semicircle mean.

In particular $b_0=0$ because the trace of the identity is the dimension, and $b_j$ for $j>0$ is the sum of $u_i+\one_{2\mid i}$ over positive $i\le j$ of the same parity. Let $\He$ denote the probabilists' Hermite polynomials, and let $m$ be a sequence of nonnegative integer multiplicities with finite support. Define
\[
       h_m=\prod_{j\ge1}\frac{\He_{m_j}(z_j)}{\sqrt{m_j!}},
       \qquad |m|_*=\sum_{j\ge1}j m_j ,
\]
The first equality defines the normalized Hermite product. Its product runs through all positive trace orders. The second equality defines the weighted degree. Its sum uses the same positive orders, weighted by their multiplicities.

Only finitely many factors differ from one by the finite-support convention.

The Gaussian chaos of order $j$ is the span of products of one-dimensional Hermite polynomials of total degree $j$ in standardized independent entries. Denote orthogonal projection onto it by $\Pi_j$.

Let $\mathcal{L}$ be the Ornstein--Uhlenbeck generator for $Q$, normalized to act as $-j$ on its $j$th Gaussian chaos. For real scalar polynomials $f,g$ in the matrix entries, write $\Gamma(f,g)=(\mathcal{L}(fg)-g\mathcal{L} f-f\mathcal{L} g)/2$. Use the Kronecker symbol $\delta_{ab}$ for the indicator that its two coordinate indices coincide. For the matrix entries
\[
 \Gamma(X_{ab},X_{cd})=n^{-1}(\delta_{ac}\delta_{bd}+\delta_{ad}\delta_{bc}).
\]
The equality follows by applying the Gaussian covariance bilinear form to two matrix coordinates: the two Kronecker-delta terms are the two possible orientations of a symmetric matrix entry.

For a correlation parameter $\eta$ between zero and one, write $T_\eta$ for Gaussian averaging: it sends a function $f$ to the function of $X$ given by the expectation of $f(\eta X+\sqrt{1-\eta^2}W)$ over an independent matrix $W$ with law $Q$. Conditional Gaussian averaging multiplies $\Pi_j$ by $\eta^j$, since the Hermite basis diagonalizes that averaging operator.

\begin{lem}[Triangular identities]\label{tri}
Let $t$ be a nonnegative integer, let $\lambda_1,\ldots,\lambda_t$ be positive integer path lengths, and let $m$ be a finite-support sequence of nonnegative integer trace multiplicities. For positive total weighted degree $j=|m|_*+\sum_{\ell=1}^t \lambda_\ell$, consider the tensor
$H=h_m\bigotimes_{\ell=1}^t V_{\lambda_\ell}(X)$ with $2t$ free matrix indices. There is a finite family of lower-weight tensors $H_\nu$ and real coefficients $c_\nu$, indexed by $\nu$, such that
\begin{equation}\label{triangular}
       (\mathcal{L}+j)H=n^{-1}\sum_{\nu} c_\nu H_\nu,\qquad
       \sum_\nu |c_\nu|\le (Cj)^C
\end{equation}
The equality follows from the generator product rule and the Chebyshev differentiation identities proved next. The inequality counts the polynomially many contractions and Hermite coefficients at the stated degree.

Here the index $j$ is positive. Each $H_\nu$ has the same number of pairs of free indices, possibly re-paired, allows $V_0=I$, and has weighted degree at most $j-2$. Let $a_2$ be a positive absolute cutoff exponent. Choose $a_2$ small enough that the recursion errors are summable. For a positive integer $J\le n^{a_2}$ and a standard Gaussian scalar $g$, we have the following absolute-moment bound.
\begin{equation}\label{absmon}
       \left|\E_Q\prod z_i^{m_i}\right|\le 2\prod\E |g|^{m_i}
       \qquad(|m|_*\le J,\ g\sim N(0,1)).
\end{equation}
The moment inequality follows from the stationary recursion and the summable lower-weight errors. The weight restriction limits the recursion to the chosen cutoff. The auxiliary scalar has the standard Gaussian law, which supplies the comparison moments.

\end{lem}
\begin{proof}
Let $t$ be a formal generating-function variable. For a symmetric matrix direction $H$, use $\dd V_j[H]=\sum_{a+b=j-1}V_a H V_b$ (by differentiating the matrix generating function term by term; the two remaining powers have the original degree minus one), from the generating function $(1-tX+t^2)^{-1}$, and $C'_j=j V_{j-1}$ by differentiating the rescaled first-kind Chebyshev polynomial. In the next identities, every second-kind polynomial is evaluated at the same matrix $X$. With negative-index sums empty, differentiation gives
\begin{align*}
 \mathcal{L}\tr C_j
 &=-j\tr(XV_{j-1})+
 \frac jn\sum_{a+b=j-2}\big(\tr V_a\tr V_b+\tr(V_aV_b)\big),\\
 \Gamma(\tr C_i,\tr C_j)&=2ij\,\tau(V_{i-1}V_{j-1}),\\
 \mathcal{L} V_j&=-XV'_j+\frac2n\sum_{a+b+c=j-2}
       \big(V_a V_c\tr V_b+V_aV_bV_c\big).
\end{align*}
The first equality applies the Gaussian generator to the trace polynomial. The first convolution enumerates powers left after two derivatives. The second equality contracts the two trace gradients using the GOE covariance. The third equality applies the same generator to a matrix entry. Its three-factor convolution again has the degree remaining after two derivatives. The factor two in the matrix-valued second derivative counts the two orders of inserting the differentiation slots. It is essential for the leading Chebyshev action; the remaining terms still carry the inverse-dimension factor and only change the absolute coefficient bound.

The identity
$V_iV_j=\sum_{u=0}^{\min(i,j)}V_{i+j-2u}$ (by the Chebyshev product formula; the sum begins with the uncontracted term) gives
$\tau(V_iV_j)=\delta_{ij}+n^{-1}\sum_{u} b_{i+j-2u}$ by taking the normalized trace and inserting the definition of the centered second-kind traces.
Substitution in the first line gives exactly
\[
 (\mathcal{L}+j)u_j=\frac jn\sum_{a+b=j-2}
       \left(b_a b_b+\sum_{v=0}^{\min(a,b)} b_{a+b-2v}\right).
\]
The outer equality substitutes the generator formulas, the Chebyshev product formula, and trace centering. The first convolution has the degree remaining after two derivatives. The inner sum begins with the uncontracted product term; the deterministic and parity terms cancel.

In the last line $-XV'_j+2\sum_{a+c=j-2}V_aV_c=-jV_j$ (the sum enumerates the powers remaining after two derivatives; the equality follows by differentiating the generating function and comparing coefficients), also from the generating function. The leading scalar action on the $z_i$ is therefore $\sum_i i(\partial_i^2-z_i\partial_i)$, with all remaining terms of order $1/n$ and weight reduced by at least two.

For clarity, a contraction of two open derivatives pairs the two inserted matrix slots in the two possible ways with coefficient $1/n$. For deterministic coefficient matrices $P,Q,R,S$ of dimension $n$ and matrix-coordinate indices $a,b,c,d$, contracting the slots $(P\,\dd X\,Q)_{ab}$ and $(R\,\dd X\,S)_{cd}$ gives
\[
 n^{-1}\big((PR^\top)_{ac}(Q^\top S)_{bd}+(PS)_{ad}(RQ)_{cb}\big).
\]
A contraction with a trace replaces the slot by $2iV_{i-1}/n$ for $\tr C_i$. In the product rule for $\mathcal{L}$ each unordered pair contributes $2\Gamma$. Thus there are no additional free sums producing a factor $n$. Multiplication by $z_i$ and differentiation of a normalized Hermite each give at most two terms with coefficients at most $\sqrt{j+2}$. There are at most $j$ active factors, and each displayed convolution has polynomially many terms of polynomial size. This proves \eqref{triangular}.

For \eqref{absmon}, apply stationarity to the ordinary monomial of weight $j$. The leading recursion for its expectation is the sum of the moments with $m_i$ reduced by two, multiplied by $i m_i(m_i-1)/j$. Write $M$ for the sequence of absolute moments of a standard Gaussian scalar. Divide by $\prod M(m_i)$, with $M(k)=\E|g|^k$. Integration by parts gives $M(k)=(k-1)M(k-2)$ for $k\ge2$. Thus the resulting coefficients are nonnegative and sum to at most one. All error terms have smaller weight and change only a bounded number of powers by bounded amounts, hence the total additional absolute coefficient is at most $(Cj)^C/n$ by the Gaussian moment formula. Induction from the constant gives the bound $\prod_{j\le J}(1+(Cj)^C/n)\le2$ after reducing $a_2$. Indeed the logarithm of this product is at most $\sum_{j\le J}(Cj)^C/n$, which tends to zero for sufficiently small $a_2$.
\end{proof}

\subsection{Evaluating a Gaussian chaos}
For $\lambda$ a list of $t$ positive path lengths and $m$ a cycle count vector, put
$H_{\lambda,m}=h_m\bigotimes_i V_{\lambda_i}(X)$ (the tensor product indexed by the path lengths and trace multiplicities). A coefficient tensor on the $2t$ endpoints is called traceless if summing over equal values in any pair of slots gives zero. We use the ordinary Euclidean tensor inner product.

\begin{lem}[Coefficient bound]\label{coeff}
Let $f$ be the $j$th chaos projection of a polynomial with at most $k$ matrix-power factors, $j\le n^{a_2}$ (the degree range where injective labelings retain a constant fraction of the coefficient mass), with $a_2$ reduced if necessary. The following sums run over sorted lists $\lambda$ of positive path lengths and finite multiplicity sequences $m$ whose combined weighted degree is $j$. The list length $t$ is at most $k$. There exist coefficient tensors $T_{\lambda,m}$ with two slots per path, traceless and invariant under path reversal and permutation of equal-length paths, such that
\[
       f=\sum_{\lambda,m}\langle T_{\lambda,m},\Pi_j H_{\lambda,m}\rangle,
 \qquad \sum_{\lambda,m} n^{-t}\|T_{\lambda,m}\|_{\F}^2\le 2\|f\|_{L^2(Q)}^2 ,
\]
The equality is the endpoint-tensor decomposition constructed in the proof. The inequality retains injective labelings and averages the traceless endpoint coefficients under a common orthogonal rotation.

The stipulated index set accounts for every term in this decomposition; shorter lists arise when a contraction joins paths or closes one into a trace.
\end{lem}
\begin{proof}
\smalltitle{Decompose the endpoint tensors.} The first task is algebraic: write the chaos component in a basis indexed by paths and cycles without losing its endpoint symmetries. Project a monomial to Gaussian chaos by pairing some matrix entries with covariances and Wick ordering the rest. A pairing cuts two edges and joins their ends in one of two ways. The remaining components are paths and cycles, allowing also length-zero components. No new free endpoints appear. At degree $j$ one can replace powers and trace powers by the monic polynomials in $H_{\lambda,m}$ with their indicated normalizations. For arbitrary endpoint coefficients split orthogonally into the common kernel of all pair traces and its complement. The latter is a sum of insertions of Kronecker deltas because the adjoint of a pair trace inserts a delta. Each insertion joins paths or closes one, reducing their number. Iterate and symmetrize. This proves existence.

\smalltitle{Separate the number of endpoints.} Different numbers $t$ of paths give orthogonal sums. Indeed in a Wick inner product all edges are paired across the two diagrams. Each covariance identifies the ends of two edges, with either orientation. Following the resulting identifications gives closed components or chains pairing free endpoints, since each internal vertex has two incident ends. If the numbers of endpoints differ there must be a pair in the same coefficient tensor, which gives zero by tracelessness.

\smalltitle{Recover the coefficient norm.} Fix the number $t$ of paths. Keep only monomials whose $j+t$ path and cycle vertices all have distinct labels. Their edge multisets determine the component lengths, and no assignment with a vertex identification at this same $t$ can give such a multiset. These are orthogonal coordinates in the independent-entry Hermite basis. For a real number $v$ and a nonnegative integer $a$, write $(v)_a$ for the product of the $a$ successive factors starting at $v$ and decreasing by one, with the empty product equal to one. For each type the contribution is at least
\[
       n^{-t}\,\frac{(n-2t)_{j-t}}{n^{j-t}}
       \sum_{\text{distinct }i_1,\ldots,i_{2t}} |T_{\lambda,m}(i_1,\ldots,i_{2t})|^2 ,
\]
The notation in the numerator is the falling factorial just defined. To see the factors, the $j-t$ nonendpoint vertices can be assigned injectively after the endpoints. Every ordinary edge has variance $1/n$. A cycle of length $i\ge3$ (the range of cycles with distinct edge occurrences) has $2i$ orderings giving the same monomial, a doubled edge has two orderings and Hermite variance factor $2$, and a loop has variance $2/n$. This cancels the $2i$ in the squared normalization. Permuting identical cycles cancels $m_i!$. The path symmetries can only increase this bound, since the corresponding coefficients are equal.

\smalltitle{Remove dependence on a chosen coordinate basis.} Apply a common Haar orthogonal rotation to all endpoints, equivalently conjugating $X$, which preserves the norm of $f$. Averaged over this rotation the squared mass on equality of any two particular slots is at most $2\|T\|_{\F}^2/(n+2)$. Indeed the spherical fourth moment gives the sum of $\|T\|_{\F}^2$, its inner product with the slot swap and the squared pair trace, divided by $n+2$; the last term is zero. A union bound loses $O(t^2/n)$, and the falling factorial loses $O(j^2/n)$. This proves the claim.
\end{proof}

\begin{lem}[Two evaluation bounds]\label{eval}
Fix $0<s<1$ (positivity permits weighted Hermite products; the upper bound gives geometric decay). Choose a sufficiently small positive spectral margin $\eta_s$, depending on $s$. For a chaos $f$ as in Lemma~\ref{coeff} of order $j\ge1$ and any $Y$ with $\opnorm{Y}\le 2+\eta_s$,
\begin{equation}\label{evalgood}
 |f(Y)|\le \norm{f}_{L^2(Q)} n^{Ck}
  \exp\left(C_s+C\sqrt j\log(2j)+C\sum_{i=1}^j s^{2i}z_i(Y)^2\right)s^{-j}
 \quad (j\ge1).
\end{equation}
The bound combines the coefficient estimate, Mehler identity, and spectral Chebyshev estimate. The sum starts at the first nonconstant trace coordinate. The final restriction excludes the constant chaos, whose bound is immediate from its constant value.

For $\chi_D\le1$ and $8j\le D$, without any restriction on $Y$,
\begin{equation}\label{evalglobal}
 \E_P |f(Y)|\le \norm{f}_{L^2(Q)}
        n^{C(k+1)}\exp\left(C\sqrt j\log(2j)\right).
\end{equation}
The inequality uses nonnegative polynomial majorants of degree within the assumed moment bound, as constructed below.
No pointwise restriction on the input is used.

Both hold up to an absolute positive power of $n$.
\end{lem}
\begin{proof}
For a real scalar $x$ and a real correlation parameter $v$ of absolute value strictly less than one, the normalized one-variable Mehler identity gives
\[
 \sum_{m\ge0} v^{2m}\He_m(x)^2/m!
  =(1-v^4)^{-1/2}\exp\big(v^2 x^2/(1+v^2)\big).
\]
The sum includes every nonnegative Hermite order. The equality is Mehler's identity at the squared correlation parameter.

With $v=s^i$ (the geometric weight assigned to trace order $i$), multiplying the square roots bounds the weighted product $s^{|m|_*}|h_m|$ by the exponential in \eqref{evalgood} without the partition-count term. For the nonnegative integer power $a$, define $\theta$ as the inverse hyperbolic cosine of the larger of one and half the operator norm of $Y$. Also $s^a\opnorm{V_a(Y)}\le C_s$ (because the geometric factor dominates the Chebyshev growth on the assumed spectral interval) for all $a$, by the elementary Chebyshev bound
$\opnorm{V_a(Y)}\le (a+1)e^{a\theta}$, which follows from the scalar Chebyshev formula and spectral decomposition. It follows that $H_{\lambda,m}$ has Frobenius norm at most $(C_s\sqrt n)^t s^{-j}\exp(C_s+C\sum_{i\le j}s^{2i}z_i^2)$.

For the second estimate we need a polynomial majorant that is integrable from the given moments. For $m\ge1$ (the nonconstant Hermite orders; the constant polynomial needs no majorant),
\begin{equation}\label{majorant}
   |\He_m(x)|/\sqrt{m!}\le C(m+1)^2
       \sum_{a=0}^m \frac{x^{2a}}{4^a a!}.
\end{equation}
The inequality follows from Mehler's identity with a parameter chosen separately in the two scalar ranges below. The sum starts with the constant term and stops at the Hermite order.

Interpret the minimum in the following formula as one when its scalar argument vanishes. Put $v=\frac{m}{m+1}\min(1,4m/x^2)$ (the chosen Mehler parameter balances its geometric prefactor and exponential term) in Mehler. Use $v^2/(2+2v^2)\le v/4$ because the square of the difference between the parameter and one is nonnegative, and the parameter is nonnegative. If $x^2/4\le m$ (the range where the truncated exponential contains its largest term), the sum dominates $e^{x^2/4}/(C\sqrt{m+1})$ by its term at $\lfloor x^2/4\rfloor$ and Stirling's bound. Otherwise its last term dominates $(ex^2/(4m))^m/(C\sqrt{m+1})$. These bounds imply \eqref{majorant}.

Let $g$ be a standard real Gaussian. Multiplying the majorants gives a nonnegative polynomial $B_m$ of degree at most $2|m|_*$ in $Y$. Its $L^2(Q)$ norm is at most $\exp(C\sqrt j\log(2j))$. Indeed \eqref{absmon} compares its square with the same expression on independent standard Gaussian coordinates up to a factor two, and $\sqrt{\E g^{4a}}/(4^a a!)\le C$ by Stirling's estimates for the factorial and the even Gaussian moment. At most $\sqrt{2j}$ distinct indices are active. For $A_0=\sum \lambda_i\ge1$, $e^{A_0\theta}\le 1+\tr(C_{A_0}(Y)^2)$ where the trace is taken after squaring the matrix. This follows from the additive constant and nonnegativity when the growth parameter vanishes, and by the extreme-eigenvalue hyperbolic bound when it is positive. The latter polynomial has $L^2(Q)$ norm $O(n)$ by $C_a^2=2+C_{2a}$ (by the double-angle identity for the first-kind Chebyshev polynomial) and \eqref{absmon}. To avoid needing fourth norms of $B_m$, apply \eqref{absmon} to the product of $B_m^2$ and the square of $1+2n+\tr C_{2A_0}$. Replace any negative scalar coefficients by absolute values. On independent Gaussians the extra linear coordinate costs at most $O(n+j^2)$ in the $L^2$ norm, using $\E g^{2a+2}=(2a+1)\E g^{2a}$ (by integration by parts in the standard Gaussian density) term by term. For $A_0=0$ (the constant-path case, for which the majorant is one) use one. Thus $\E_P\|H_{\lambda,m}\|_{\F}$ is bounded by
$n^{C(t+1)}\exp(C\sqrt j\log(2j))$, using the defining moment bound on this majorant. The same estimates allow zero-length paths. More explicitly, when the total open length is positive, a majorant for the tensor norm is
\[
 n^{t/2}\prod_{i=1}^t(1+\lambda_i)\ B_m(Y)
 \bigl(1+\tr(C_{A_0}(Y)^2)\bigr).
\]
The product bounds the path norms after extracting the exponential growth, and the last factor absorbs that growth. Its degree together with $B_m$ is at most $2(A_0+|m|_*)=2j$, while the null second norm uses weight at most $4j$. We decrease the admissible exponent for $j$ so that this larger weight lies within \eqref{absmon}.

It remains to pass both estimates to the projection $\Pi_j$. From \eqref{triangular}, for $l<j$ (this restricts the projection to chaos orders below the tensor weight),
\[
 \Pi_l H=\frac{1}{n(j-l)}\sum_\nu c_\nu\Pi_l H_\nu .
\]
The equality is the lower-chaos projection of the triangular generator identity, using the fact that the generator acts by minus the chaos degree.
\par

Since $H$ has degree at most $j$, subtracting the lower chaos projections gives $\Pi_jH=H-\sum_{l<j}\Pi_lH$. Thus the sum of the norms of all projections of $H$ is at most the norm of $H$ plus $2(Cj)^C/n$ times the maximum of the corresponding sums for lower-weight tensors. This holds pointwise or for expected norms. Iteration costs at most a factor two, using the same upper envelope at weight $j$ and sufficiently small $a_2$. Finally sum the contractions using Lemma~\ref{coeff}. There are at most $(j+1)^{k+1}\exp(C\sqrt j\log(2j))$ types, since a partition has at most $\sqrt{2j}$ distinct parts. For $k=0$ the harmless polynomial factor is absorbed in the exponential term. This proves both bounds.
\end{proof}

\subsection{Proof of Theorem~\ref{smooth}}
Choose $\rho<s<1$, and a small fixed $\alpha>0$ to be set below. Let $\eta$ be a sufficiently small positive spectral margin. The good event is
\[
 \opnorm Y\le2+\eta,\qquad
 \sum_{i\le n^{a_1}}s^{2i} z_i(Y)^2\le\alpha d ,
\]
The norm inequality defines the spectral part of the good event. The index bound retains every trace coordinate used by the polynomial expansion. The last inequality defines the trace-energy part of the same event.

Here $\eta$ is chosen sufficiently small within the bound required in Lemma~\ref{eval}. We first verify $P(\G^c)\le e^{-b_0d}$ (by the norm and trace-moment tests established next) for a fixed $b_0>0$. The norm event follows from $\tr(C_d(Y)^2)$ and Markov's inequality, since its $Q$ second norm is $O(n)$ and one eigenvalue outside the interval gives at least $\exp(c_\eta d)$. Take $d\ge C_\eta\log n$ (this absorbs the dimension factor in the Chebyshev norm test). On the norm event, $s^{2i}|z_i|^2\le Cn^2 s^i$ (by Chebyshev growth on the slightly enlarged spectral interval) after decreasing $\eta$. Thus the sum past $i_0=\lceil C_s\log n\rceil$ is $o(1)$. Below $i_0$ require $|z_i|^2\le c_s\alpha d\,s^{-i}$ (this coordinatewise requirement makes the weighted sum at most its prescribed allowance) with $c_s$ small enough. Let $\beta$ be a small positive moment fraction. For $m=\lfloor\beta d/i\rfloor$, using $\beta>0$ sufficiently small and $d\ge C_{\beta,s}\log n$ (this ensures that the chosen moment order is large enough uniformly below the cutoff),
\[
 P\{|z_i|^2>c_s\alpha d\,s^{-i}\}
 \le 3\left(\frac{4m s^i}{c_s\alpha d}\right)^m
 \le 3\exp(-c_{\beta,s}d).
\]
The event inequality specifies failure of the coordinatewise trace condition. The first probability bound is Markov's inequality with the transferred even moment. The second probability bound uses the geometric decay of the weight and the fact that the product of the trace index and the chosen moment order is a fixed positive fraction of the capped degree.

Here $\E_P z_i^{2m}\le 2(\E_Q z_i^{4m})^{1/2}$ by the definition of the low-degree advantage and Cauchy--Schwarz under the null law and \eqref{absmon} applies. Choose $a_1<a_2$ so all auxiliary weights are in range, and take the union bound.

Scale $\norm F_{L^2(Q)}=1$ (this normalization is permissible by homogeneity), and put $f_j=\Pi_j F$. Choose a fixed $\theta_0>0$ sufficiently small in terms of $b_0$. In the conditional mean $\sum_j\rho^j f_j(Y)$ split at $\theta_0 d$ and $d$.
\begin{itemize}
\item For $j\le\theta_0d$ removing the good-event indicator costs at most
$e^{-b_0d/2}\sqrt{2}\,3^{\theta_0d/2}$ for the \emph{sum}, by Cauchy--Schwarz, the moment assumption on the square of the sum, and Gaussian hypercontractivity, applied to any scalar polynomial $p$, in the form $\|p\|_4\le3^{\deg(p)/2}\|p\|_2$ \cite{od}. The unrestricted expectation differs from $\E_Q F$ by at most $\chi_D$.
\item For $\theta_0 d<j\le d$, use \eqref{evalglobal} on absolute values. The sum is at most $e^{-b_1d}$ for $b_1>0$, since $\rho^j$ dominates the subexponential factor and $n^{C(k+1)}$ for $k\le cd/\log n$ (this budget makes the angular dimension factor absorbable in the smoothing decay) and sufficiently large $d/\log n$.
\item For $j>d$, use \eqref{evalgood} on $\G$. Here $(\rho/s)^j$ dominates $e^{C\alpha d}$, the partition count and $n^{Ck}$. Choose $\alpha$ first in terms of $\rho,s$, then $b_0,\theta_0$, and finally $c$ small and $C$ large. The geometric tail is at most $e^{-b_2d}$.
\end{itemize}
This proves \eqref{smoothineq} with a smaller $b$. In particular a nonnegative test of small $L^2(Q)$ norm is small with high probability after smoothing. Nothing in the proof bounds the expectation of a high-degree polynomial on the exceptional set.

\section{From polynomial tests to the entire spectrum}\label{sec:angular}
Let $\mathcal{A}_k$ be the closure in $L^2(Q)$ of polynomials with at most $k$ matrix-power factors, with no restriction on their total degree. In particular $\mathcal{A}_0$ contains every square-integrable function of the ordered eigenvalues. Indeed ordinary polynomials are dense in Gaussian $L^2$, and averaging over conjugations gives symmetric polynomials in the eigenvalues, generated by power sums. The conditional Gaussian averaging operator with correlation $\alpha$ is denoted by $T_\alpha$.

\begin{thm}[Spectral and angular comparison]\label{angular}
Fix $0<\rho<1$. There are positive constants $a_4,b,c,C$ such that, for $d_*=\min(D,\lfloor n^{a_4}\rfloor)\ge C\log n$ and $\chi_D\le1$, one can realize the smoothed matrix $A$ with an event $\mathcal{E}$ of probability at least $1-e^{-bd_*}$, common to all $F\in\mathcal{A}_k$, $k\le cd_*/\log n$, such that
\begin{equation}\label{angularineq}
    |\E[\one_{\mathcal{E}}F(A)]-\E_Q F|
                 \le(\chi_D+e^{-bd_*})\norm{F}_{L^2(Q)}.
\end{equation}
The inequality is the asserted extension of Theorem~\ref{smooth} to the closure: the proof controls the high-degree tail after an intermediate rigidity event before taking the closure.

Write $\operatorname{Law}$ for the probability distribution of a random object, and let $\Lambda$ denote the full ordered eigenvalue vector. Write $d_{\rm TV}$ for total variation distance, the supremum of the absolute difference of probabilities over measurable events. In particular,
\[
 d_{\rm TV}(\operatorname{Law}(\Lambda(A)),\operatorname{Law}(\Lambda(W)))
                 \le\chi_D+2e^{-bd_*}.
\]
The inequality follows by applying the comparison to indicators of spectral events and restoring the exceptional probability. Total variation is the supremum of these event-probability differences.

If $P$ is orthogonally conjugation invariant, the same bound applies to the full matrix laws.
\end{thm}

The event in \eqref{angularineq} can use intermediate randomness. For the last two statements test indicators of spectral events and then average over Haar rotations, since both invariant laws have the same conditional orbit measure at a given spectrum. When the low-degree advantage decays faster than every inverse polynomial and $D$ is of order $\log^2 n$, the displayed comparison implies superpolynomial decay of the spectral total-variation distance. Even without any invariance, \eqref{angularineq} covers arbitrary square-integrable spectral weights times products of $k$ entries of eigenprojectors. With simple spectrum each projector is a polynomial in the matrix with coefficients depending on the spectrum, by interpolation. Truncate the coefficients on increasing bounded sets. For each fixed matrix monomial the truncated coefficient can be approximated in $L^2$ of the spectral law weighted by a sufficiently large power of $1+\|W\|_{\F}$. Indeed the symmetrized weighted law has exponential moments, so polynomials are dense by uniqueness of the Fourier transform applied to a function orthogonal to all polynomials. Symmetrize the approximants. This proves the closure assertion. One may truncate the spectral weight as well. Repeated eigenvalues have probability zero under either final law.

\begin{cor}[Varying the correlation]\label{cor:rho}
Fix a reference correlation $\rho_0$ strictly between zero and one and use the constants of Theorem~\ref{angular} at $\rho_0$. For every $0<\rho\le\rho_0$ the same degree budget and exceptional probability apply at $\rho$, and the coefficient on the right of \eqref{angularineq} may be replaced by
\[
 (\rho/\rho_0)\chi_D+e^{-bd_*}.
\]
In addition there is a deterministic sequence $\rho_n\uparrow1$ for which, if $D\ge\lceil\log^2 n\rceil$ and $\chi_D\le1$, for all sufficiently large $n$ the comparison holds uniformly in its test class through $\lfloor\sqrt{\log n}\rfloor$ matrix-power factors. Its exceptional probability and its additive error beyond $\chi_D$ are both at most $\exp(-(\log n)^{3/2})$. The sequence is independent of the input law. This second assertion gives existence without an explicit rate at which the noise may vanish.
\end{cor}
\begin{proof}
Apply the Gaussian averaging operator first at correlation $\rho/\rho_0$ and then at $\rho_0$. The product rule for correlations follows by adding the independent Gaussian increments. For a centered polynomial, the Gaussian $L^2$ norm after the first step is at most $\rho/\rho_0$ times its original norm. Indeed, each positive chaos degree carries a positive power of this ratio. It preserves centering and the degree cutoff. Applying Theorem~\ref{angular} at the second step gives the stated coefficient.

For integers $j\ge2$ use correlation $1-1/j$. For this fixed correlation the capped degree eventually exceeds or equals $\log^2 n$ when the supplied degree is at least its ceiling. Choose increasing integer thresholds $n_j$ so large that for every $n\ge n_j$ the comparison applies and its positive constants $c_j,b_j$ satisfy
\[
 c_j\log n\ge\sqrt{\log n},\qquad
 b_j\log^2 n\ge(\log n)^{3/2}.
\]
These inequalities follow eventually by growth of the logarithm. Take $\rho_n=1-1/j$ on the interval from $n_j$ through $n_{j+1}-1$. Substitution gives both guarantees, including arbitrary square-integrable spectral weights times products of the permitted number of projector entries. No assertion for a prescribed noise schedule follows from this choice.
\end{proof}

\subsection{A rigidity estimate at an intermediate time}

We divide the fixed smoothing into four independent increments to separate three tasks. The first increment transfers the polynomial trace estimates. Conditional on its output, the second gives eigenvalue rigidity around the semicircle quantiles. The last two increments control the part of a test above the chaos cutoff: one contracts its Gaussian second norm, and the other permits a change of Gaussian mean from the intermediate matrix to a matrix with the reference spectrum. The exceptional event depends only on the input and the intermediate spectrum and is selected before the test; this makes the event common to all permitted tests. The split changes neither the prescribed total correlation nor the class of input laws.
Write $\alpha=\rho^{1/4}$, $\tau_0=1-\alpha^2$, and $Y_0=Y$ (this initializes the increment sequence),
$Y_j=\alpha Y_{j-1}+\sqrt{\tau_0}W_j$ for four fresh GOE matrices. Then $Y_4$ has the law of $A$. Apply Theorem~\ref{smooth} at correlation $\alpha$ with the original $D$ replaced by $d_*$. Use its event $\G$ and denote the subprobability expectation $\E\one_{\G}(Y)\,\cdot$ by $\E_*$. It follows that for $j=1,2,3,4$ (these are the four intermediate distributions) and all polynomials $P_1$ in the range of that theorem,
\begin{equation}\label{intermediate}
       |\E_*P_1(Y_j)-\E_Q P_1|
          \le(\chi_D+e^{-b_0d_*})\|P_1\|_{L^2(Q)} .
\end{equation}
The inequality follows by applying Theorem~\ref{smooth} to the conditional Gaussian average of the test after the first perturbation. That average preserves the path class and contracts its null second norm.

In fact $T_{\alpha^{j-1}}$ contracts the norm and preserves the path and degree bounds by the pairing argument. Let $\theta$ be a positive truncation exponent. In what follows choose
\[
         J=\lfloor n^\theta\rfloor,\qquad
         0<\theta<a_1/10,\qquad 0<a_4<\theta/100.
\]
The equality defines the chaos truncation. The first strict inequality selects a positive truncation exponent. The second keeps all auxiliary trace degrees inside the smoothing theorem. The third selects a positive capped-degree exponent. The last makes the capped degree smaller than the rigidity and truncation scales.

Take $\theta$ smaller as necessary in Lemma~\ref{tri}. Let $\gamma$ be the vector of semicircle quantiles at $(i-\tfrac12)/n$, sorted increasingly.

\begin{lem}\label{rig}
Except for subprobability at most $e^{-c_1d_*}$ under $\E_*$,
\[
        \|\Lambda(Y_2)-\gamma\|_2\le R_n:=n^{-1/2+\theta/4}.
\]
The inequality is the rigidity conclusion proved below. The defining equality sets the allowed Euclidean radius; it leaves room between the median rigidity scale and the chaos-truncation scale.

The same bound holds with probability at least $1/2$ for $W$ under $Q$.
\end{lem}
\begin{proof}
Put $h=\theta/20$ and $m=\lceil n^{2a_4}\rceil$. Under $\E_*$ the following bounds on $Y_1$ fail with probability at most $e^{-c_2d_*}$:
\[
 \|Y_1\|_{\op}\le 2+1/\log n,\qquad
   \max_{i\le\lceil\log^2 n\rceil}|z_i(Y_1)|\le n^h .
\]
The first bound follows from the Chebyshev norm test described next. The index restriction is the finite trace range needed for analytic approximation. The second bound follows from the transferred even trace moments described next.

For the first bound use $\tr(C_m^2)$ in \eqref{intermediate}, whose value on failure grows at least as $\exp(c m/\sqrt{\log n})$. For the second use $z_i^{2m}$ and \eqref{absmon}, which give failure at most $3(4m/n^{2h})^m$ per coordinate. All degrees fit inside $n^{a_1}$.

Fix a realization with these properties. For any fixed family of functions analytic and uniformly bounded on a common complex neighborhood of $[-2,2]$, its empirical averages over the eigenvalues of $Y_1$ differ from the semicircle integrals by $O(n^{-1+2h})$ uniformly. Indeed expand in Chebyshev polynomials through degree $\lceil\log^2 n\rceil$. Let $w$ be a nonzero complex Laurent variable. Coefficients decay geometrically by the Laurent expansion under $x=w+w^{-1}$ (this substitution writes the Chebyshev expansion in its usual Laurent variable). The slightly enlarged real interval still has a geometric tail, and the retained terms are controlled by the definition of $z_i$.

We use deformed Wigner rigidity in the form of Lee, Schnelli, Stetler and Yau \cite[Corollary 3.4]{lssy}. Conditional on $Y_1$, divide $Y_2$ by $\sqrt{\tau_0}$ and diagonalize its deformation. The limiting deformation is a centered semicircle scaled by $\alpha/\sqrt{\tau_0}$. The preceding analytic estimate gives their deterministic Stieltjes-transform assumption on every compact set away from the support. Their inverse-square integral assumption on the convex hull holds uniformly, since for the limiting semicircle the integral is infinite at every point in its closed support, including the edges. Truncate the integrand by a fixed large constant. Compactness and monotone increase give a uniform lower bound larger than two, first on the limiting interval and then on a small enlargement. Uniform weak convergence for this equicontinuous truncated family gives the required strict bound on the empirical hull. The preceding norm bound ensures containment in that enlargement. The GOE satisfies their real variance and tail assumptions. Let $\widehat{\gamma}$ denote the quantiles of the empirical deformation convolved freely with a semicircle of variance $\tau_0$. The corollary therefore gives, in original units, with probability tending to one,
\begin{equation}\label{rr}
 |\Lambda_i(Y_2)-\widehat{\gamma}_i|
       \le n^{-2/3+h}\min(i,n+1-i)^{-1/3}
                    \quad\text{for all }i .
\end{equation}
This is the cited deformed-Wigner rigidity inequality after returning to the normalized matrix units. Its hypotheses and the replacement of its comparison quantiles are verified in the surrounding argument.

The assertion is uniform over the fixed inputs above: any violating sequence would itself satisfy those deterministic assumptions with the same convergence bounds. For ordinary GOE rigidity~\cite{eyy}, apply the variance-normalized statement to $\sqrt{n/(n+1)}\,W$. Each row of its variance matrix sums to one. Undoing the scaling costs $O(n^{-1})$ on a bounded spectral interval, which fits in \eqref{rr} with $\gamma$ in place of $\widehat\gamma$. The deformed theorem uses the original GOE variances $1/n$ and $2/n$ directly~\cite[Definition~2.1]{lssy}.

In either application one may pass from quantiles at $i/n$ to those at $(i-1/2)/n$. Indeed, integrating the inverse-density bound $C\min(t,1-t)^{-1/3}$ over the half cell costs at most $C n^{-2/3}\min(i,n+1-i)^{-1/3}$, also for the two end cells. For the deformed density this bound is uniform by the comparison below. Use rigidity first with exponent $h/2$ so that both the change of convention and the constant in the original units fit inside the exponent $h$.

We include the precision check for replacing $\widehat{\gamma}$ by $\gamma$. Let $\nu_n$ be the empirical measure of $\alpha Y_1$, with limiting semicircle $\nu$ of variance $\alpha^2$. Let $u$ be the real parametrization variable and $y$ the integration variable. Write $s_n(u)$ for the squared height, $E_n(u)$ for the location on the real line, and $\widehat{p}$ for the resulting probability density. The parametrization of free convolution with the semicircle \cite{biane} is
\begin{align}
 \int\frac{\dd\nu_n(y)}{(u-y)^2+s_n(u)}&=1/\tau_0,\nonumber\\
 E_n(u)&=u+\tau_0\int\frac{u-y}{(u-y)^2+s_n(u)}\,\dd\nu_n(y),\qquad
 \widehat{p}(E_n(u))=\frac{\sqrt{s_n(u)}}{\pi\tau_0}.
 \label{biane}
\end{align}
The first equality characterizes the squared height in the free-convolution parametrization. The second defines its real location map. The third is the density formula for semicircle convolution~\cite{biane}.

The density formula is used where $s_n>0$ (this restricts the parametrization to the interior of the density support). Write $s$ and $E$ for the corresponding limiting height and location functions. In the limit put $a=1+\alpha^2$. The solution for $-a\le u\le a$ is
obtained by substituting the semicircle Stieltjes transform into the height and location equations, which gives $s(u)=\tau_0^2(1-u^2/a^2)$ and $E(u)=2u/a$, respectively. All denominators are bounded away from zero on this curve: at its endpoints, $a-2\alpha=(1-\alpha)^2>0$ since $\alpha<1$, while $s>0$ in its interior by the explicit height formula. The integrands and their first two derivatives are therefore analytic in $y$ on a common neighborhood for parameters close to the curve, allowing small negative $s$ near its endpoints. The derivative of the first integral in $s$ is strictly negative, uniformly bounded away from zero. The implicit function theorem and the analytic estimate give $C^1$ errors $O(n^{-1+2h})$ for $s_n,E_n$ on a slightly extended interval. The two simple roots move by this order. There are no additional components, by the inverse-square bound throughout the empirical hull and monotonicity outside it.

Align the perturbed roots with $\pm a$ by an affine parameter change. The ratio of the two squared-height functions is $1+O(n^{-1+2h})$ throughout the open interval, by integrating the derivative errors from the nearer root. The derivatives of the location maps have the same relative bound. The two probability densities in the common parameter therefore have ratio $1+O(n^{-1+2h})$. Their quantiles differ by $O(n^{-1+2h})$: the integrated error is bounded by this order times the smaller tail mass, and for the semicircle that mass is comparable to distance from the nearer endpoint to the power $3/2$. For a quantile level $t$ strictly between zero and one, its inverse cumulative-distribution derivative is $O(\min(t,1-t)^{-1/3})$. Mapping back gives $\max_i|\widehat{\gamma}_i-\gamma_i|=O(n^{-1+2h})$ by the uniform implicit-function estimate and the square-root density behavior at the two regular edges.

Squaring and summing \eqref{rr} now bounds the conditional median distance by $O(n^{-1/2+2h})$. The distance is $\sqrt{2\tau_0/n}$-Lipschitz in the independent standard Gaussian coordinates by Hoffman--Wielandt. Gaussian concentration about a median gives probability at most $2\exp(-c n^{\theta/2})$ of exceeding $R_n$. Combining the exceptional sets proves the lemma.
\end{proof}

\subsection{Controlling the unbounded tail in degree}
Let $\mathcal{H}$ be the event in Lemma~\ref{rig} for $Y_2$, and set $\mathcal{E}=\{Y\in\G\}\cap\mathcal{H}$. First take $F$ to be an allowed polynomial of arbitrary total degree, with at most $k$ matrix-power entry factors and $\|F\|_2=1$ under $Q$. Write $F_{\le J}=\sum_{j=0}^J f_j$ in Gaussian chaos and $F_{>J}=F-F_{\le J}$. Each $f_j$ is in the space with at most $k$ matrix-power factors by Lemma~\ref{coeff}, or just its pairing argument and finite dimensionality. For any $X$ satisfying $\|\Lambda(X)-\gamma\|_2\le R_n$ we claim
\begin{equation}\label{tailspec}
             |T_{\alpha}^2 F_{>J}(X)|\le e^{-c_3 J}.
\end{equation}
The inequality follows from Gaussian contraction of the high-chaos component, comparison of Gaussian transition densities inside the rigidity ball, and the dimension bound for the allowed functions of an orthogonal frame.

Indeed set $h=T_\alpha F_{>J}$, so $\|h\|_2\le\alpha^J$ because the Gaussian semigroup multiplies chaos of each degree by the corresponding power of its correlation. Couple $X$ with $W'$ having the eigenvalues of a GOE matrix conditional on the same rigidity ball, and the eigenvectors of $X$ in corresponding order. For each common rotation $U$, Gaussian change of mean and Cauchy--Schwarz give
\[
 |T_\alpha h(UXU^\top)|^2
    \le \exp(C_\alpha n R_n^2)\,
               T_\alpha(h^2)(UW'U^\top).
\]
The inequality is Cauchy--Schwarz after the Gaussian change of mean; the second moment of the density ratio supplies the exponential factor.

This is the second moment of the Gaussian density ratio, since $\|X-W'\|_{\F}\le 2R_n$ by the triangle inequality for the two spectra in the common rigidity ball. Integrate over Haar $U$ and the auxiliary spectrum. The right side averages to at most $2\exp(C_\alpha n R_n^2)\alpha^{2J}$ by stationarity and Lemma~\ref{rig}.

For a polynomial with at most $k$ matrix-power factors the function of $U$ on the left before squaring lies in the space of degree at most $2k$ polynomials on the orthogonal group. This remains true for $T_\alpha^2 F_{>J}$ by $L^2(Q)$ approximation: Gaussian transition densities have finite $L^2(Q)$ norm at each fixed starting point, uniformly on its orbit. The dimension of this space is at most $(2n^2+1)^{2k}$, and its reproducing kernel diagonal is constant by translation invariance, hence equal to its dimension. The sup norm is bounded by the square root of that dimension times the Haar second norm. As $nR_n^2=n^{\theta/2}$ by substitution of the rigidity radius and $k\log n=O(d_*)=o(J)$ (the first equality in asymptotic notation is the angular degree budget; the second follows because the capped-degree exponent is strictly below the truncation exponent), this proves \eqref{tailspec}. These arguments also justify pointwise conditional expectations for $L^2$ functions using their Gaussian integral versions.

\smalltitle{Removing the exceptional intermediate spectra.}
By \eqref{intermediate}, $\E_* F_{\le J}(Y_4)$ differs from $\E_QF$ by at most $\chi_D+e^{-b_0d_*}$. It remains to remove $\mathcal{H}^c$ in this expression. For $j\le j_0=\lfloor c_4d_*\rfloor$ (the inequality selects the low-chaos leakage range; the equality defines its cutoff as a small fraction of the capped degree), the second moment of $f_j(Y_2)$ under $\E_*$ is at most $3\cdot 3^j$ by \eqref{intermediate} on its square and hypercontractivity. Reduce $c$ in the allowed path count so $2k$ is admissible. Cauchy--Schwarz and Lemma~\ref{rig} give a total leakage at most $e^{-c_5d_*}$ for small $c_4$. For $j_0<j\le J$ we use
\[
         \E_*|f_j(Y_2)|\le n^{C(k+1)}\exp(C\sqrt j\log(2j)).
\]
This is exactly the proof of \eqref{evalglobal}: its nonnegative polynomial majorants are products of traces, of degree at most $2j$, so \eqref{intermediate} bounds their expectations by three times their null $L^2$ norms. Multiplication by $\alpha^{2j}$ from the last two noise steps makes their sum at most $e^{-c_6d_*}$ after the same choice of a small path constant and a large lower bound on $d_*/\log n$ as before. This proves
\[
  \left|\E_*[\one_{\mathcal{H}^c}\,T_\alpha^2 F_{\le J}(Y_2)]\right|
                 \le e^{-c_7 d_*}.
\]
The inequality sums the low-chaos leakage, bounded by Cauchy--Schwarz and rigidity, and the remaining leakage, bounded by the polynomial majorants and geometric smoothing factors.

Combine it with \eqref{tailspec} on $\mathcal{H}$ to obtain \eqref{angularineq} for the allowed polynomials.

\subsection{Identifying the extension with the smoothed law}\label{actual-law}
The preceding estimate gives a bounded functional on the allowed polynomial subspace. To use spectral indicators and projectors, we must identify its extension with integration against the actual matrix law. The last two independent Gaussian increments provide this identification.

Fix the dimension for this argument. Let $q_n=n(n+1)/2$ be the dimension of the real symmetric matrix space. Use orthonormal coordinates for its Frobenius inner product and multiply each coordinate by $\sqrt{n/2}$; under $Q$ these are independent standard Gaussians. Put $s_{\rm last}=\alpha^2$, the correlation of the last two increments. For a fixed intermediate matrix $X$, let $x$ denote its coordinate vector in this normalization, and let $k_x$ be the density, relative to standard Gaussian measure, of the final conditional law. Its mean is $s_{\rm last}x$ and its covariance is $(1-s_{\rm last}^2)I$. Completing the square gives
\begin{equation}\label{kernelL2}
 \|k_x\|_{L^2(Q)}^2
 =(1-s_{\rm last}^4)^{-q_n/2}
   \exp\!\left(\frac{s_{\rm last}^2\|x\|^2}{1+s_{\rm last}^2}\right),
 \qquad \|x\|^2=(n/2)\|X\|_{\F}^2.
\end{equation}
The first equality integrates the squared conditional density divided by the null density: the resulting quadratic coefficient is $(1+s_{\rm last}^2)/(2(1-s_{\rm last}^2))$. The second equality is the chosen coordinate scaling. Both factors in the first expression are finite because the fixed correlation is strictly below one.

On $\mathcal H$, the matrix $Y_2$ lies in the bounded Frobenius ball specified by Lemma~\ref{rig}. Thus the right side of \eqref{kernelL2} has a finite bound depending on the dimension and the fixed correlation, uniformly over that event. The event $\mathcal E$ is measurable before the last two independent increments. Its final subprobability law is consequently the mixture of the kernels $k_x$ with mixing measure given by $\one_{\mathcal E}$ and $Y_2$. The triangle inequality for the integral in $L^2(Q)$ shows that this law has an $L^2(Q)$ density. Integration against it is continuous on $L^2(Q)$. This auxiliary bound need not be uniform in dimension: it identifies the measure and is not used to estimate the comparison error.

For $F\in\mathcal A_k$, choose allowed polynomials converging to $F$ in $L^2(Q)$. Their actual subprobability expectations converge by this continuity, and their null expectations converge by Cauchy--Schwarz. Passing to the limit in the uniform polynomial inequality gives \eqref{angularineq} with its original constants and event. Different representatives of the same $L^2(Q)$ class have the same actual expectation because the subprobability law is absolutely continuous with respect to $Q$. The full smoothed law is also absolutely continuous, being a mixture of nonsingular Gaussian laws. Repeated eigenvalues therefore have probability zero. The spectral indicators and projector products described at the start of this section are legitimate tests. This proves Theorem~\ref{angular}.

\section{A polynomial test for the subspace construction}\label{sec:pap}
This section is independent of the smoothing argument. Fix $1<\nu<3/2$ and any $p\le n$ (this places the auxiliary dimension below the number of constraints) with $n\le p^\nu$. Constants in this section may depend on $\nu$. For $H\in\R^{n\times p}$ let $h_u$ denote row $u$ and take formal $v_i^2=1/p$ (these equations define the scaled Boolean quotient). For subsets $I,J$ of the auxiliary coordinate set, use the squarefree monomials $v_I$, so $v_Iv_J=p^{-|I\cap J|}v_{I\triangle J}$ by cancelling the repeated variables using the scaled Boolean equations. The constraints to be imposed approximately are $g_u(v)=(h_u v)^2-1=0$.

\begin{thm}[One-sided polynomial test]\label{test}
For each fixed $K\ge 1$, there are $C_K,\kappa>0$ such that for $2\le r\le n^\kappa$ a nonnegative polynomial $\cP(H)$ of degree at most $C_Kr$ satisfies
$\|\cP\|_{L^2(\mathrm{iid\ Gaussian})}\le n^{-Kr}$ by the layerwise failure-polynomial construction in the proof. If $\cP(H)\le1$, there is a linear functional $L$ through degree $2r$ in the $v$ quotient with
\[
 L(1)=1,\quad L(q^2)\ge0\ \ (\deg q\le r),\qquad
 |L(g_u v_I)|\le n^{-Kr}\quad (|I|\le 2r-2).
\]
The equality fixes the mass of the functional. The first inequality requires positivity on squares. Its degree restriction keeps those squares in the declared domain. The residual inequality is the quantitative constraint guarantee constructed in the proof. The final degree restriction leaves room for the quadratic constraint.

The last conclusion is required only for $\max_{ui}|H_{ui}|\le n^2$.
\end{thm}

\smalltitle{Method.}
The pseudocalibration and the elimination of paired leaves come from \cite{gj}, Sections 4--5. Our purpose requires a small-degree test for failure on matrices whose rows may be highly dependent. We retain the polynomial errors, use different truncations for the approximation and the constraint residual, and test a matrix identity with the unscaled moment matrix on both sides. The estimates below supply the details without needing a bound on an inverse constraint matrix.

The proof is in Appendix~\ref{app:patterns}. Its first truncation controls the moment entries, and the second controls the residual of each equation. A trace estimate bounds the negative part of the resulting moment matrix. Mixing with the uniform distribution on scaled signs then restores positivity while keeping the residual small. The exact degree-four construction in Section~\ref{sec:exact} reuses the estimates for graph patterns but solves the residual equations exactly.

\section{Placing the subspace near the spectral edge}\label{sec:filter}
The orthonormal polynomials $V_i$ for the semicircle probability law $\mu$ satisfy $xV_i=V_{i-1}+V_{i+1}$ by the second-kind Chebyshev recurrence. Set
\[
   F_L(x)=\sqrt{\frac{2}{L+2}}\sum_{j=0}^{L}
       \sin\left(\frac{(j+1)\pi}{L+2}\right)V_j(x),\qquad
   \lambda_L=2\cos\frac{\pi}{L+2}.
\]
The first equality defines the normalized sine combination. The sum begins with the constant polynomial and includes every basis index through the filter degree. The last equality defines the largest eigenvalue of the corresponding path adjacency matrix.

The sine eigenvector of the path matrix gives $\int F_L^2\,\dd\mu=1$ by orthogonality of the semicircle polynomials and normalization of the sine vector and $\int xF_L^2\,\dd\mu=\lambda_L$ by the path adjacency eigenvector equation.

For this filter use $p=\lceil n^{4/5}\rceil$. Let $G,G_0$ be independent $n$-by-$p$ standard Gaussian matrices independent of $A$. Define
\[
    U=F_L(A)G,\quad S=U^\top U/n,\quad J=U^\top A U/n,\quad
    S_0=G_0^\top G_0/n .
\]
The first equality defines the filtered Gaussian matrix. The second defines its normalized Gram matrix. The third defines its compressed objective. The fourth defines the independent normalized Gaussian Gram matrix.

Let $P_0$ be the degree-$100$ Taylor polynomial of $x^{-1/2}$ at one. Our sketch is
\begin{equation}\label{sketch}
                H=U P_0(S) S_0^{1/2}.
\end{equation}
This equality defines the auxiliary matrix. Its polynomial inverse-square-root approximation preserves polynomial dependence on the data; the independent final factor restores the Gaussian radial distribution.

Only the dependence on $A$ must be polynomial. The independent square root restores the Gaussian radial law.

\begin{lem}[Compression and polynomial comparison]\label{sketchlem}
Let $P$ be a polynomial in $np$ variables of degree at most $C_*r$, where $C_*$ is fixed. Let $q$ denote the positive moment order. There is an absolute $\xi>0$ such that for $2\le L,r\le n^\xi$, under $A\sim Q$ (this is the Gaussian reference distribution in the lemma),
\begin{align}
 \left\|\|S-I\|_{\op}+\|J-\lambda_L I\|_{\op}+\|S_0-I\|_{\op}\right\|_{L^q}
 &\le n^{-1/20}\qquad(1\le q\le n^\xi),\label{concentration}\\
 \|P(H)\|_{2}&\le 2\|P(G)\|_2 \label{polycompare}
\end{align}
The first norm bound follows from semicircle trace estimates and conditional Gaussian quadratic-form concentration. The lower moment order covers ordinary expectation. The upper order is the concentration range used in the proof. The final comparison follows from the polar Gaussian representation and the derivative estimate below.
Both arguments are given in the proof.

The comparison applies to every polynomial in the stated class. We may decrease $\xi$ depending on the fixed constant $C_*$.
\end{lem}

\begin{proof}
We give the quantitative details. Let $x,y$ be unit vectors and let $g$ be a standard Gaussian vector in the ambient space. The Gaussian process $x^\top Wx$, $\|x\|=1$ (this parametrizes the unit sphere in the Gaussian process comparison), has increment variances $4(1-\langle x,y\rangle^2)/n$, bounded by those of $2g^\top x/\sqrt n$ for standard Gaussian $g$. For every nonnegative displacement $t$, Gaussian comparison and Gaussian Lipschitz concentration \cite{blm} yield
\begin{equation}\label{normtail}
 \E\lambda_{\max}(W)\le2,\qquad
 \Pr\{\opnorm W>2+t\}\le 2e^{-nt^2/4}.
\end{equation}
The expectation bound is Gaussian process comparison with the linear process on the sphere. The event inequality defines a spectral-norm excursion above the limiting edge. The probability bound follows from Gaussian Lipschitz concentration for both extreme eigenvalues.

On $\|W\|\le2+n^{-1/4}$, $\|V_j(W)\|\le C(j+1)$ (by Chebyshev growth on this slightly enlarged spectral interval) for $j\le 2L+2$ (this covers all polynomial indices arising from the squared filter and its objective) if $\xi$ is small. The same bound holds in $L^q$ up to $q=n^{3\xi}$: on the complement use $\|V_j(W)\|\le (2+\|W\|)^{j+1}$ (by the coefficient formula or recurrence for the second-kind Chebyshev polynomial), Cauchy--Schwarz and \eqref{normtail}. Throughout this proof unmarked matrix norms are operator norms.

The trace deviations of $F_L^2$ and $xF_L^2$ from the two semicircle integrals have $L^q$ norm bounded by $n^{-1}(C(L+q))^C$ for $q\le n^{2\xi}$. Indeed expand the products using $V_iV_j=\sum V_{i+j-2u}$ by the second-kind Chebyshev product identity and $xV_i=V_{i+1}+V_{i-1}$ by the second-kind Chebyshev recurrence. There are polynomially many terms with bounded coefficients, and the centered normalized trace of $V_j$ is $b_j/n$. Equation \eqref{absmon} bounds its $L^q$ norm by $n^{-1}(C(j+q))^C$, using the next even moment (choose $4n^{3\xi}<n^{a_2}$ (this choice keeps the enlarged trace moments inside the range of \eqref{absmon})).

For a fixed real symmetric $D_0$, a $1/4$-net of the sphere in $\R^p$ and Gaussian quadratic form tails give
\[
 \left\|\,\|G^\top D_0G/n-\tau(D_0)I\|\,\right\|_{L^q(G)}
 \le C\|D_0\|\left(\sqrt{(p+q)/n}+(p+q)/n\right).
\]
The inequality follows from Gaussian quadratic-form tails on a fixed net, a union bound over the net, and integration of the tail.

Indeed for a unit net point the numerator is a centered weighted sum of independent $\chi_1^2$ variables. For a nonnegative tail parameter $u$, the bound follows from the Gaussian moment generating function with deviation $C\|D_0\|(\sqrt{nu}+u)$ at tail $2e^{-u}$, the net of size $9^p$, and integration. Apply this conditionally to $F_L(W)^2$ and $WF_L(W)^2$, and separately to $I$. Since $p\asymp n^{4/5}$ (by the chosen auxiliary dimension), decreasing $\xi$ proves \eqref{concentration}.

The matrix $U$ has full column rank almost surely: the nonzero polynomial filter is invertible on the GOE spectrum almost surely. By left orthogonal invariance its polar factor $U S^{-1/2}/\sqrt n$ is Haar on the Stiefel manifold. Consequently
$H_* = U S^{-1/2}S_0^{1/2}$ has exactly the independent Gaussian law. If $E=H-H_*$, then
\[
 \|E\|_{\F}\le\sqrt{np}\,
       \|S_0\|^{1/2}\,\|S^{1/2}P_0(S)-I\|.
\]
The inequality follows from the polar representation, the operator-norm bound on the independent radial factor, and the Frobenius norm of an orthonormal frame.

For all $x\ge0$, $|\sqrt xP_0(x)-1|\le C|x-1|^{101}$ by Taylor's formula near one and a crude polynomial bound elsewhere. Thus $\|\|E\|_{\F}\|_{L^q}\le n^{-3}$ (by the concentration estimate at the enlarged moment order and the fixed Taylor degree) for $q\le n^{\xi/2}$ (this reduced moment range leaves room for that enlargement).

We spell out a derivative comparison to avoid a dimension or coefficient loss for $P$. Let its degree be $m$. For the $l$th derivative tensor, Hermite orthogonality gives $\|\|\nabla^l P(H_*)\|_{\F}\|_2\le m^{l/2}\|P(G)\|_2$ by differentiating the Gaussian Hermite expansion and summing its orthogonal coefficients. Use H\"older with exponents $2(1+1/m)$ and $2(m+1)$ for each nonconstant Taylor term in $L^2$. Gaussian hypercontractivity and the triangle inequality for sums of squares bound the first factor by $e\,m^{l/2}\|P(G)\|_2$. The other factor is at most $n^{-3l}$ as long as $2l(m+1)$ is in the high-moment range. One may first establish \eqref{concentration} at a larger exponent and then reduce the common exponent $\xi$ by a factor of ten. Summing $e(\sqrt m n^{-3})^l/l!$ for $1\le l\le m$ proves \eqref{polycompare}. Independence of $E$ and $H_*$ was never needed.
\end{proof}

\section{Nearly quadratic sample size for exact degree four}\label{sec:exact}
We now sharpen the construction at degree four. Here it matters that the two-point law in the planted direction satisfies the equations exactly. The next statement concerns exact feasibility over the reals. It also supplies a low-degree polynomial test for the exceptional event.

\begin{thm}[Degree-four planted affine planes]\label{sharp}
There is an absolute $A_0$ such that if $p\le n\le p^2/(\log n)^{A_0}$, then for an $n$-by-$p$ independent standard Gaussian matrix $H$, with probability $1-o(1)$ there is a degree-four pseudoexpectation satisfying
\begin{equation}\label{papexact}
      v_i^2=1/p\quad(1\le i\le p),\qquad
                     (h_u v)^2=1\quad(1\le u\le n)
\end{equation}
The first family restricts the coordinates to scaled signs, and the second imposes the affine-plane equation on each row.

Both equation families hold with all multipliers of degree at most two. In fact there is a nonnegative polynomial of degree $O(\log n/\log\log n)$ and null $L^2$ norm at most $n^{-5}$ whose value at most one suffices for this conclusion. For a fixed positive exponent $\beta$, if $n\le p^{2-\beta}$ (this stricter sample bound supplies a fixed power saving in the graph estimates) for fixed $\beta>0$, the degree can be $O_\beta(1)$.
\end{thm}

\begin{prop}[A necessary bound for exact affine-plane moments]\label{prop:papbound}
For independent standard Gaussian rows, if $\liminf n/p^2>1/4$ as $p$ tends to infinity, then with probability tending to one no degree-four pseudoexpectation satisfies \eqref{papexact}. In particular, fix $\varepsilon$ strictly between zero and one half and take
\[
 n=\left\lfloor(1-\varepsilon)\binom p2\right\rfloor.
\]
This equality specifies the sample-size sequence. At this sequence, degree-four feasibility fails with probability tending to one; no infeasibility assertion is made for every smaller sample size.
\end{prop}
\begin{proof}
Let $\ell$ be such a functional and form its rescaled second-moment matrix $S=p\,\ell(vv^\top)$. For each real vector $a$ of dimension $p$ and each row $h_u$,
\[
 a^\top Sa=p\,\ell((a^\top v)^2)\ge0,\qquad
 S_{ii}=1,\qquad h_u S h_u^\top=p .
\]
Linearity and positivity give the first two relations. The diagonal and row identities use the two equation families with constant multiplier. Even after dropping the diagonal condition, this is an ellipsoid fit in the normalization of Misiakiewicz and Wen~\cite[Theorem~1.2(b)]{mw2026}. Their Gaussian infeasibility theorem rules it out in the stated range. For the last claim take the integer part of $(1-\varepsilon)\binom p2$ rows. The limiting ratio to $p^2$ is $(1-\varepsilon)/2$, strictly larger than one quarter.
\end{proof}

The elementary count of free pair moments only rules out $n>\binom p2$ almost surely. Indeed, the constant residual and the pair coefficients are linearly independent polynomials of a Gaussian row, so a square evaluation determinant of order $1+\binom p2$ is a nonzero polynomial. The stronger probabilistic bound above uses positivity. Neither argument proves a feasible fourth-moment extension at a fixed positive fraction of $p^2$. For actual scaled signs, even a single Gaussian row equation is almost surely infeasible, by finiteness of the set of signs and continuity of the row law.

The key is to center the pair block \emph{before} estimating it. This cancels all the large terms whose two sides live in separate components. The only order-one correction is then the Gram matrix of the constraints, with a minus sign. We prove that the linear correction equations are well-conditioned after accounting for the identities obtained by exchanging two constraints.

The correction proceeds in increasing moment degree for the quadratic row equations in the auxiliary variables. First fix the pair moments so that each row equation holds with the constant multiplier. Those pair moments also determine every fourth moment with repeated indices through the Boolean equations. Only moments on four distinct indices remain free. We then use them to enforce the row equations with all pair multipliers. Commuting two row equations creates linear dependencies among these requirements, so the correction map must be inverted only on its admissible subspace. Finally, exact satisfaction of the equations makes the centered moment matrix vanish in the constraint directions; the probabilistic estimate proves positivity on their orthogonal complement. This last separation explains why both accurate approximate moments and an exact correction are needed.

\subsection{The centered pair matrix}
Use signs $s_i=\sqrt p\,v_i$ and $z_{ij}=s_i s_j$ for $i<j$ (this counts each unordered pair once and excludes the fixed diagonal). In this section $z$ denotes the vector of these pairs. Let $c$ denote the vector of constant row coefficients and let $Q_1$ denote the pair-coefficient matrix. Write the normalized row equations as
\[
        ( (h_uv)^2-1)/\sqrt2=c_u+(Q_1 z)_u,\quad
 c_u=\frac{\|h_u\|^2/p-1}{\sqrt2},\qquad
 (Q_1)_{u,ij}=\frac{\sqrt2}p H_{ui}H_{uj}.
\]
The first equality separates the constant and pair terms of the normalized row constraint. The second defines its centered constant coefficient. The third defines its pair-coefficient matrix.

Let $T=\lceil C_0\log n/\log\log n\rceil$, with $C_0$ a sufficiently large constant. Denote by $F_I$ the unnormalized values $p^{|I|/2}L_T(v_I)$ of \eqref{pseudocal}, and by $F^{(e)}_I$ the terms with original weight $e$. Write $F_0=F_{\varnothing}$, $f=(F_I)_{|I|=2}$, $G=(F_{I\triangle J})_{|I|=|J|=2}$ and $B_1=(F_{\{i\}\triangle\{j\}})_{i,j}$. Odd moments vanish. Define
\begin{equation}\label{cent}
              C_2=F_0 G-ff^\top,\qquad
                E_2=C_2-I+Q_1^\top Q_1 .
\end{equation}
The first equality defines the centered even moment block. The second isolates its correction from the identity minus the constraint Gram matrix; the centering cancellation is analyzed next.

All matrix estimates in this section are in the independent Gaussian model. Put $\eta=(\log n)^{-10}$ and take $A_0$ large enough for the inequalities below.

\begin{lem}[Cancellation after centering]\label{centerlemma}
For every $1\le e\le T$, the parts of $B_1-I$ and $E_2$ of total original weight $e$ have operator norm in $L^q$ at most $\eta^e$ for $2\le q\le C\log n$ (the lower moment order covers the second-moment norm; the upper order suffices for the logarithmic failure tests), for any fixed $C$ and large enough $n$. Count $Q_1^\top Q_1$ at weight four. The tail of $E_2$ of weights $>T$ has Frobenius norm in $L^4$ at most $n^{-100}$ for large enough $C_0$.
\end{lem}
\begin{proof}
For individual entries, the counting proof of \eqref{smalltail} gives, also for the sign scaling,
\begin{equation}\label{entrysharp}
 \|F_I^{(e)}\|_q\le (C(e+q))^{Ce}(n/p^2)^{e/8}\le\eta^e \qquad(e>0).
\end{equation}
The first inequality is Hermite orthogonality and the row-and-column labeling count, followed by hypercontractivity. The second uses the logarithmic sample-size reserve to absorb the combinatorial factors. The final restriction excludes the deterministic layer.

Consequently the tail assertion follows by multiplying entry bounds, using H\"older and counting at most $p^4$ entries. The truncation leaves every pair of weights with sum at most $T$, which is needed for cancellation.

For a term of $F_0G$ color the edges contributing to $G$ red and the others blue. For a term of $ff^\top$ use red for $I$ and blue for $J$. A row may have both colors. At a square the red and blue degrees modulo two are respectively the flags of $I\triangle J$ and the empty set in the first product, and of $I$ and $J$ in the second. Include the left and right boundary stubs in the underlying uncolored graph, counting two stubs at a common label. Every vertex has even total degree including its stubs. If no connected component meets both boundaries, interchange the colors in all components meeting the right boundary. This is a weight- and coefficient-preserving bijection between the two products, including the factorials, and the terms cancel. The two colors still obey the cutoff since their total weight is at most $T$.

Consider the remaining patterns, combining equal edges of the two colors by the Hermite product rule. Use the edge splitting bound proved in Lemma~\ref{web}. For clarity, assign a number $w$ to a square according to whether its surviving edge labels and boundary stubs occur on both sides, one side, or neither. The respective numbers are $0,1,2$. Use the same numbers $w$ for a row, with no boundary stubs. If $\nu=\log_p n$, the squared norm cost before the common coefficient $p^{-e}$ is $p^{\sum_{\rm squares} w+\nu\sum_{\rm rows} w}$ up to $(C(e+q+\log n))^{Ce}$. That factor includes all patterns, product coefficients and block sizes here. The derivation uses only injective labeling and independence after coloring, so it applies directly after contraction.

Let $d$ be original incident edge weight before combining colors and $b$ the number of boundary stubs at a square. Give a square the score $(d+b)/2-w$ and a row the score $d/2-2w$. All scores are nonnegative integers. For a row this uses $d\ge4$ (because each visible row has even degree and its degree-two coefficient vanishes) if visible and $d\ge8$ if it disappears, because a vanished row needed both colors. For an invisible square without stubs, if it occurs then both colors are present and both degrees are even, so $d\ge4$ because each of the two colors contributes at least two incidences at an invisible square. A square visible on just one side has $d+b\ge2$ by parity after including the boundary stubs. Include isolated common boundary squares with their two stubs. The squared norm including the coefficient thus has exponent in base $p$ equal to
\begin{equation}\label{score}
        \frac{|I|+|J|}{2}-\sum\text{scores}
                       -(2-\nu)\sum_{\rm rows} w .
\end{equation}

We show that the scores total at least two for $C_2$. A row split between sides or a visible row with both colors already contributes at least two. Otherwise every visible row has a single color, lies wholly on one side and has lost no edge. A square incident to an invisible row has both colors originally. If visible it has $d+b\ge4$ by the two color parities, so it contributes at least one, and at least two if visible on both sides. Any path passing through an invisible row from the left to the right must enter and leave the invisible region through such squares. More explicitly, contract each connected component of the subgraph on invisible vertices. Its neighbors are visible squares since visible rows lost no edges. Connecting the two sides through it costs at least two, either on two different neighbors or on one visible on both sides.

If the total were less than two, a connection could therefore only pass through a single square visible on both sides of score one. This square has $d+b=2$ and has no invisible neighbor. Each component contains an even number of stubs, and with two on each side a mixed component forces both left stubs to belong to mixed components. There must be two edge-disjoint left-to-right paths, counting the external stubs as edges. Indeed one can take a simple such path, delete it, and then the remaining two stubs must still be connected by evenness. Both paths cannot use that single degree-two square. This proves the score claim. For $B_1$ there is one stub on each side, so they are connected by evenness and the same argument gives total score at least one, with no second color needed.

It remains to quantify the saving when the first two terms of \eqref{score} cancel. Write $s$ for the sum of scores and $w_R$ for the sum of the row costs. We have $e/2\le s+2w_R$ by summing the row and square charges. When $s$ exceeds the required score $s_*=1$ or $2$, the saving $s-s_*+(2-\nu)w_R$ is at least $(2-\nu)e/12$ since $1\le\nu\le2$ (the lower bound follows from the auxiliary dimension being at most the number of rows; the upper bound follows from the at-most-quadratic sample range) and $s-s_*\ge s/3$ because the integer score exceeds the required score, which is at most two. When $s=s_*$ and $w_R\ge1$ the same bound follows from $e/2\le2+2w_R$ by the preceding total-charge bound and the fact that the required score is at most two. When $w_R=0$ and $s=s_*$ there can be only one row of weight four in the pair calculation, and this case is impossible for $B_1$. The mixed pattern then has four distinct boundary leaves. Indeed each square has zero score, and no edges have vanished. A common boundary square would itself have positive score. The unique row must belong to the $G$ factor and its coefficient is $\He_4(1)=-2$ by the explicit fourth Hermite polynomial. Its contribution on disjoint pairs is exactly $-Q_1^\top Q_1$ on those entries, removed in $E_2$. For rigor one may remove the entire four-distinct-leaf pattern before splitting. The restriction of $Q_1^\top Q_1$ to overlapping pairs has norm at most
\[
         4p^{-2}\max_{ui}|H_{ui}|^2\|H\|_{\op}^2
                       +\max_I (Q_1^\top Q_1)_{II}.
\]
Sum over the shared coordinate and use its two incidences per pair, then correct the double-counted diagonal. This bound is $O(n(\log n)^2/p^2)$ in the required moments by Gaussian tails and the sphere net bound. These estimates, with $p^{-(2-\nu)e/12}=(n/p^2)^{e/12}$ (by the definition of the effective exponent) in squared norm for the other terms, absorb every $(C(e+q+\log n))^{Ce}$ factor by taking $A_0$ large. This proves the lemma.
\end{proof}

\subsection{Solving the correction equations}

The next map describes how a change in fourth moments affects the row equations with pair multipliers. We write the map from multiplier coefficients to squarefree fourth-degree coefficients, because its adjoint is the map that acts on the moment corrections. The admissible range of that adjoint is determined by the symmetry obtained when two row equations are multiplied in either order. This is the compatibility condition used after correcting the pair moments in the proof of Theorem~\ref{sharp}.
Let $d_2=\binom p2$ and index rows of matrices $F\in\R^{n\times d_2}$ by $u$. Define the linear map $\mathcal{T}$ to the degree-four squarefree coefficients by
\[
     \mathcal{T}(F)=\left[\sum_u (Q_1 z)_u (F z)_u\right]_{\text{squarefree degree }4}.
\]
The equality defines the correction map by retaining only coefficients on four distinct variables. Its coefficient-space inner product determines the adjoint used below.

Use Euclidean coefficient norms and let
$\mathcal{S}=\{F:FQ_1^\top\text{ is symmetric}\}$.
\begin{lem}\label{repair}
Except where a nonnegative polynomial of degree $O(\log n/\log\log n)$ and null $L^2$ norm at most $n^{-10}$ exceeds one,
\[
 \|Q_1Q_1^\top-I\|_{\op}\le1/10,\qquad
          \|\mathcal{T}(F)\|_2^2\ge \tfrac12\|F\|_{\F}^2
                  \quad(F\in\mathcal{S}).
\]
The first inequality is the constraint-Gram concentration bound. The second is the deterministic coercivity bound on the specified subspace, proved by the symmetrization calculation below.

Furthermore $\operatorname{range}(\mathcal{T}^*)=\mathcal{S}$ because the kernel of the correction map consists exactly of the skew coefficient directions, and the finite-dimensional adjoint range is its orthogonal complement and every $R\in\mathcal{S}$ has a preimage under $\mathcal{T}^*$ of norm at most $\sqrt2\|R\|_{\F}$.
\end{lem}
\begin{proof}
We first give the estimates on $H$ and their polynomial tests. For a column index $l$, let $\mathcal{K}_l$ denote the matrix defined in the next display, with row and column indices each consisting of a row index and an auxiliary coordinate. In addition to the Gram bound in the statement use
\begin{align*}
 &\max_{ui}|H_{ui}|\le(\log n)^2,\quad
   \|H\|_{\op}\le \sqrt n(\log n)^2,\quad
          \max_u\|h_u\|^2\le2p,\\
 &\max_l \|\mathcal{K}_l\|_{\op}\le 1/100,\qquad
 (\mathcal{K}_l)_{(u,k),(v,j)}
       =p^{-2}\one_{u\ne v}\one_{j,k,l\ {\rm distinct}}
               \sum_{i\notin\{j,k,l\}} H_{ui}H_{uj}H_{vi}H_{vk}.
\end{align*}
The coordinate bound follows from Gaussian tails. The matrix-norm bound follows from the Gaussian norm estimate. The row-norm bound follows from chi-square concentration. The auxiliary matrix bound follows from the graph-splitting estimate described next. The equality defines the auxiliary matrix. The first indicator removes coinciding rows.

For the Gram bound, its diagonal entries are $p^{-2}((\sum_i H_{ui}^2)^2-\sum_i H_{ui}^4)$ and concentrate around one by the chi-square tail and Gaussian maxima. Its off-diagonal is the four-edge pattern on two distinct rows and two distinct squares, with the two rows on opposite boundaries. In the splitting estimate, if both rows stay on their respective sides the squared cost is $n^2$. If one splits, the cost is at most $np^2$, and if both split at most $p^2$. For $\mathcal{K}_l$ the row vertices $u,v$ have prescribed left and right sides, squares $k,j$ have prescribed left and right sides, and $i$ is internal. Both unsplit rows force all squares to occur on both sides. With just one split row at least one external square occurs on both sides. With both split all three squares together cost at most $p^3$ in squared norm. Thus for either matrix the $L^q$ norm of the operator norm of the indicated pattern is at most
\[
       (C(q+\log n))^C p^{-2}
           (n+\sqrt n\,p+p^{3/2})
\]
for $2\le q\le C'\log n$ (the lower order includes the second moment; the upper order covers the logarithmic trace tests), by the splitting estimate in Lemma~\ref{web}. Excluding column $l$ simply reduces the label set. This bound is at most $(\log n)^{-10}$ for large $A_0$. The same small bound holds for the scalar Gram diagonal errors and $\|h_u\|^2/p-1$ by chi-square concentration.

To test each bound for a polynomial matrix $M_0$ at threshold $b_1$, take $\tr[(M_0M_0^\top/b_1^2)^q]$ with $q=\lceil C_1\log n/\log\log n\rceil$, and use the scalar counterpart for entries. For the Gram deviation one may use its diagonal and off-diagonal separately at threshold $1/20$. For the row norms use the centered squared norms. Standard scalar Gaussian and net bounds give $L^{4q}$ norms at most $C\sqrt{\log n}$ for individual entries and $C\sqrt n$ for $\|H\|_{\op}$. Thus each ratio has $L^{4q}$ norm at most $(\log n)^{-1}$ for large $n$. The dimension losses and the number of tests are polynomial in $n$, so summing gives the asserted degree and second norm by choosing $C_1$ large.

\smalltitle{Identify the correction map on its admissible subspace.} The probabilistic work is complete at this point. The remaining argument is deterministic under the displayed bounds; in particular, it must respect the linear dependencies caused by commuting the constraints. Put $a_{u,ij}=H_{ui}H_{uj}/p$ for ordered $i\ne j$ (this excludes diagonal coefficients fixed by the Boolean equations), and write $b_{u,kl}=F_{u,\{k,l\}}/\sqrt2$ for ordered $k\ne l$ (this again excludes diagonal pair coordinates), taking both diagonals zero. Set
\[
            W_{ijkl}=\sum_u a_{u,ij} b_{u,kl}.
\]
This equality defines the ordered four-index array used to express the correction map and its symmetrization.

In this notation $Q_1 z$ and $Fz$ use the ordered arrays divided by $\sqrt2$. For pairwise distinct indices, the coefficient in $\mathcal{T}$ is twelve times the average of $W$ over the 24 permutations. Orthogonal symmetrization, using symmetry within each pair, gives the exact formula
\begin{equation}\label{six}
 \|\mathcal{T}(F)\|^2=
   \sum_{i,j,k,l\ {\rm distinct}}
       \left(W_{ijkl}^2+W_{ijkl}W_{klij}
                              +4W_{ijkl}W_{ikjl}\right).
\end{equation}
The equality follows by orthogonal symmetrization over the four distinct indices. Symmetry within each pair leaves the identity pairing, the interchange of the two pairs, and four cross pairings.

Without the distinctness requirement the first sum is at least $0.9\|F\|_{\F}^2$ by the Gram bound. The second is $\tr((FQ_1^\top)^2)\ge0$ (because the matrix being squared is symmetric on the specified subspace) on $\mathcal{S}$. Restoring distinctness changes each of these two sums by $o(1)\|F\|_{\F}^2$. For instance the squared mass with $i=k$ is at most
\[
      p^{-2}\|H\|_{\op}^2\max_{ui}|H_{ui}|^2
                            \sum_{u,i,l} b_{u,il}^2,
\]
by applying $H^\top\operatorname{diag}(H_{\cdot i})$ for each fixed $i,l$ and omitting any diagonal outputs. This is $o(1)\|F\|_{\F}^2$. Use the other three identifications and Cauchy--Schwarz for the exchanged term.

For the last sum before its factor four, terms with $u\ne v$ give quadratic forms of $\mathcal{K}_l$ on $(b_{u,kl})_{u,k}$, so they are bounded below by $-\|F\|_{\F}^2/100$. The terms with $u=v$ give
\[
 \frac1{p^2}\sum_{u,i,l:\ i\ne l} H_{ui}^2
 \left[\left(\sum_{j\ne i,l}H_{uj} b_{u,jl}\right)^2
                      -\sum_{j\ne i,l} H_{uj}^2 b_{u,jl}^2\right].
\]
The outer sum excludes the first and last indices from coinciding. The inner square excludes the two fixed indices from the remaining pair. The subtracted diagonal sum has the same restriction, so the expression counts precisely distinct middle indices.

The negative part is at most $2p^{-1}\max_{ui}|H_{ui}|^2\|F\|_{\F}^2$ in absolute value. Formula \eqref{six} proves the lower bound. Finally, with $K$ ranging over skew-symmetric matrices, $\mathcal{S}^\perp$ consists of $KQ_1$, by the adjoint of the skew-part map. For these inputs $\mathcal{T}$ vanishes as the two constraints commute. Thus its kernel equals $\mathcal{S}^\perp$, and the preimage claim follows by singular values.
\end{proof}

\subsection{Completing the proof of Theorem~\ref{sharp}}
Here are details of a single polynomial failure test. In addition to the test of Lemma~\ref{repair}, use the sum of the following terms. Fix a sufficiently large positive constant $C_2'$. For each positive weight $e\le T$ (this includes all retained original-weight layers) take the layers of $B_1-I$, $E_2$ and $F_0-1$. For each such matrix or scalar $R_e$ include
\[
     q_e=\left\lceil\frac{C_2'\log n}{e\log\log n}\right\rceil,
            \qquad
            (100T)^{2q_e}\tr[(R_e R_e^\top)^{q_e}].
\]
The equality chooses each trace power inversely proportional to its original weight, keeping total polynomial degree within the stated bound.
\par

Here use the scalar interpretation in dimension one. Each $L^2$ norm is at most $p^2(100T\eta^e)^{2q_e}$ by Lemma~\ref{centerlemma} and \eqref{entrysharp}. Next include $n^{40}$ times the sum of the squares of all entries in the weight tail of $E_2$, and all residuals
\[
                cF_0+Q_1 f,\qquad c f^\top+ Q_1 G .
\]
The residuals have $L^4$ norm at most $n^{-100}$ entrywise for sufficiently large $C_0$. Indeed the calibration identity makes every residual orthogonal to degree $\le T-2$. Only layers of weights at least $T-3$ can survive this projection. Apply \eqref{entrysharp} to these layers in $L^4$, use Cauchy--Schwarz for the quadratic multipliers in $L^2$, then project and use hypercontractivity at degree $T+2$ to get $L^4$. The loss $n^{O(1)}3^{(T+2)/2}$ is absorbed. All terms together have the claimed norm for large fixed constants and degree $O(T+\max e q_e)=O(\log n/\log\log n)$ by the chosen truncation and the weight-adjusted trace powers.

\smalltitle{Correct second moments before fourth moments.} Suppose the test is at most one. Then $|F_0-1|\le1/100$ (because the accepted scalar layer tests bound the total normalization error), $\|B_1-I\|_{\op}\le1/100$ (because the accepted matrix layer tests bound the total linear-block error), $\|E_2\|_{\op}\le1/50$ by summing the retained-layer errors and the controlled tail, and both residuals have Frobenius norm at most $n^{-20}$. Keep $F_0$ fixed. Correct $f$ to $\bar{f}$ to solve $Q_1\bar{f}=-cF_0$. The correction has norm at most $2n^{-20}$ by the Gram bound. Use these corrected pair entries to update all overlapping entries of $G$, obtaining $G'$. The Frobenius change is at most $2p^2 n^{-20}$. Now
\[
                  R=-c\bar{f}^\top-Q_1 G'
\]
This equality defines the residual after correcting second moments and their overlapping pair entries. Only fourth moments on four distinct indices remain available to remove it.

The residual has norm at most $n^{-15}$ by the row norm bounds, and $RQ_1^\top=F_0 cc^\top-Q_1G'Q_1^\top$ (by substituting the residual definition and the corrected constant-multiplier equation) is symmetric. By Lemma~\ref{repair} take a four-set vector of norm at most $\sqrt2 n^{-15}$ whose image by $\mathcal{T}^*$ is $R$. Add this vector to the four-set moments. By the definition of $\mathcal{T}$ this changes $Q_1G'$ by exactly $R$, without changing any overlapping entries. Write $\bar{G}$ for the resulting matrix. All changes to either moment block have Frobenius norm at most $n^{-10}$.

\smalltitle{Use exact annihilation to preserve positivity.} The corrected centered matrix $\bar{C}=F_0\bar{G}-\bar{f}\bar{f}^\top$ annihilates $Q_1^\top$ by the two exact equations. It is within $1/10$ of $I-Q_1^\top Q_1$ in operator norm. Indeed the corrected first block remains close to $I$, and $\|f\|\le 2p$ (by the entry bounds inherited from the linear moment block) already follows from the entries of $B_1$. On $\ker Q_1$ this proves strict positivity. On the orthogonal complement $\bar{C}$ vanishes. The Schur complement at $F_0$ now proves positivity of the even moment block, and the odd block stays positive by the bound on $B_1$. Divide all moments by $F_0$. Products in the sign quotient give the equations for $s_i^2=1$ (these are the unit-scaled Boolean equations encoded by the repeated-index moments), the residuals give all even multipliers through degree two for the row equations, and odd multipliers vanish by parity. This proves \eqref{papexact}.

When $n\le p^{2-\beta}$, the powers of $\log n$ in all pattern losses can be absorbed into $p^{\beta e/100}$ for fixed weights. Thus one can replace $\eta$ in the two layer estimates by $p^{-c\beta}$ and take $T,q_e$ sufficiently large constants depending only on $\beta$. In the proof of Lemma~\ref{repair} use fixed trace powers as well, replacing the two logarithmic slack factors in the bounds on $\max|H_{ui}|$ and $\|H\|$ by $p^{\beta/100}$. All ratios then save a fixed power of $p$, and the collision errors are still $o(1)$. This proves the last assertion.

\subsection{Transferring the tests}
Fix $K=1000$ in Theorem~\ref{test}. In the polynomial construction take $\nu=5/4$, so $n\le p^\nu$ for $p=\lceil n^{4/5}\rceil$. Let $m$ be a fixed trace power, chosen below. Use $\cP(H)$ and the nonnegative scalar
\[
       \mathcal{B}=\tr(S-I)^{2m}+\tr(J-\lambda_L I)^{2m}
                      +\tr(S_0-I)^{2m},\qquad m=100 .
\]
The first equality defines the sum of nonnegative even trace-power tests for the three compressed matrices. The second fixes a sufficiently large even-moment parameter independent of dimension.

Their $L^2$ norms under the joint null are at most $2 n^{-Kr}$ and $3p n^{-m/10}$ by Lemma~\ref{sketchlem}. As polynomials in $A$, their degrees are $O(rL)$ and their numbers of matrix-power factors are $O(r)$. Indeed each factor of $U$ contributes an entry of $F_L(A)$, each factor of $S$ or $J$ contributes an entry of $F_L(A)^2$ or $AF_L(A)^2$, and $P_0$ has constant degree. Summing over auxiliary indices and averaging over $G,G_0$ preserves these bounds.

In Theorem~\ref{raw} replace $A$ by $Y$ in the sketch and the tests throughout. Apply the ordinary moment inequality directly, taking $c_0$ small enough that their degrees are at most $D$. In Theorem~\ref{main16} let $\ell$ be a small positive filter exponent and $a$ a still smaller positive level exponent. Take $L=\lfloor n^\ell\rfloor$ with a sufficiently small fixed $\ell>0$. Apply \eqref{smoothineq}, taking $r\le c\min(D/\log n,n^a)$ (this is the available level range from the smoothing and affine-plane lemmas) with $a<\ell$ (this leaves the filter scale above the relaxation-level scale) and $a+\ell<a_1$ (this keeps their product within the polynomial range of the smoothing theorem), and reducing $\ell$ for the bounds on $r,L$ in the two lemmas. In either case Markov's inequality gives, with probability $1-o(1)$,
\begin{equation}\label{passed}
      \cP(H)\le1,\qquad
      \max\{\|S-I\|,\|J-\lambda_L I\|,\|S_0-I\|\}\le n^{-1/50}.
\end{equation}
The first inequality follows by Markov's inequality for the nonnegative failure polynomial. The second follows by the even trace-power tests and the Gaussian concentration estimates.

For the second assertion a failed bound implies $\mathcal{B}\ge n^{-2m/50}$ because failure of a norm bound forces the corresponding even trace power above this threshold. The common exceptional set in \eqref{smoothineq} is charged once. Existence of a good auxiliary draw suffices for each input.

Let $b$ denote the trace order for the following upper-bound test. Use $\tr(C_b(A)^2)$, with $b=\min(\lfloor D/2\rfloor,\lfloor n^{a_3}\rfloor)$ in the raw setting, and $b=\lfloor n^{a_3}\rfloor$ in the smoothed setting, for small fixed $a_3>0$ (a small positive exponent permits a polynomial trace order). Its null $L^2$ norm is $O(n)$ by \eqref{absmon}, and it contains no matrix-power factors. Thus except with probability $o(1)$ it is at most $n^3$. The Chebyshev growth formula yields
\begin{equation}\label{upper}
       V_r(A)\le\lambda_{\max}(A)\le\|A\|\le
             2+C((\log n)/b)^2 .
\end{equation}
The first inequality uses the positive-semidefinite second-moment matrix of trace equal to the dimension. The second follows from the definition of the operator norm. The third follows from the Chebyshev trace test and its exponential growth outside the spectral edge.

Take $D/\log n$ sufficiently large in the raw case. In particular $\|A\|\le3$ (by the preceding spectral bound, choosing the logarithmic degree constant sufficiently large in the raw case) on the events in use. The same argument applies to the opposite edge. In the smoothed case take $a_3<a_1$ as well, so the degree $2b$ of the spectral test fits in Theorem~\ref{smooth}. For the raw theorem fix each admissible $L$ and take the largest allowed $r$ for that $L$. The failure probability for the three compressions is at most $Cpn^{-m/10+2m/50}=O(n^{-26/5})$ by Markov's inequality, since $m=100$ and $p=\lceil n^{4/5}\rceil$. The other failure polynomial costs at most $C n^{-Kr}$. Both bounds are summable over the at most $n^{a_0}$ filters after decreasing $a_0$. The spectral test is common to all of them. Restricting the functional for each filter gives every smaller level simultaneously.

\subsection{The actual top eigenspace after smoothing}\label{sec:top}
We now prove a sharper lower bound than one gets from the polynomial filter. Fix $0<\delta<1/12$, put $p=\lceil n^{2/3+\delta}\rceil$, and use the generalized dimension range in Theorem~\ref{test}. Let $V$ be a uniformly random orthonormal frame of the top $p$-dimensional eigenspace of $A$. Draw an independent standard Gaussian $n$-by-$p$ matrix $G_0$ and set
\[
                       H=V(G_0^\top G_0)^{1/2}.
\]
The equality defines the auxiliary matrix by combining the orthonormal frame with an independent Gaussian radial factor.

Under $Q$, the frame is Haar, so $H$ has exactly independent standard Gaussian entries. With $K=1000$ take the polynomial of Theorem~\ref{test} and define $F(A)=\E[\cP(H)\mid A]$. It has $\|F\|_{L^2(Q)}\le n^{-Kr}$ (by conditional Jensen applied to the affine-plane failure-polynomial bound under the Gaussian polar law) and belongs to $\mathcal{A}_{C_K r}$. Indeed conditional frame moments of total order $b$ are polynomials of degree at most $b/2$ in entries of the top projector. Expose the frame columns in order and integrate them out in reverse order. A uniform unit vector in a $d'$-dimensional subspace with projector $P'$ has zero odd moments and moment of order $2j$ equal to the sum over pairings of products of entries of $P'$ divided by $d'(d'+2)\cdots(d'+2j-2)$, by Gaussian polar coordinates. Substitute $P'=VV^\top$ minus the outer products of the previously exposed columns (this subtracts the exposed orthogonal directions from the full selected-subspace projector). Each new outer product costs just two earlier slots. This proves the claim by induction, followed by averaging the independent radial factor. The closure argument after Theorem~\ref{angular} then applies.

Let $a$ be a sufficiently small positive level exponent. For $r\le c_\delta\min\{D/\log n,n^a\}$ (this ensures that the averaged test lies in the angular comparison class) with sufficiently small constants, \eqref{angularineq} transfers this test. Markov's inequality applied to the transferred nonnegative failure test gives $\cP(H)\le1$ with probability $1-o(1)$, charging $\mathcal{E}^c$ separately. Independently, $\|G_0\|\le2\sqrt n$ with probability $1-o(1)$ by the net estimate of Lemma~\ref{sketchlem} with identity covariance. By GOE rigidity \cite{eyy}, under $Q$ the $p$th largest eigenvalue is at least $2-C(p/n)^{2/3}$ with probability tending to one, and the spectral norm is at most $2+n^{-2/3+\delta}$ with probability tending to one. These assertions also follow under the alternative when $\chi_D\le1$ (this bounded advantage is sufficient because the null probabilities of the spectral failures vanish): apply \eqref{angularineq} to the indicators of the two failure events, whose $L^2(Q)$ norms tend to zero. Let $\lambda_*$ denote the spectral threshold chosen in the next display. Hence the actual sketch satisfies
\[
 H^\top(A-\lambda_*I)H\succeq0,\qquad
        \lambda_*=2-C(p/n)^{2/3},\qquad \|H\|\le2\sqrt n.
\]
The first inequality follows because the columns lie in the selected top eigenspace. The equality chooses a lower bound on its smallest eigenvalue using the spectral quantile estimate. The final inequality follows from orthonormality of the frame and the independent Gaussian radial norm bound.

The degree bound here has no polynomial approximation cost for the eigenprojector. Only its number of factors matters.

\smalltitle{Sharper choice for degree four.}
Under $D\ge\lfloor\log^2 n\rfloor$ (this moment degree accommodates the logarithmic-degree exact correction test) take $p=\lceil n^{1/2}(\log n)^{A_0}\rceil$ (this auxiliary dimension satisfies the nearly quadratic sample-size condition) and use the failure polynomial in Theorem~\ref{sharp}. Its conditional mean has second norm at most $n^{-5}$ and belongs to $\mathcal{A}_{O(\log n/\log\log n)}$ by the same integration. This is within the allowed path count for every fixed $\rho$ and sufficiently large $n$. For $D\ge C\log n$ (this weaker moment assumption is the logarithmic-budget case) take instead $p=\lceil n^{1/2+\delta}\rceil$ (this dimension gives a fixed power saving below the quadratic sample threshold), using the constant-degree version with $\beta=2-1/(1/2+\delta)>0$ (the equality identifies the power saving supplied by this dimension choice; positivity follows from the positive dimension slack). In both cases the same argument gives an exact degree-four functional and $\lambda_*=2-C(p/n)^{2/3}$ by the lower bound on the smallest selected eigenvalue. For the upper bound we will instead use the degree-four constraints directly in Section~\ref{sec:fourupper}.
\section{Enforcing the objective inequality with square multipliers}\label{sec:flip}
Assume $\|A\|\le3$. In the raw setting \eqref{passed} implies that the sketch has $\|H\|\le2\sqrt n$ by the compressed Gram concentration and the fixed inverse-square-root approximation and the following inequality, with the threshold $\lambda_*$ specified in the display:
\[
 H^\top (A-\lambda_* I)H\succeq0,\qquad
                    \lambda_*=\lambda_L-10n^{-1/50}.
\]
For any unit vector $u$, the compression bounds give $u^\top (J-\lambda_*S)u\ge(10-1-|\lambda_*|)n^{-1/50}>0$. Congruence with the remaining sketch factors gives the matrix inequality. The equality chooses a spectral reserve larger than the compressed-matrix errors.
\par

In the smoothed setting use the bounds of Section~\ref{sec:top} with its own $\lambda_*$ instead. Let $L$ be supplied by Theorem~\ref{test} or, in the sharper degree-four setting, Theorem~\ref{sharp}. Put $x=Hv$ and on squarefree monomials set $\ell_0(x_I)=L(\prod_{i\in I}h_iv)$. Write $D(x)=x^\top Ax/n$. Let $\delta$ be the positive error allowance specified below. We show in the monomial bases
\begin{equation}\label{approx}
    (\ell_0(x_I x_J))_{|I|,|J|\le r}\succeq -\delta I,\qquad
    (\ell_0((D-\lambda_*)x_I x_J))_{|I|,|J|\le r-1}
                    \succeq -\delta I,\quad \delta=n^{-500r}.
\end{equation}
The first degree restriction specifies the full moment matrix. Its matrix inequality follows by comparing the positive unreduced moments with their Boolean reductions. The second degree restriction leaves room for the quadratic objective constraint with square multipliers. Its matrix inequality follows by the same reduction of the positive matrix of the objective constraint. The equality fixes the error allowance; the residual exponent absorbs all entry counts and reduction coefficients.

Before Boolean reduction in $x$, the first matrix is positive by substitution. The second is positive if the subtracted term is $\lambda_*\sum_i x_i^2/n$, since after substitution the difference is a sum of squares of linear forms. To reduce, telescope one repeated pair at a time. Each error is a row constraint $g_u$ times a product of at most $2r-2$ row forms. The coefficient norm of the latter is at most $(pn^2)^{2r}$, and reductions in $v$ can only decrease this bound. There are at most $r$ removals and the sum of absolute quadratic coefficients is at most $4n^2$. Finally each matrix has order at most $n^{2r}$. The error from $n^{-1000r}$ therefore fits inside \eqref{approx}.

Mix $\ell_0$ with the uniform sign functional in proportion $2\delta$. Its moment matrix is the identity, and on the uniform cube $|D-\lambda_*|\le6$ by the operator-norm bounds on the objective matrix and the chosen threshold. For a reduced polynomial $q$, write $\widehat{q}$ for its coefficient vector in the squarefree monomial basis. Hence the resulting normalized functional $\ell$ is positive on squares through degree $2r$ and
\begin{equation}\label{almostloc}
       \ell((D-\lambda_*)q^2)\ge -14\delta\,\|\widehat{q}\|_2^2
                \qquad(\deg q\le r-1)
\end{equation}
The inequality follows by mixing with the uniform-sign functional, normalizing, and bounding the change in the objective constraint with square multipliers. The degree restriction keeps the localized square within the domain.

A small negative eigenvalue in this last matrix matters. A second repair will provide an interior point.

\begin{lem}[Independent flips]\label{flip}
Let $\epsilon=n^{-1/3}$, $\sigma=\sqrt\epsilon$, $\beta=\sqrt{1-\epsilon}$. Let $\omega_i$ be independent signs of mean $\beta$. Define $\ell'(f)=\E_\omega\ell(f(x\circ\omega))$. For $2\le r\le n^{1/10}$ and sufficiently large $n$,
\[
 \ell'(q^2)\ge n^{-5r}\|\widehat{q}\|_2^2 \quad (\deg q\le r),\qquad
 \ell'((D-\lambda_*+20\epsilon)q^2)
      \ge n^{-6r}\|\widehat{q}\|_2^2 \quad (\deg q\le r-1).
\]
The first positivity bound follows from the invertible triangular expansion in independent signs. The first degree restriction covers the full moment matrix. The second positivity bound follows from the energy expansion and the reserved noise slack. Its degree restriction leaves room for the objective constraint with square multipliers.
The ranges ensure every tested square has an available moment.

\end{lem}
\begin{proof}
Write $a_i=(\omega_i-\beta)/\sigma$. Let $S,T$ range over subsets of the ambient coordinate set. The $a_S$ are an orthonormal product basis. For $f=q(x\circ\omega)=\sum_S f_S(x)a_S$, put
$\|f\|^2=\E_\omega\ell(f^2)=\sum_S\ell(f_S^2)$. If $d=\deg q$, the coefficients are
\[
           f_S=\sigma^{|S|}\sum_{I\supseteq S}
                  \beta^{|I|-|S|}\widehat{q}_I x_I .
\]
The equality is obtained by expanding each sign as its mean plus its centered, normalized component and collecting equal product-basis terms. The subset restriction selects exactly the containing sets in the triangular subset expansion.

Inverting by inclusion-exclusion,
$\widehat{q}_I x_I=\sum_{S\supseteq I}(-\beta)^{|S|-|I|}\sigma^{-|S|} f_S$. For a fixed superset $J$ of $I$, the coefficient after substitution is $\beta^{|J|-|I|}\sum_{I\subseteq S\subseteq J}(-1)^{|S|-|I|}$, which is one for $J=I$ and zero otherwise.
The operator norm of this inverse is at most $n^{2r}\sigma^{-r}$ by counting rows and columns, and $\ell(x_I^2)=1$ by the Boolean equations and normalization of the functional. Positivity gives the ordinary Hilbert space inequality for these polynomial vectors modulo zero seminorm. This proves the first bound.

For $d\le r-1$ (this leaves one degree for multiplication by a coordinate) put $g_i=x_i f$. In the same seminorm, $\sum_i\|g_i\|^2=n\|f\|^2$ because each squared coordinate is one in the Boolean quotient. The term in the quadratic energy linear in $a_i$ involves
\[
       B=\sum_i\langle a_i x_i f,(Ax)_i f\rangle.
\]
This equality defines the mixed term in the quadratic-energy expansion; the following argument bounds it by the number of active sign coordinates.

Multiplication by $a_i$ connects $S$ and $S\cup\{i\}$ with coefficient one and has diagonal coefficient $\E a_i^3$ on sets containing $i$. The two off-diagonal orientations contribute equally since
$\ell(x_i f_S(Ax)_i f_T)=\ell(x_i f_T(Ax)_i f_S)$ by commutativity. Place the factor $x_i$ on the endpoint whose set contains $i$. Now
\[
  \sum_{i,S\ni i}\ell((x_i f_S)^2)\le d\|f\|^2,\qquad
  \sum_{i,S}\ell(((Ax)_i f_S)^2)\le 9n\|f\|^2 .
\]
The first inequality counts at most the polynomial degree many present indices in each basis term. The second follows from the squared operator-norm bound and positivity of the moment functional.

The latter uses $A^2\preceq9I$ because the operator norm of the objective matrix is at most three and $\deg f_S\le r-1$ because the sign expansion preserves the degree bound on the test polynomial. Cauchy--Schwarz on the two sums and $|\E a_i^3|\le2/\sigma$ (by direct evaluation of the centered third moment of a two-point sign variable) give
$|B|\le3(2+2/\sigma)\sqrt{dn}\|f\|^2$.

Also $\sum_i\|a_i x_i f\|^2\le(2n+10d/\sigma^2)\|f\|^2$ by separating the terms with $i$ absent and present, using $a_i^2=1+(\E a_i^3)a_i$ by the two-point identity for a centered unit-variance random variable. Expanding the energy in $x\circ\omega$ gives the lower bound
\begin{align*}
 \ell'(D q^2)\ \ge\ &
      \beta^2\lambda_*\|f\|^2-14\delta\|\widehat{q}\|_2^2\\
 &-\left(24\sqrt{d/n}+6\sigma^2+30d/n\right)\|f\|^2.
\end{align*}
The inequality follows by expanding the noisy quadratic objective: the original objective constraint with square multipliers bounds its constant part, the mixed-term estimate bounds its linear part, and the norm estimate bounds its quadratic part.

For the first term we applied \eqref{almostloc} separately at each sign vector $\omega$; sign changes preserve the coefficient norm. The linear term uses $2\beta\sigma B/n$. The quadratic term uses $A\succeq-3I$ (because the objective matrix has operator norm at most three) on the vector $(a_i x_i f)_i$. Since $\lambda_*\le2$ by the choice of threshold, the reserved $20\epsilon$ absorbs these losses. Indeed, $d\le n^{1/10}$ implies $\sqrt{d/n}\le n^{-9/20}=o(\epsilon)$. The loss from $\beta^2\lambda_*$ is at most $2\epsilon$, and the quadratic noise costs $6\epsilon+o(\epsilon)$. The remaining slack is at least $10\epsilon$ for large $n$. Thus the coefficient of $\|\widehat q\|_2^2$ is at least $10\epsilon n^{-5r}-14n^{-500r}\ge n^{-6r}$ uniformly for $r\ge2$.
\end{proof}

\smalltitle{Completing the two transfer theorems.}
In the smoothed setting Lemma~\ref{flip} gives feasibility at $2-C(p/n)^{2/3}-20n^{-1/3}$, which is at least $2-n^{-2/9+\delta}$ for all sufficiently large $n$ since $p=\lceil n^{2/3+\delta}\rceil$. For the two sharper choices in Section~\ref{sec:top}, the same formula is at least $2-(\log n)^{C'}n^{-1/3}$ and $2-n^{-1/3+\delta}$ respectively, increasing $C'$ or $n$ as necessary. Intersect the two high-probability events for the largest admissible level $R$ and the sharper construction at level two. To obtain the stated numerical margin at each $r\le R$, first restrict the auxiliary functional of Theorem~\ref{test} to degree $2r$. Its constraint errors are at most $n^{-1000R}\le n^{-1000r}$ by the order of the levels. Now perform Boolean reduction, mixing and the flips separately at level $r$. This gives the $n^{-6r}$ localized margin of Lemma~\ref{flip} at that level on the same event. The raw construction uses this order of operations for each filter as well. The upper bound follows from Theorem~\ref{thm:fourupper} below, since every higher-degree witness restricts to a degree-four one. In the raw setting it gives feasibility at $\lambda_L-10n^{-1/50}-20n^{-1/3}$. Together with \eqref{upper} this proves Theorem~\ref{raw}. In the raw bound one may choose the cap $n^{a_3}$ on $b$ before choosing $a_0<a_3$ (this choice leaves room for the raw spectral trace order). In the smoothed bound choose $a<a_4$ (this choice keeps the final relaxation exponent inside the angular theorem) sufficiently small for Theorem~\ref{test} with $\nu=(2/3+\delta)^{-1}$ and for Lemma~\ref{flip}. To get the lower inequality for $-A$ replace $Y,W$ by their negatives, which preserves the hypotheses.

\smalltitle{Finite precision.}
In the reduced basis all moments are in $[-1,1]$ by the two-by-two principal minors (write every set of size at most $2r$ as a symmetric difference). There are at most $n^{4r}$ coordinates. Rounding the input and the moments, keeping the empty moment exactly one, to absolute error $n^{-20r}$ changes each matrix by at most $n^{-10r}$ in operator norm for large $n$, by the entrywise bound, $\|A\|\le3$ by the common spectral event, and the matrix orders. Thus the lower certificate survives rational rounding at bounded thresholds, which suffice by monotonicity. In the other direction, even if both matrices are allowed additive PSD tolerance $n^{-10r}$, the linear block of the first plus $n^{-10r}I$ is PSD with trace $n(1+n^{-10r})$. The constant entry of the second then gives $t\le\lambda_{\max}(A)+O(n^{-10r})$ (by the degree-two trace bound and the stated entrywise feasibility tolerance) for exactly normalized moments. This specifies a weak-feasibility interpretation with $O(r\log n)$ fractional bits, including polynomial bit precision at degree four.

\smalltitle{Which thresholds remain unresolved?}
For $D=\lfloor\log^2 n\rfloor$ in the smoothed model this proves that the normalized critical values concentrate near two under both hypotheses. In particular the two distributions agree asymptotically on every threshold with the stated slack, including thresholds tending to two at a sufficiently slow polynomial rate. The proof controls neither fluctuation laws for the SDP value nor arbitrary functions of a complete optimal solution. The critical scale in \eqref{matched} leaves logarithmic factors undetermined.

\section{A matching exponent for the degree-four upper bound}\label{sec:fourupper}

The following upper bound also holds if only the expected objective is tested. The exponent matches the exact feasibility construction up to logarithms.

\begin{thm}[Degree-four loss]\label{thm:fourupper}
Under the smoothed hypotheses of Theorem~\ref{main16} with $D\ge\lfloor\log^2 n\rfloor$ (this degree hypothesis supports the logarithmic-degree obstruction test), both for the null and for the alternative, with probability tending to one
\[
  \sup_\ell \ell(x^\top A x/n)\le 2-\frac{n^{-1/3}}{(\log n)^C}.
\]
The inequality is the theorem's upper-bound conclusion. The proof derives a contradiction from a larger value by spectral localization, quadratic-feature conditioning, and the two index exchanges.

The supremum uses only normalization, Boolean reduction and positivity on squares through degree four. For every fixed $\gamma>0$, the weaker hypothesis $D\ge C_\gamma\log n$ already gives a loss of at least $n^{-1/3-\gamma}$ for a sufficiently large constant $C_\gamma$. Both conclusions hold also for $-A$.
\end{thm}

We give details of the exchange of tensor indices that produces this exponent. Let $p$ be near $\sqrt n$ from below. Consider a Gaussian frame $H$ at the spectral edge, an auxiliary coefficient vector $s$, and a spectral remainder $z$. If the loss were too small, we could express $x$ as $Hs+z$ with that remainder small. The centered quadratic features of the rows of $H$ are well conditioned since $n$ exceeds $p^2$ by a logarithmic factor. The Boolean equations then force a large correlation between these features and $z_i(Hs)_i$. In bounding the squared correlation, the same degree-four moment allows an exchange of two indices. Applying this principle a second time controls interactions between very different spectral scales.

\subsection{An estimate for two Gaussian blocks}
We write $a\lesssim_{\log} b$ when $a\le(\log n)^C b$ for a fixed constant $C$. In this proof $n^{0.45}\le p\le\sqrt n$, $p\le h\le l\le 4n$. Let $H$ have independent standard normal entries in dimension $n$ by $p$, let $e_i$ denote the $i$th standard coordinate vector in the ambient space, put $v_i=H^\top e_i/\sqrt p$, and set
\[
 W_i=v_i v_i^\top-I/p,\qquad
 T_{i,bcd}=v_{ib}v_{ic}v_{id}
       -p^{-1}(v_{ib}\delta_{cd}+v_{ic}\delta_{bd}+v_{id}\delta_{bc}).
\]
The first equality defines the centered quadratic feature. The second defines the centered cubic feature by subtracting its three linear contractions.

Let $B_h,B_l$ be independent Gaussian matrices with $n$ rows and $h,l$ columns and entries of variance $1/n$, independent of $H$. When $h=l$ the same matrix may be used twice. The next matrix has row indices consisting of a block-column index and an auxiliary-coordinate index, and column indices of the same form for the second block. Thus the block indices range over their respective columns, and each auxiliary index ranges over the $p$ coordinates. Form the rectangular matrix
\begin{equation}\label{matm}
 M_{\alpha a,\beta b}
   =\sum_{i\ne j}\sum_{c,d=1}^p
       (B_h)_{i\alpha}(B_l)_{j\beta}T_{i,bcd}T_{j,acd}.
\end{equation}
The equality defines the two-block coefficient matrix. The row restriction removes the diagonal terms handled separately. The coordinate sum runs through the full auxiliary dimension.

For a matrix on pairs write $K^\Gamma_{\beta b,\delta e}=K_{\beta e,\delta b}$. We need a bound tested on vectors of quadratic monomials. Let $u$ and $w$ be the two arrays in the next supremum, consisting of vectors in a common real Hilbert space, with each sum of squared norms at most one. Require the Gram matrix of the second array to be invariant under partial transpose. We define the following deterministic quantity over all such arrays:
\[
 \Lambda(M)=\sup \left|\sum_{\alpha,a,\beta,b}M_{\alpha a,\beta b}
                 \langle u_{\alpha a},w_{\beta b}\rangle\right|.
\]
The supremum over admissible arrays is convex in $M$, as a supremum of absolute linear functionals.

Write $G_w$ for the Gram matrix of the second array. By Cauchy--Schwarz and invariance of $G_w$ under partial transpose,

\begin{equation}\label{pptineq}
 \Lambda(M)^2\le \|(M^\top M)^\Gamma\| .
\end{equation}
The inequality is Cauchy--Schwarz followed by the invariance of the second Gram matrix under partial transpose; the trace identity immediately below makes this step explicit.

Indeed the squared norm after applying $M$ to $w$ is $\tr(M^\top M G_w)=\tr((M^\top M)^\Gamma G_w)$ by self-adjointness of partial transpose for the trace inner product and the imposed Gram symmetry.

\begin{lem}[Two index exchanges]\label{lem:ppt}
With high probability
\[
                  \Lambda(M)\lesssim_{\log} (hl)^{1/4}/p^{3/2}.
\]
The inequality follows from the decoupled second-moment estimate and the partial-transpose Cauchy--Schwarz bound proved below.

There is a nonnegative polynomial in the Gaussian inputs of degree $O(\log n/\log\log n)$, of null $L^2$ norm at most $n^{-10}$, whose value at most one implies this estimate. For any fixed $\zeta>0$ (positive exponent slack absorbs every fixed logarithmic loss), replacing the logarithmic factor by $n^\zeta$ permits constant degree depending on $\zeta$.
\end{lem}

\begin{proof}
Randomly partition the row indices into two classes by independent fair bits. Restrict $i$ to the first and $j$ to the second and multiply by four in expectation. Replace $H$ by the normalized sum of three independent copies, conditioning on that sum. In each row the conditional expectation of the product of three coordinates from different copies, each divided by $\sqrt p$, is $3^{-3/2}T_{i,bcd}$. This follows by expanding around the conditional means $v_i/\sqrt3$, since each conditional cross covariance is $-I/(3p)$. The rows in the two classes are disjoint. Let $B,D$ be the restrictions of the two Gaussian blocks to the indicated row classes. Let $X,Y,S,T',U,V'$ be six arrays with independent centered Gaussian entries of variance $1/p$, on the corresponding classes. All eight arrays are mutually independent before conditioning, including when the original two blocks coincide; primes in array names are labels. Thus $M$ is $108$ times the conditional expectation of a matrix $N$ of the following form, including the random partition in the expectation:
\begin{equation}\label{decoupled}
 N_{\alpha a,\beta b}
   =\sum_{i,j} B_{i\alpha}D_{j\beta} X_{ib}Y_{ja}
                       \langle S_i,T_j'\rangle \langle U_i,V_j'\rangle .
\end{equation}
The equality defines the decoupled matrix. The independent row partition and the cubic Gaussian conditional-expectation identity relate its conditional mean to the original matrix.

For arbitrary deterministic inputs the conditional construction still gives the algebraic identity, by adding centered conditional Gaussian residuals to the specified means.

We prove
\begin{equation}\label{squarebound}
 \big\|\|(N^\top N)^\Gamma\|\big\|_{L^q}
                    \lesssim_{\log}\sqrt{hl}/p^3
                    \qquad(2\le q\le C_0\log n)
\end{equation}
The norm bound is proved by separating four-distinct-row contributions from repeated-row contributions. The lower moment order includes the second moment. The upper order supplies all logarithmic trace tests.
The former use the separator estimate, and the latter use positive matrix comparisons.

The moment range permits each fixed constant $C_0$. We recall explicitly the elementary Gaussian matrix estimate used below. For a fixed network of independent standard Gaussian arrays, one per edge, label the vertices in sets of given sizes. Each edge uses the entry indexed by the labels of its endpoints. Sum the product over internal labels and retain the left and right boundary labels as matrix indices. Write $m_v$ for the range size of vertex $v$, and let $\mathcal{D}$ range over vertex sets meeting every path from the left boundary to the right boundary; boundary vertices are allowed in such a set. The operator norm in $L^q$ is at most a logarithmic factor times
\[
 \left(\frac{\prod_v m_v}{\min_{\mathcal{D}}\prod_{v\in\mathcal{D}}m_v}\right)^{1/2},
\]
Range restrictions may be imposed by coordinate projections. To see this, apply the rectangular Gaussian matrix series inequality \cite[Chapter 4]{tropp} conditional on all other arrays. The two square functions are the norms of horizontal and vertical concatenations of the coefficient matrices, costing $O(\sqrt{q+\log n})$ at each step since all dimensions are polynomial. Repeat until each edge's index is placed on one side. Include the original boundary indices. Each vertex seen on both sides forces equal labels, and after permuting indices the matrix is a direct sum over these shared labels of all-ones rectangles, with possible zero rows and columns. Its norm is the square root of the product of the sizes of the vertices seen on just one side. The shared vertices separate the boundaries. This proves the estimate for the fixed networks used here. All vertices occur in at least one index. We use $n$ as an upper bound for restricted row ranges, which only increases the bound as seen from the one-sided product formula.

Write the two copies of the pair $(i,j)$ in $N^\top N$ as $(i,j),(k,t)$. \smalltitle{Four distinct row indices.} First consider $i\ne k,\ j\ne t$. Further split each of the two row classes independently into two parts and take $i,k$ in different prescribed parts, and likewise $j,t$, multiplying by sixteen in expectation. Each occurrence of each array now uses a different independent row block. This makes the preceding estimate applicable without any constraint on coincidences among column labels.

Here is the entire network after partial transpose. It has four row vertices $i,j,k,t$ of size $n$. There are two length-two paths from $i$ to $j$ and two from $k$ to $t$, each with its own internal vertex of size $p$, from the two inner products. There is a path from $i$ to $k$ through the summed index $\alpha$ of size $h$, and one from $j$ to $t$ through $a$ of size $p$. On the left boundary are $\beta$ of size $l$ attached to $j$ and $b$ of size $p$ attached to $k$. On the right are $\delta$ of size $l$ attached to $t$ and $e$ of size $p$ attached to $i$. The reversal of the last two size-$p$ attachments is the partial transpose.

\begin{figure}[t]
\centering
\begin{tikzpicture}[every node/.style={font=\small},v/.style={draw,circle,inner sep=3pt},b/.style={draw,rectangle,inner sep=4pt}]
\node[v] (i) at (0,3) {$i:n$};
\node[v] (j) at (0,0) {$j:n$};
\node[v] (k) at (5,3) {$k:n$};
\node[v] (t) at (5,0) {$t:n$};
\node[v] (h) at (2.5,3) {$\alpha:h$};
\node[v] (a) at (2.5,0) {$a:p$};
\node[v] (p1) at (-.6,1.5) {$p$};
\node[v] (p2) at (.6,1.5) {$p$};
\node[v] (p3) at (4.4,1.5) {$p$};
\node[v] (p4) at (5.6,1.5) {$p$};
\node[b,label=above:{right}] (e) at (-1.8,3) {$e:p$};
\node[b,label=below:{left}] (be) at (-1.8,0) {$\beta:l$};
\node[b,label=above:{left}] (bb) at (6.8,3) {$b:p$};
\node[b,label=below:{right}] (de) at (6.8,0) {$\delta:l$};
\draw (e)--(i)--(h)--(k)--(bb);
\draw (be)--(j)--(a)--(t)--(de);
\draw (i)--(p1)--(j);\draw (i)--(p2)--(j);
\draw (k)--(p3)--(t);\draw (k)--(p4)--(t);
\end{tikzpicture}
\caption{The index network for the distinct-row terms of $(N^\top N)^\Gamma$. Circles represent summed indices; the annotation after a colon is the range size. Each circle marked only by $p$ represents a different internal index. Rectangles are output indices, and ``left'' and ``right'' specify their matrix sides independently of their positions on the page. The partial transpose places the size-$p$ boundary indices at the opposite row vertices. The separator calculation uses precisely these incidences.}
\label{fig:network}
\end{figure}

Figure~\ref{fig:network} displays the index sets and their boundary incidences. Every separator has product at least a constant times $lp$. If it uses a row vertex it also needs another vertex, because the paths through $(j,t)$ and through $(k,i)$ between the corresponding boundary pairs are disjoint. If it uses a size-$l$ endpoint, it must also cut the other path. Otherwise the four row vertices remain, with $j,k$ attached to the left and $t,i$ to the right unless a size-$p$ boundary endpoint was deleted. The $j,t$ path costs $p$. If $i$ lies on the opposite side from $j$, or $k$ from $t$, their two paths cost $p^2$ and one must also cut the $k,i$ boundary path at cost at least $p$. More formally assign the surviving components to the two sides, arbitrarily for components with no boundary. In the remaining assignment $i$ is with $j$ and $k$ with $t$, forcing both size-$p$ boundary endpoints and the $h$ vertex into the cut. In either case $p^4\ge lp$ since the dimension hypothesis gives $p^3\ge4n\ge l$ for large $n$. The product of all ranges is $n^4p^7 h l^2$. Restoring the normalizations of the sixteen entries gives the bound
\[
              (\log n)^C (n^4p^7 h l^2/(lp))^{1/2}/(n^2p^6)
                       =(\log n)^C\sqrt{hl}/p^3 .
\]
The equality cancels the range factors with the sixteen Gaussian-entry normalizations; the separator contributes the displayed denominator.

\smalltitle{Repeated row indices.} For the terms with $i=k$, partial transpose changes nothing, because the external $p$-coordinates contribute $X_{ib}X_{ie}$. Put $L_{ij}=\langle S_i,T_j'\rangle\langle U_i,V_j'\rangle$ and $F_{ia,jb}=X_{ib}Y_{ja}L_{ij}$. Before the transpose the sum of these terms is a positive matrix bounded in norm by
\[
                   \max_i\|B_{i,*}\|^2\,\|F\|^2\,\|D\|^2.
\]
Indeed summing on the shared $\alpha$ for the same row gives precisely this diagonal weight between the two copies of $F$. The three norms before squaring are at most logarithmic factors times $\sqrt{h/n},\sqrt{n/p^3},1$ respectively in every indicated moment. For the middle bound the two row vertices of $F$ are opposite boundary vertices, $a$ is attached to $j$, $b$ to $i$, and the two inner products connect $i$ to $j$. The total range product is $n^2p^4$ and a separator costs at least $np$. Indeed removing a row requires one further cut, and keeping both rows forces both boundary leaves and both middle labels into the cut. Normalize by $p^3$. The other bounds are Gaussian row and operator norm bounds.

For $j=t$ the two external $l$-coordinates contribute $D_{j\beta}D_{j\delta}$ symmetrically, so again partial transpose has no effect. Let $K_j$ denote the compressed matrices specified below. These terms sum to
\[
      \sum_j (D_{j,*}^\top D_{j,*})\otimes
             \big(\|Y_{j,*}\|^2 K_j^\top K_j\big),
         \qquad K_j=B^\top\diag(L_{*,j})X .
\]
The equality defines the compressed matrix in the displayed repeated-row sum.

Its norm is at most $\|D\|^2\max_j\|Y_{j,*}\|^2\|K_j\|^2$, with the maximum on the product. The row inner products have maximum $O((\log n)^C/\sqrt p)$ in the requisite moments by conditioning on one vector and using Gaussian tails. Thus $\|\diag(L_{*,j})X\|\lesssim_{\log}\sqrt n/p^{3/2}$ by Gaussian norm bounds conditional on the two independent row-product factors. On its at most $p$-dimensional range, the independent $B^\top$ has norm at most $(\log n)^C\sqrt{h/n}$, since $h\ge p$ by the standing block-dimension hypothesis. All maxima over polynomially many indices have these same logarithmic bounds by using moments at least $\log n$ and H\"older's inequality. Both repeated-row estimates therefore cost only $(\log n)^C h/p^3$. The intersection is itself positive and unchanged by the transpose, and is bounded by the $i=k$ sum in positive order. Inclusion-exclusion proves \eqref{squarebound}.

\smalltitle{Encode failure by a nonnegative polynomial.} Finally let $a=(hl)^{1/4}/p^{3/2}$, $q=\lceil C_1\log n/\log\log n\rceil$, and take a sufficiently large fixed $C_2$. Use the following polynomial in the original inputs, where the expectation is only over the auxiliary partition and conditional residuals:
\begin{equation}\label{pptpoly}
         \E_{\rm aux}\tr\left[
            \left(\frac{(N^\top N)^\Gamma}{a^2(\log n)^{C_2}}\right)^{2q}
                         \right].
\end{equation}
This is nonnegative, of degree at most $32q$. Its null $L^2$ norm is at most $n^{-10}$ by Jensen, \eqref{squarebound} with moment $4q$, and the dimension $lp$. If its value is at most one, \eqref{pptineq}, convexity and the conditional expectation identity give the desired bound with a constant factor $108$ and logarithmic factor $(\log n)^{C_2/2}$. With denominator $a^2 n^{2\zeta}$ one can instead take a sufficiently large fixed $q=q(\zeta)$. This proves the lemma.
\end{proof}

\subsection{A Gaussian expansion adapted to the eigenbasis}
Let $J$ be a sufficiently large fixed logarithmic reserve. Write $p=\lfloor\sqrt n/(\log n)^J\rfloor$ and $\Delta=(p/n)^{2/3}$. We describe auxiliary random matrices whose column spans are adapted to the spectral subspaces. Start under the GOE. Take a standard Gaussian $n$-by-$4n$ matrix. Its first $p$ columns form $H$. Group the subsequent columns in blocks of widths $p,2p,4p,\ldots$, stopping the doubling at the first prefix width $m\ge n/4$. Thus $n/4\le m<n/2$ (the lower bound is the stopping condition; the upper bound follows because the preceding prefix had half the current width) for large $n$, and each regular block has width equal to the length of the preceding prefix. Use all $4n-m$ remaining columns as one last block. Divide each block other than $H$ by $\sqrt n$ to give the matrices $B_h$. For each prefix through $m$ couple its span to the corresponding top eigenspace by the thin QR construction. Explicitly, take the randomly signed ordered eigenframe, multiply its first $m$ columns by an independent triangular Gaussian QR factor with positive diagonal, and use independent Gaussian entries on the last block. Under the GOE these matrices have exactly the independent laws just used. The same prescription defines them under the smoothed alternative.

Write $\lambda_j$ for the $j$th largest eigenvalue of $A$. The following conclusions hold simultaneously with high probability in both models.
\begin{enumerate}
\item The largest eigenvalue is at most $2+o(\Delta)$, and $2-\lambda_j\ge c(j/n)^{2/3}$ (by GOE eigenvalue rigidity away from the first projection block) for $j>p$ (this excludes the first block, whose small edge fluctuations are handled separately), in decreasing order.
\item All prefix matrices through $m$, after scaling their entries by $1/\sqrt n$ relative to standard Gaussians, have singular values in $[c,C]$. The last block projected onto the complement of the prefix span has all its nonzero singular values in $[c,C]$ and spans that complement. Also $\|B_h\|\le C$ (by Gaussian rectangular norm bounds and the chosen block normalizations) for all blocks.
\item Writing $\operatorname{vec}$ for vectorization in an orthonormal basis of symmetric matrices, for the map $\mathcal{W}$ with rows $\operatorname{vec}(W_i)^\top$, acting on symmetric matrices with the Frobenius inner product,
\begin{equation}\label{frame4}
       \frac{n}{p^2}I\preceq \mathcal{W}^\top\mathcal{W}
                 \preceq\frac{3n}{p^2} I,\qquad \max_i\|v_i\|\le2 .
\end{equation}
The lower matrix bound follows from covariance of the centered quadratic features and concentration. The upper matrix bound follows from the same concentration estimate. The row bound follows from chi-square concentration and a union bound.

\item Lemma~\ref{lem:ppt} holds for every pair of blocks, including equal blocks.
\end{enumerate}
The first two statements follow from rigidity, Theorem~\ref{angular} and the Gaussian singular value bounds. For the prefix this uses only the independent triangular factor, and for the last block it holds conditionally on every prefix. For \eqref{frame4}, the covariance of one row on the symmetric space is $2I/p^2$ by Gaussian fourth moments. The row norm is bounded by five on $\|v_i\|\le2$. Truncate there, center the outer products, and apply matrix Bernstein \cite{tropp}. Their summed variance norm is $O(n/p^2)$ since the square of each truncated positive outer product is bounded by a constant times itself. The discarded tail is exponentially small in $p$ even in moments $O(\log n)$ by the chi-square bound. Let $q$ be a positive moment order at most a fixed constant times $\log n$. Consequently
\[
 \left\|\left\|\frac{p^2}{n}\mathcal{W}^\top\mathcal{W}-2I\right\|\right\|_{L^q}
       \le C\left(\sqrt{(q+\log n)p^2/n}+(q+\log n)p^2/n\right)
\]
The inequality is matrix Bernstein after truncating the centered quadratic rows, followed by integration of its tail. The covariance and bounded-row calculations just above specify its variance and norm parameters.

This estimate holds under the Gaussian law for moment orders up to a constant times $\log n$. A trace of an even power of order $C\log n/\log\log n$ tests the two matrix bounds with null $L^2$ norm $n^{-10}$ or smaller. For the row lengths test $\sum_i(\|v_i\|^2-1)^{2q}$ with the same choice, using chi-square moments. This gives polynomial tests for the last two statements by adjoining \eqref{pptpoly} for all block pairs.

For explicit transfer, average the sum of these nonnegative polynomials over the auxiliary variables and column signs. It is a polynomial in the eigenframe of degree $O(\log n/\log\log n)$ before sign averaging. Pairing column occurrences puts the average in $\mathcal{A}_{O(\log n/\log\log n)}$ as in Theorem~\ref{angular}, and Jensen bounds its null $L^2$ norm by $o(1)$. Thus \eqref{angularineq} and Markov give the simultaneous conclusions, charging the exceptional event separately. The estimates therefore hold for the joint draw. Since the final upper bound is a statement about $A$ alone, this suffices.

\subsection{The Boolean equations force a large quadratic correlation}
Let $f$ be a vector of polynomials of degree at most two. For a normalized degree-four Boolean functional $\ell$ write $\|f\|_\ell^2=\ell(\sum_i f_i^2)$ for vector polynomials of degree at most two, flattening matrices when necessary. This is a seminorm by positivity. We use identities and inequalities in this seminorm only. For a nonnegative scalar bound $b$, if $g$ is a vector of linear polynomials with $\ell\|g\|^2\le b$ and $s$ is a linear image of $x$ with operator norm at most $C/\sqrt n$, then
\[
                 \ell(\|g\|^2\|s\|^2)\le C^2 b.
\]
The inequality follows by multiplying the sum-of-squares bound for the second linear map by the square of each component of the first vector, then using the Boolean equations.

Indeed $(C^2/n)\|x\|^2-\|s\|^2$ is a sum of squares of linear forms, and $\|x\|^2=n$ (by summing the Boolean equations with all allowed quadratic multipliers) holds with all quadratic multipliers.

Let $\epsilon_0$ be a sufficiently small fixed positive constant. Suppose $\ell(x^\top A x/n)\ge2-\epsilon_0\Delta$ (this is the objective hypothesis that the proof will contradict) for a sufficiently small fixed $\epsilon_0>0$. For the projection $P_j$ onto the first $j$ eigenvectors, rigidity gives
\[
        \ell\|(I-P_j)x\|^2\le C\epsilon_0 n (p/j)^{2/3}\quad (j\ge p)
\]
The norm inequality follows from the spectral gap beyond the selected prefix and the assumed objective loss. The index restriction stays outside the first projection block.

The preceding estimate holds for all sufficiently large dimensions. Let $s$ be the coefficient vector in the initial Gaussian frame and let $t_h$ be the coefficient vector in block $h$. Denote the resulting main component by $y$ and the remaining component by $z$. We construct these vectors by the following expansion:
\begin{equation}\label{blockexp}
             x=Hs+\sum_h B_h t_h=:y+z
\end{equation}
The first equality is the linear expansion in nested Gaussian frames. The final defining equality separates its main component and its tail.

The coefficient vectors in this expansion depend linearly on $x$. For the last block use the minimum-norm right inverse after projecting off the prefix of length $m$, applied to $(I-P_m)x$. Then solve for the first $m$ coefficients in the scaled prefix matrix. Each coefficient block has operator norm at most a constant in this scaled system, so the map $x\mapsto s$ has norm $O(1/\sqrt n)$. Moreover
\begin{equation}\label{tailco}
          \ell\|t_h\|^2\le C\epsilon_0 n (p/h)^{2/3},
          \qquad \ell\|z\|^2\le C'\epsilon_0 n .
\end{equation}
The first inequality uses spectral localization and the bounded coefficient maps on the nested frames. The second uses the triangle inequality and the geometric sum of the block scales.

For a regular block, the coefficient map vanishes on the first $h$ eigenvectors by the prefix span property and uniqueness. For the last block $m$ is within a constant factor of its width. This proves the first estimate, and the second follows by the triangle inequality and geometric summation.

Put $a_i=z_i y_i$. The identity $y_i^2=p\langle W_i,ss^\top\rangle+\|s\|^2$ by substituting the definition of the centered quadratic row feature and $\ell\|y\|^2\ge (1-O(\sqrt{\epsilon_0}))n$ (by the reverse triangle inequality and the tail-seminorm bound) imply
\[
    \|ss^\top\|_\ell=\sqrt{\ell\|s\|^4}\ge\ell\|s\|^2\ge c_0 .
\]
The equality expands the Frobenius norm of the rank-one matrix. The first inequality is pseudoexpectation Cauchy--Schwarz with the constant polynomial. The final lower bound follows from the lower image norm and the upper norm of the Gaussian frame.

Here $\|H\|\le C\sqrt n$ by the Gaussian frame norm estimate, and $\ell(\|s\|^4)=O(1)$ by the linear map bound. We need to center the scalar part even though $\ell\|s\|^2$ need not be exactly one. We have
\begin{equation}\label{centererr}
     \big\|\|s\|^2-1\big\|_\ell\le O(\sqrt{\epsilon_0})+o(1).
\end{equation}
The inequality follows by comparing the auxiliary coefficient norm to the norm of its image, then comparing that image to the Boolean vector; the two errors are controlled by the Gaussian Gram bound and the spectral remainder.

Indeed $\|H^\top H/n-I\|=o(1)$ by the triangular factor and the choice $p=o(n)$. Thus replacing $\|s\|^2$ by $\|y\|^2/n$ costs $o(1)$ in this seminorm, by diagonalizing and bounding the square by the squared norm error times $\|s\|^4$ as a sum-of-squares inequality. For $\|y\|^2-\|x\|^2=-\langle z,x+y\rangle$ (by the difference-of-squares identity and the decomposition of the vector into its main part and tail) apply the sum-of-squares Cauchy--Schwarz inequality and the linear map bound to $(x+y)/\sqrt n$, using \eqref{tailco}.

Now
\[
  a_i=(x_i y_i-1)-(y_i^2-1),\qquad
  \sum_i\ell\bigl((x_i y_i-1)^2\bigr)=\sum_i\ell(z_i^2) .
\]
The first equality uses the definition of the componentwise main-tail product. The second uses the Boolean equations after substituting the tail.

Applying $\mathcal{W}^\top$, the main term from $y_i^2$ is $p\mathcal{W}^\top\mathcal{W}\operatorname{vec}(ss^\top)$ of seminorm at least $c_0 n/p$. The two errors are at most $(O(\sqrt{\epsilon_0})+o(1))n/p$ by \eqref{frame4}, \eqref{tailco} and \eqref{centererr}. We conclude, also using the upper frame bound on $y_i^2$, that
\begin{equation}\label{corrbig}
        \|\mathcal{W}^\top a\|_\ell\ge c n/p,\qquad
                 \sum_i\ell a_i^2=O(n).
\end{equation}
The first inequality retains the quadratic-feature main term after subtracting the two controlled errors. The second bounds the product vector by the rowwise feature identity and the preceding fourth-moment bound.

\begin{prop}[Recovery from fourth moments]\label{prop:forced}
On the common frame event, let $\ell$ be any normalized positive degree-four Boolean functional. Use the decomposition \eqref{blockexp} and $a_i=z_i y_i$ as above. Put $e=\ell\|z\|^2/n$ for the residual mass and $\xi=\|H^\top H/n-I\|$ for the frame error. Define a matrix-valued quadratic polynomial $R$ by
\[
 \operatorname{vec}(R)=-p^{-1}(\mathcal W^\top\mathcal W)^{-1}\mathcal W^\top a .
\]
The inverse exists by \eqref{frame4}. Uniformly for $e\le1$,
\[
 \|R-ss^\top\|_\ell\le C(\sqrt e+\xi).
\]
Thus when the residual mass vanishes, the mixed products of the main component and the remainder recover the whole quadratic matrix in the degree-four seminorm.
\end{prop}
\begin{proof}
Write $d_i=x_i z_i$. Boolean reduction and the row identity for $y_i^2$ give
\[
 a=-p\mathcal W\operatorname{vec}(ss^\top)+(1-\|s\|^2)\mathbf 1-d,
 \qquad \|d\|_\ell^2=ne .
\]
The first identity follows from $a_i=x_i y_i-y_i^2$ and Boolean reduction of $x_i y_i=1-x_i z_i$; the second sums the identities obtained by replacing $x_i^2$ with one. We make the length estimate explicit. The coefficient map from $x$ to $s$ has operator norm at most $C/\sqrt n$, and the map from $x$ to $y$ has bounded operator norm on the frame event. Positivity and Boolean normalization therefore give
\begin{samepage}
\[
 \ell(\|x+y\|^2/n)\le C,\qquad \ell(\|s\|^4)\le C.
\]
The first inequality applies the squared operator bound for the map from $x$ to $x+y$. For the second, the positive-semidefinite comparison of the squared coefficient norm with $C\|x\|^2/n$ can be multiplied by each squared coordinate of $s$; summing and applying that comparison once more bounds the fourth moment. All products have degree at most four.\par
\end{samepage}

Since $y=Hs$, the difference between Boolean length and coefficient length yields
\[
 \|1-\|s\|^2\|_\ell
 \le n^{-1}\|\langle z,x+y\rangle\|_\ell
       +\|s^\top(H^\top H/n-I)s\|_\ell
 \le C\sqrt e+C\xi.
\]
The first inequality is the seminorm triangle inequality applied to the difference of squared lengths. For the first term in the second inequality, the sum-of-squares Cauchy--Schwarz identity bounds the squared inner product by the product of squared lengths. The bounded map from $x$ to $x+y$ then bounds this product by $Cn\|z\|^2$ under the functional. For the other term, diagonalizing the symmetric Gram error bounds its squared quadratic form by $\xi^2\|s\|^4$, and the preceding fourth-moment estimate applies.

Let $K=(\mathcal W^\top\mathcal W)^{-1}\mathcal W^\top$ be the left inverse, whose operator norm is at most $Cp/\sqrt n$ by \eqref{frame4}. Applying this deterministic map to the vector identity gives
\[
 \|R-ss^\top\|_\ell
 \le p^{-1}\|K\|\bigl(\sqrt n\,\|1-\|s\|^2\|_\ell+\|d\|_\ell\bigr)
 \le C(\sqrt e+\xi).
\]
The first inequality uses the seminorm triangle inequality and the Euclidean length of the all-ones vector. The second substitutes the left-inverse bound, the length estimate, and the previously computed squared seminorm of $d$. The result is conditional on the actual residual mass of the functional; it makes no existence assumption about a near-maximizer at an excluded scale.
\end{proof}

\subsection{Two uses of commutativity and the contradiction}
For each row define the matrix $T_i s$ by contracting the first tensor index against $s$, and set
\[
             Z=\sqrt p\sum_i z_i T_i s
              =\sum_i a_i W_i-p^{-1/2}
                      \sum_i z_i(v_i s^\top+s v_i^\top).
\]
The first equality defines the contracted cubic sum. The second substitutes the cubic tensor and identifies its quadratic-feature contribution and linear contractions.

The second term has seminorm $O(\sqrt{\epsilon_0}\,n/p)$ because $\|\sum_i v_i z_i\|_\ell\le C\sqrt{n/p}\,\|z\|_\ell$ by the Gaussian frame norm bound acting on the tail polynomial vector, and the linear map bound permits multiplication by $s$. Hence
\begin{equation}\label{Zlarge}
                         \|Z\|_\ell^2\ge c' n^2/p^2.
\end{equation}
The inequality follows from the first bound in \eqref{corrbig} after subtracting the explicitly displayed lower-order linear-feature correction.

The terms with the same row index in the expansion of this square contribute only
\[
      \sum_i \|\sqrt p\,z_i T_i s\|_\ell^2
        \le C\sum_i\ell a_i^2+C p^{-1}\ell(\|z\|^2\|s\|^2)=O(n),
\]
The inequality uses the row-length bound and the explicit cubic-tensor decomposition. The final asymptotic bound uses the componentwise product estimate and the linear map bound.

In the other terms insert the block expansion of $z$ twice. For an ordered block pair $h,l$ the result is exactly
\[
     p\sum_{\alpha,a,\beta,b}M_{\alpha a,\beta b}\,
                    \ell\big((t_{h,\alpha}s_a)(t_{l,\beta}s_b)\big).
\]
Indeed the contraction of $T_i$ originally used $s_b$, while $z_i$ supplied $t_{h,\alpha}$. Moving $s_a$ to that side is the first index exchange. By symmetry we may assume $h\le l$. The degree-two polynomials form vectors under the inner product induced by $\ell$, after quotienting the null space. The Gram matrix of $t_{l,\beta}s_b$ is fixed by partial transpose since all factors commute. This is the second exchange, allowing the use of $\Lambda$ in Lemma~\ref{lem:ppt}. The absolute contribution is at most
\begin{align*}
  p\,\Lambda(M)
     \sqrt{\ell(\|t_h\|^2\|s\|^2)\ell(\|t_l\|^2\|s\|^2)}
   &\lesssim_{\log}
       p\frac{(hl)^{1/4}}{p^{3/2}}\,
            n\left(\frac{p^2}{hl}\right)^{1/3}\\
   &= n\left(\frac{p^2}{hl}\right)^{1/12}\le n .
\end{align*}
The first inequality applies Lemma~\ref{lem:ppt} and the block coefficient bounds in \eqref{tailco}. The equality combines the powers of $p$, $h$, and $l$: their respective exponents are $1/6$, $-1/12$, and $-1/12$. The last inequality uses $h,l\ge p$ by the standing block-dimension hypotheses, so the ratio inside the twelfth root is at most one.
\par

The summation itself costs no logarithmic power. In fact the regular widths double, and the last width exceeds the preceding prefix. Hence
\[
 \sum_{h,l}\left(\frac{p^2}{hl}\right)^{1/12}
 =\left(\sum_h(p/h)^{1/12}\right)^2
 \le \left(1+\frac{1}{1-2^{-1/12}}\right)^2 .
\]
The weights factor by block, and the bound sums a geometric series with one extra term for the last block. In particular a uniform multiplicative loss in Lemma~\ref{lem:ppt} enters the squared correlation estimate only once. All logarithmic powers are independent of $J$. Adding the equal-row contribution gives $\|Z\|_\ell^2\le n(\log n)^{C_3}$, contradicting \eqref{Zlarge} for $2J>C_3$ (this choice makes the lower bound on the cubic sum exceed its upper bound) with $J$ also large enough for \eqref{frame4}. This proves the logarithmic version of Theorem~\ref{thm:fourupper}. For its other version, let $\beta$ be a small positive dimension-loss exponent and take $p=\lfloor n^{1/2-\beta}\rfloor$ with $0<\beta<\min(0.05,3\gamma/2)$ (positive slack gives a power reserve in the final contradiction; the upper restriction simultaneously preserves the two-block lemma range and the requested spectral-loss exponent). Take $\zeta<\beta$ (this makes the polynomial norm loss smaller than the projection-dimension reserve) in the lemma and use fixed sufficiently large trace powers in all tests, including \eqref{frame4}. The upper estimate is now $O(n^{1+\zeta})$ by the same geometric sum, against a lower estimate of order $n^{1+2\beta}$. The angular degree is constant, so $D\ge C_\gamma\log n$ (this logarithmic degree is sufficient because all obstruction tests now have fixed degree) suffices. This finishes the proof.
\par

\smalltitle{Tolerance in the upper bound.}
In the reduced basis of distinct squarefree monomials through degree two the uniform signs have the identity moment matrix. A normalized functional whose degree-four matrix is bounded below by $-\xi I$ is converted to an exact positive one by adding $\xi$ times the uniform functional and dividing by $1+\xi$. The resulting expected objective differs in the upper inequality by $O(\xi)$ since $\|A\|\le 3$ (by the common spectral norm event) on the event used above. The constant entry of an objective constraint with square multipliers with the same tolerance loses at most another $\xi$. Thus the bound also applies with an additive $O(\xi)$ to weak feasibility with exact Boolean reduction and normalization.

\section{Adaptive access to eigenvectors}\label{sec:oracle}
Let $U$ be an orthogonal eigenvector frame of $A$, ordered according to $\Lambda$. Write $A=U\operatorname{diag}(\Lambda)U^\top$. Choose the signs of the eigenvectors independently and uniformly once and use the same $U$ throughout. Equivalently use any measurable frame and multiply on the right by an independent random sign diagonal. Under the null $\Lambda$ and $U$ are independent and $U$ is Haar. The convention matters for queries that are sensitive to signs. The results include all tests of the observations invariant under column sign changes.

\begin{thm}[Adaptive scalar observations]\label{adapt}
Use the notation and hypotheses of Theorem~\ref{angular}. There exist constants $a,b,c,C>0$ depending only on $\rho$ with the following property. Let $k$ be sufficiently large with $k\le c d_*/\log n$. An observer is given the entire ordered spectrum and may request $m\le a k$ (the observation budget leaves room for Fourier truncation and moment comparison) exact real numbers specified by real query vectors $u_i,v_i$ in the ambient space, of the form
\[
                      u_i^\top U v_i,\qquad u_i,v_i\in\R^n .
\]
Both vectors may depend measurably on the spectrum, private randomness and all preceding answers. The total variation distance between the two transcript laws, including the spectrum, is at most
\begin{equation}\label{adaptbound}
                    C e^{-b k}+e^{C k}\chi_D .
\end{equation}
The first term in this bound comes from Fourier truncation and the null transcript tail; the second comes from the conditional low-degree discrepancy multiplied by the volume factor. The proof tracks both contributions.

In particular when $D$ is of order $\log^2 n$ and the low-degree advantage decays faster than every inverse polynomial one can make $c_\rho\log n$ adaptive observations and still have distance $n^{-\Omega_\rho(1)}$.
\end{thm}

The right vector may select an eigenvector by index or mix the ordered columns. In particular the result covers adaptively chosen entries, even all from the same column. The observer may use an arbitrary measurable decision rule. This is a restricted access model. The single-eigenvector distinguisher in \cite{cl} has access to a whole vector.

\begin{cor}[A sufficient advantage for a growing transcript]\label{cor:advbudget}
With $a,b,c,C$ as in Theorem~\ref{adapt}, let $k$ tend to infinity subject to $k\le c d_*/\log n$. For any fixed $\eta>0$, if $\chi_D\le \exp(-(C+\eta)k)$, then every observer using at most $\lfloor ak\rfloor$ scalar measurements has transcript distance at most
\[
 C e^{-bk}+e^{-\eta k}.
\]
The second term results from multiplying the assumed advantage by the volume factor in \eqref{adaptbound}. More generally, when $\chi_D\to0$ and $d_*/\log n\to\infty$, one may take
\[
 k=\left\lfloor\min\left\{\frac{cd_*}{\log n},
                   \frac{\ln(1/\chi_D)}{2C}\right\}\right\rfloor ,
\]
interpreting the second entry as infinite at zero advantage. The first entry enforces the angular degree restriction, and the second bounds the amplified error by $\sqrt{\chi_D}$. Both entries diverge, so the transcript distance tends to zero.
\end{cor}
A constant bound $\chi_D\le1$ alone gives no such conclusion. The observer sees the entire spectrum from the start, and even a trace shift can have bounded, nonvanishing advantage. For example, translate the reference law by $a I/n$ for a fixed nonzero real $a$ of sufficiently small magnitude. The trace under the reference law is centered Gaussian of variance two. The likelihood ratio depends only on the trace and has second moment $\exp(a^2/2)$ by the Gaussian moment formula. Thus the centered advantage is at most $\sqrt{\exp(a^2/2)-1}$ by Cauchy--Schwarz, while after smoothing the trace still has mean $\rho a$ and variance two. A threshold halfway between the two means has a fixed positive distinguishing advantage without any scalar frame queries.

\begin{cor}[Quantum queries]\label{quant}
In the same model allow $q\le c d_*/\log n$ (this ensures that the acceptance polynomial lies in the permitted angular class) quantum queries to the unitary $U$ or $U^\top$, including controlled calls, with arbitrary spectrum-dependent intermediate operations. The distinguishing advantage is at most $\chi_D+2e^{-b d_*}$ for some $b,c>0$.
\end{cor}
\begin{proof}
For a fixed spectrum every final acceptance probability is a polynomial of degree at most $2q$ in frame entries. This follows by evolving an unnormalized density matrix on each branch. A query multiplies on two sides by linear or constant entries, all other operations are linear, and probabilities sum over outcomes. Equivalently one can defer the measurements. Averaging the once-chosen signs eliminates terms with an odd occurrence of any column. Pairing the remaining occurrences gives at most $q$ projector entries. The resulting acceptance function belongs to $\mathcal{A}_q$ by the closure argument and is between zero and one. Apply \eqref{angularineq} and add the exceptional probability.
\end{proof}

\subsection{Adaptive observations of rectangular blocks}
At step $i$, let an observer choose matrices $R_i$ and $S_i$ with $a_i$ and $b_i$ columns, respectively, and receive $R_i^\top U S_i$. The choices may depend on the spectrum, private randomness, and previously returned matrices. Let $M$ bound the sum of the products $a_i b_i$ over all steps.
\begin{cor}[Block observations]\label{cor:blocks}
Under the hypotheses of Theorem~\ref{adapt}, its total-variation conclusion holds for these block observations whenever $M$ lies within the scalar-observation budget of that theorem.
\end{cor}
\begin{proof}
Order each requested matrix's entries deterministically. Each is a permitted scalar observation, using one column of each chosen matrix. Expose them in that order while keeping the matrices fixed within the block. This is a permitted adaptive scalar policy and uses at most $M$ observations by definition. The block transcript is a measurable function of the scalar transcript, and total variation cannot increase under such a function. Thus Theorem~\ref{adapt} applies.
\end{proof}
The number of returned entries is the relevant cost. Charging only the ranks of the two measurement matrices would permit more information and requires a different argument. Independent measurement noise may be added afterwards by the same data-processing principle.

The proof of Theorem~\ref{adapt} is in Appendix~\ref{app:haar}. It first conditions on the revealed spectrum and separates the small set of spectra where the polynomial comparison is weak. A Fourier estimate for fixed projections of a Haar frame controls conditional densities. The last step integrates those bounds along histories of the adaptive policy.

\section{Stability, structural consequences, and open problems}\label{sec:consequences}
\subsection{Perturbing the objective matrix}
The feasibility formulation gives a deterministic stability statement independent of the Gaussian assumptions. It controls perturbations of the objective matrix while keeping the Boolean equations exact, and does not assert stability under arbitrary changes to the constraint ideal.
\begin{prop}[Operator-norm stability]\label{prop:stability}
Let $A$ and $B$ be symmetric matrices of dimension $n$, and let $r$ be a positive integer. Then
\[
 |V_r(A)-V_r(B)|\le \|A-B\|_{\op}.
\]
The inequality follows by adding a sum-of-squares certificate for the difference of the two objectives, as shown below. The same inequality holds for the optimal expected objective over normalized degree-$2r$ Boolean pseudoexpectations.
\end{prop}
\begin{proof}
Write $\eta$ for the operator norm of the matrix difference. The variational characterization of that norm makes $B-A+\eta I$ positive semidefinite. Factoring this matrix expresses its quadratic form as a sum of squares of linear forms. In the Boolean quotient,
\[
 \frac{x^\top Bx}{n}-(t-\eta)
 =\frac{x^\top Ax}{n}-t+
   \frac{x^\top(B-A+\eta I)x}{n}.
\]
The equality uses the Boolean identity that the squared Euclidean norm of $x$ is $n$. If a pseudoexpectation is feasible at threshold $t$ for $A$, multiply this identity by the square of any polynomial allowed in the objective constraint with square multipliers. The first term has nonnegative pseudoexpectation by feasibility. The last term has nonnegative pseudoexpectation because it is a sum of squares of polynomials of degree at most $r$. The same functional is therefore feasible at threshold $t-\eta$ for $B$. Taking suprema over feasible thresholds gives one direction; exchanging $A$ and $B$ proves the displayed inequality. For the expected-objective formulation, apply the same argument with the constant multiplier and take the supremum over the common feasible set.
\end{proof}
Consequently the cube-root bounds persist under any deterministic or data-dependent matrix perturbation whose operator norm is asymptotically smaller than the stated lower bound on the loss. This follows pointwise from Proposition~\ref{prop:stability}, without independence of the perturbation. It does not remove the logarithmic factors.

\subsection{A spectral constraint on near-optimal pseudoexpectations}
Let the eigenvalues of a symmetric matrix $A$ be denoted by $\lambda_1,\ldots,\lambda_n$ in nonincreasing order. For an integer $p$ strictly between zero and $n$, let $P$ project onto the span of the first $p$ eigenvectors. Let $g$ denote the positive difference between $\lambda_1$ and $\lambda_{p+1}$. Let $\ell$ be a normalized Boolean pseudoexpectation positive on squares of linear forms. Write $e$ for its expected normalized quadratic objective, and assume that its loss from $\lambda_1$ is at most a nonnegative number $u$.
\begin{prop}[Spectral localization]\label{prop:localization}
With this notation,
\[
 \ell\bigl(\|(I-P)x\|_2^2\bigr)\le \frac{nu}{g}.
\]
The inequality is obtained by applying the pseudoexpectation to a positive-semidefinite quadratic comparison.
\end{prop}
\begin{proof}
Spectral decomposition gives
\[
 \lambda_1 I-A\succeq g(I-P).
\]
The matrix inequality holds because its right side vanishes on the top subspace and the eigenvalue gap is at least the prescribed gap on its orthogonal complement.

Positivity on squares of linear forms therefore gives
\[
 g\,\ell\bigl(\|(I-P)x\|_2^2\bigr)
 \le \ell\bigl(x^\top(\lambda_1 I-A)x\bigr)
 =n(\lambda_1-e)\le nu.
\]
The first inequality applies the preceding matrix comparison. The equality uses normalization, the Boolean equations, and the definition of the objective value. The final inequality is the assumed objective-loss bound.
Division by the positive gap proves the claim.
\end{proof}
This proposition applies to every near-optimal pseudoexpectation and constrains its second-moment mass outside a top eigenspace. It does not classify its fourth moments; that would be a stronger structural statement.

\subsection{Questions left by the quantitative bounds}
\paragraph{Sharp constants and the affine-plane threshold.}
Removing logarithmic factors from the degree-four bounds requires simultaneous improvements to the exact moment construction and the two-block estimate. Proposition~\ref{prop:papbound} rules out feasibility above the Gaussian ellipsoid-fitting threshold. Whether the fourth-moment constraints force a lower threshold is open. We do not assert a critical constant for the number of equations. Higher sum-of-squares degrees require a separate analysis beyond the degree-four correction map.

\paragraph{The amount of smoothing and the observables.}
Corollary~\ref{cor:rho} allows a slowly vanishing noise sequence for angular comparison. An explicit rate for prescribed correlations tending to one requires estimates uniform in the smoothing time, in particular in the intermediate rigidity argument. Products indexed by paths and cycles have the contraction structure used in the coefficient bound; branching contractions can change that structure. A bounded-treewidth extension or unrestricted eigenvector access therefore does not follow automatically. Corollary~\ref{cor:blocks} gives one precise block-access consequence with an explicit entry budget.

\paragraph{Fluctuations, geometry, and stronger constraints.}
Concentration on a shrinking interval does not compare the laws of the optimized value inside that interval. A limiting law, a Kolmogorov-distance bound at the critical scale, and total-variation comparison of the optimized scalar values remain separate questions. Proposition~\ref{prop:localization} controls second moments. Proposition~\ref{prop:forced} recovers a specific matrix of quadratic products from the remainder, leaving open a classification of all fourth moments. Adding further valid constraints changes the relaxation and requires an analysis of its resulting threshold.

\paragraph{Non-Gaussian laws and constraint perturbations.}
Eigenvalue universality alone does not transfer the eigenvector-dependent estimates. A non-Gaussian extension needs quantitative comparison for those observables and the failure tests. Proposition~\ref{prop:stability} gives objective-perturbation stability, and the sign-flip argument supplies a finite-precision interior witness. Neither allows arbitrary perturbations of the Boolean ideal or all moment constraints. Those conditioning questions, and a sharp unsmoothed counterpart of the cube-root theorem, remain open.

\appendix
\section{Polynomial tests and graph estimates for Theorem~\ref{test}}\label{app:patterns}
We use the notation and the dimension restrictions of Section~\ref{sec:pap}. The estimates for individual graph patterns also enter the exact degree-four argument in Section~\ref{sec:exact}.
\subsection{Truncation and residuals}
Fix a nonnegative integer truncation $T$. For a nonnegative integer matrix $\xi$ with $n$ rows and $p$ columns, write $e=|\xi|$ for the sum of its entries, $\partial\xi$ for columns of odd sum, $d_u$ for row sums and $\xi!=\prod_{ui}\xi_{ui}!$. Define
\begin{equation}\label{pseudocal}
 L_T(v_I)=p^{-|I|/2}
 \sum_{\substack{|\xi|\le T,\ \partial\xi=I\\ d_u\ \mathrm{even\ for\ all}\ u}}
 \frac{\prod_u \He_{d_u}(1)}{p^{|\xi|/2}\xi!}
       \prod_{ui}\He_{\xi_{ui}}(H_{ui}),
 \qquad M_T=(L_T(v_Iv_J))_{|I|,|J|\le r}.
\end{equation}
The first equality defines the pseudocalibrated moments. The first summation restriction truncates total Hermite degree. The second restricts to the parity boundary of the requested monomial. The next equality defines the moment matrix in the reduced monomial basis. The last bound limits its row and column monomials to the declared degree.

Only even row sums are included in this formula. Nonzero row sums are then at least four because $\He_2(1)=0$ by the explicit second Hermite polynomial. Define the diagonal matrix $\Delta$ by $\Delta_{II}=p^{-|I|/2}$, which assigns the scaled-sign normalization to the monomial with index set $I$. The degree-zero term of $M_T$ is then $\Delta^2$.

Here is the calibration identity. Choose $v$ uniformly on the scaled sign cube and, conditional on $v$, take independent Gaussian rows with their components along the unit vector $v$ replaced by independent uniform signs. For a formal real vector $t$ in the auxiliary coordinate space, the Hermite generating function of one such row is
$\exp(-\langle t,v\rangle^2/2)\cosh(\langle t,v\rangle)$. Coefficient comparison and averaging over the signs of $v$ give \eqref{pseudocal} as the density coefficients weighted by $v_I$ through degree $T$. Thus for any polynomial $b(H)$ of degree at most $T$,
$\E_H b(H)L_T(v_I)=\E_{\rm planted} b(H)v_I$ by orthogonality of the Gaussian Hermite basis and the matching planted coefficients, with independent standard Gaussian $H$ on the left. In particular $L_T(g_u v_I)$ is orthogonal to degrees at most $T-2$.

In the rest of this section all random norms are under independent standard Gaussian entries. The exponent $\zeta$ below is a fixed positive decay margin depending on the constraint exponent $\nu$. For constants fixed in advance and $T=O_K(r)$, any $2\le q\le O_K(r\log n)$ (the lower moment order permits the Gaussian second-moment estimate; the upper order is sufficient for all failure tests and remains absorbable in graph decay) and $1\le e\le T+2$, the degree-$e$ piece of $L_T(v_I)$ has $L^q$ norm at most
\begin{equation}\label{smalltail}
                 p^{-|I|/2}p^{-\zeta e}
\end{equation}
for a fixed $\zeta>0$ (strict positivity comes from the fixed gap in the constraint-to-dimension exponent) and sufficiently small $\kappa$. Indeed for fixed $I$ there are at most $(Ce)^{Ce}n^{e/4}p^{e/2}$ choices of $\xi$: there are at most $e/4$ active rows, the odd columns are specified, and remaining active columns have degree at least two. Orthogonality, $\E \He_a(g)^2=a!$ by Gaussian orthogonality with the probabilists' Hermite normalization and $|\He_b(1)|\le(Cb)^b$ (by the explicit coefficient formula for the Hermite polynomial evaluated at one) bound the squared $L^2$ norm by $p^{-|I|}(Ce)^{Ce}p^{-(2-\nu)e/4}$. Hypercontractivity costs $(q-1)^{e/2}$ in norm. Reducing $\kappa$ absorbs both polynomial-in-$r$ factors raised to $O(e)$.
\par

For the constraint residual only the top four layers $e\ge T-3$ (because multiplication by a quadratic changes Hermite degree by at most two) can contribute to degrees above $T-2$. Multiplication by $g_u$ costs at most a polynomial in $n$ in $L^2$ by Cauchy--Schwarz, summing its $p^2+1$ terms. Projecting to the remaining degrees contracts $L^2$. Applying hypercontractivity once more, for $T$ a sufficiently large constant times $r$ we get
\begin{equation}\label{gres}
    \max_{u,I}\|L_T(g_uv_I)\|_{q}\le p^{-\zeta' T}
\end{equation}
The inequality follows because only the highest truncation layers can survive multiplication by a quadratic constraint and projection above the calibrated degree. Their Gaussian norms are bounded by the preceding layer estimate.

Here the positive exponent depends on $\nu$, and the index sets have cardinality at most $2r-2$. We may take a smaller $\kappa$ throughout. Equations \eqref{smalltail}--\eqref{gres} also give $\|L_T(1)-1\|_q\le p^{-\zeta/2}$ by summing the decaying nonconstant Hermite layers and $\|\|M_T\|_{\F}\|_q\le n^{3r}$ by counting entries.

\subsection{Removing paired leaves and estimating the error}\label{sec:web}
The following argument gives a norm estimate by original Hermite degree, which will allow a different trace power for each degree. We give the details because testing all layers with a single large power would cost an extra factor $r$.

\begin{lem}\label{web}
Let $T=O_K(r)$ and let $M=M_{T'}$ with $T'\ge T$ (this ensures that the higher matrix contains every required low layer) another fixed multiple of $r$. There is a symmetric polynomial matrix
\[
             N=\Delta\left(I+\sum_{e=1}^T R_e\right)\Delta
\]
The equality defines the comparison matrix by its rescaled layers. The sum begins with the first nonconstant layer; the identity supplies the constant layer.

Let $\gamma$ denote a fixed positive decay exponent, chosen after decreasing $\kappa$. Each layer has degree at most its index. For $2\le q\le C_K' r\log n$ with any fixed $C_K'$,
\begin{equation}\label{Rsmall}
    \big\|\|R_e\|_{\op}\big\|_q\le p^{-\gamma e}
\end{equation}
The inequality is obtained by eliminating pairs of degree-one boundary vertices and bounding each remaining graph matrix by its index splits, as proved below.

Moreover, for sufficiently large $T'$,
\begin{equation}\label{sandwich}
    \big\|\|M(M_T-N)M\|_{\F}\big\|_4
         \le n^{C(T+r)}p^{-\zeta' T'} .
\end{equation}
The inequality bounds the recorded constraint terms after multiplication by the higher-truncation moment matrix on both sides. The constraint residual supplies the decaying factor, and counting the remaining labels supplies the polynomial loss.

The constant in the exponent on $n$ is independent of $T'$.
\end{lem}

\begin{proof}
\textbf{Patterns.} Expand \eqref{pseudocal} in each block of $M_T$ and group summands by relabeling rows and columns. A pattern has circle vertices for distinct row labels and square vertices for distinct column labels. Each positive $\xi_{ui}$ is an edge of weight $\xi_{ui}$, carrying $\He_{\xi_{ui}}(H_{ui})$. The left and right sets $U,V$ of squares indicate the row and column of the moment matrix. For each assigned boundary subset $U$, let $e_U$ denote its coordinate vector in the monomial basis, and use the analogous notation for $V$. A pattern matrix sums the edge products times $e_U e_V^\top$ over injective assignments within each type. Degree at a vertex counts edge weights. A square's degree has parity $\one_U+\one_V$. Circles have even original degree at least four.

For original weight $e\ge1$ (this restricts attention to nonconstant Hermite graphs) and boundary size $b_0=|U|+|V|$, the scalar factor has magnitude at most
\[
               p^{-(b_0+e)/2}(C e)^{Ce}.
\]
Indeed $p^{-|I\cap J|}$ from reducing $v_Iv_J$ supplies the missing part of $p^{-b_0/2}$. Name the at most $2e$ incident vertices, and divide by their automorphism count to compensate any duplicate assignments. Isolated common boundary squares are summed as one unordered set, disjoint from the named labels. There are at most $(C(r+e))^{Ce}$ patterns including choices of block and common boundary size, by listing the $e$ edge occurrences and the boundary flags.

\textbf{Elimination.} If two degree-one squares belong only to the left boundary and meet the same circle $u$, remove them temporarily and fix all remaining labels. Call the remaining left set $J$. The restricted sum for the two removed labels is the part with distinct fresh $i,j$ of the coefficient vector of
\[
 v_Jg_u=\sum_{i\ne j}H_{ui}H_{uj}v_Jv_iv_j
             +p^{-1}\sum_i\He_2(H_{ui})v_J .
\]
The equality expands the row constraint and uses the scaled-sign equations for diagonal terms; the centered quadratic Hermite polynomial supplies their constant subtraction. The summation excludes the diagonal terms already represented by the centered quadratic Hermite polynomial.

This uses ordered labels, so there is no multiplicity ambiguity. Replace the restricted sum by minus all the other terms, recording the discarded full constraint vector times the remaining factors. For a pair on the right use the transposed operation. All recorded terms have a vector for $v_Jg_u$ on one side with $|J|\le r-2$ (this leaves two degrees for multiplying by the row constraint). Multiplication on that side by $M$ gives entries $L_{T'}(v_Iv_Jg_u)$ bounded by \eqref{gres}, since reducing $v_Iv_J$ only adds a factor at most one.

In a replacement, either at least one fresh position is identified with an existing square, or the two positions are identified with each other in the $\He_2$ term. Sum over all such equality patterns, retaining injection of the remaining distinct labels. If an unnamed common square is used, distinguish it and keep the remaining common set unordered. For two distinct chosen common labels retain their order. Each such sum is exactly the old sum with the chosen labels marked. Overlap with $J$ reduces $v_i^2$ to $p^{-1}$ and toggles left membership modulo two. On a repeated edge use the Hermite product rule
\[
 \He_a\He_b=\sum_{\ell=0}^{\min(a,b)}
       \binom a\ell\binom b\ell\ell!\,\He_{a+b-2\ell}.
\]
The equality is the Hermite product formula. The index starts with zero contractions and runs through every possible contraction count.
Each summand corresponds to a specified number of contractions between the two factors, with the displayed binomial and factorial multiplicity.

The two new weights are one each or a single two. Thus each step has coefficient and branching cost polynomial in $r+e$, never increases total edge weight or either boundary size, and preserves all the parity rules. Retain vertices even if their last edge disappears. It strictly reduces the total number of squares, since two are removed and at most one new label is created. More precisely, the number of \emph{named} squares decreases by at least one unless a common square is marked. For counting the depth, each removed endpoint carries a unit edge. At most $e/2$ steps can decrease total weight. During a run with no weight decrease the two endpoint edges must either be joined into weight two or attached to a previously named square or to a marked common square. An attachment to an isolated common square can create a new degree-one endpoint on the opposite side. The following count controls such steps as well.

Call a step a boundary reduction if it reduces $|U|+|V|$. Every time an untouched common square is marked, at least two boundary memberships are lost: if it absorbs one endpoint the common square loses that membership and the endpoint is removed, and if both coincide on it the two endpoints disappear. Initially all but at most $e$ boundary vertices are untouched common squares. To see that repeated marking cannot give arbitrarily many steps, observe that \emph{even if there are many such steps, each boundary reduction supplies a factor $p^{-1}$ in the coefficient}. We detail the counting below.

\textbf{Terminal norm.} Put $b=|U|+|V|$ at a terminal pattern, $l$ the number of elimination steps, and $h=(b_0-b)/2$. Each step that decreases boundary size by $2h'$ gains precisely $p^{-h'}$ from the multiplication rule, including the case of $\He_2$. In particular there are at most $h$ boundary-reducing steps and at most $2h$ new marks. Steps without boundary reduction decrease the number of named squares by at least one. Hence $l\le 2e+3h$ because each step consumes an original edge or one of the bounded number of boundary mergers and $h\le r$ because there are at most twice the relaxation level boundary vertices. The rescaled coefficient, after multiplying on both sides by $\Delta^{-1}$, is at most
\begin{equation}\label{patterncoeff}
           (C(r+e))^{C(e+h)}p^{-e/2-2h}.
\end{equation}
The same combinatorial prefactor bounds the number of branches with these parameters. If $s_0$ isolated internal squares have appeared, then $s_0\le h$ because every isolated paired square consumes a distinct lost boundary pair. Indeed each such square comes from a merged group whose original boundary memberships on each side have even parity. The group contains at least one removed endpoint, or an original internal square to which endpoints were attached. In either case it had at least two boundary memberships in total. A square never touched by a merge could not become isolated internally. Equivalently, grouping original squares by their final label, each group ending with zero boundary flags and losing an edge has lost at least two flags. This charges disjoint groups to $b_0-b$.

We explain the random matrix estimate used for each terminal pattern. Assign the remaining edges, as whole Hermite factors, in all ways to a row side or a column side. Give each square label $p$ choices and each circle $n$ choices. For such a split include the label in the sides assigned its incident edges, and include boundary labels on their prescribed sides as well. A vertex occurring on only one side costs the square root of its number of choices, one occurring on both sides costs one, and one on neither side costs its full number of choices. The $L^q$ operator norm of the pattern matrix is bounded by the maximum of these products times
\begin{equation}\label{loss}
          (C(r+e+q+\log n))^{C(e+h)} .
\end{equation}

Here is a derivation. Fix the unnamed common set. Summing over it afterwards costs at most $(r+1)^{C(e+h)}$ times the maximum block norm: the map from a subset to all its decompositions into a common part and at most $2e+2h$ named elements has that squared norm bound on either side. In taking random norms of the maximum, allow a moment $q'\ge q$ (this enlarged moment order absorbs the number of index subsets) of order $q+(r+e)\log n$ so the number of subsets costs a constant. Color the labels on each vertex side independently into as many colors as named vertices of that type, and insist on separate prescribed colors for them. Averaging and dividing by the success probability costs at most $(C(r+e))^{C(e+h)}$. The edge split is applied only after combining all Hermite factors on a common row--column pair. There is then one positive-weight edge per occupied pair. Repeated factors would not be independent, and a constant term created by contraction can make a vertex invisible. Count such vertices with their full label ranges before coloring the incident vertices. These ranges are upper bounds even with the injectivity restrictions. After coloring, the distinct edges involve disjoint independent families of centered entries.

Expose one such family $\{\He_b(g_i)\}$ at a time in a matrix sum $\sum_i\He_b(g_i)A_i$. In $L^{q'}$ operator norm the cost of replacing it by the larger norm of the horizontal and vertical concatenations of the $A_i$ is at most
$(C(b+q'+\log n))^{Cb}$, with an additional constant for choosing the side. Indeed symmetrize by an independent copy and condition on the absolute differences. The largest difference has $L^{q'}$ norm at most $(C(b+q'+\log n))^{Cb}$ by scalar Gaussian moments. For the remaining random signs use the rectangular matrix Khintchine bound \cite{tropp}, or compare signs to Gaussians by conditioning on Gaussian signs and applying Jensen. The Gaussian matrix series tail gives the factor $C\sqrt{q'+\log(\text{sum of matrix dimensions})}$, absorbed above since the dimensions throughout are at most $n^{C(r+e)}$. Iterating by conditioning gives the asserted maximum over edge splits, including at most $2^e$ choices. At the end the deterministic matrix has row and column indices consisting of the visible labels. They specify all labels on their respective sides because colors are separate. Its maximum row and column sums count the free choices on the opposite side, with invisible labels counted on both. The geometric mean of these two bounds is exactly the stated cost. This proves \eqref{loss}.

Measure the squared cost in base $p$. Apart from the $2s_0$ for invisible squares, let $t_u$ count degree-one squares of cost $\sqrt p$ incident to $u$. Squares of degree at least two with that cost can be charged one half per incident edge unit. Write $d'_u$ for the terminal degree at row vertex $u$. Thus the total charge for visible squares is at most $\sum_u(d'_u+t_u)/2$. If a circle has all its remaining edges assigned to one side then $t_u\le1$ by termination, and the circle costs at most $\nu$ in this squared logarithm. If it meets both sides, then $t_u\le2$ (because at termination a circle can meet at most one degree-one square of the counted kind on each side) and the circle costs zero. If it is invisible the cost is at most $2\nu$ and $d'_u=t_u=0$. Writing $d_u\ge4$ (because the second Hermite coefficient vanishes and odd degrees are absent) for its original degree, the three respective charges are at most
\[
       d_u/2+1/2+\nu,\qquad d_u/2+1,\qquad 2\nu .
\]
Let $\omega$ denote the positive margin in the next charge comparison. Each is at most $(1-\omega)d_u$ for $\omega=(3/2-\nu)/4>0$. Summing and taking a square root gives $p^{(1-\omega)e/2+s_0}$. Together with \eqref{patterncoeff} and $s_0\le h$ (by the preceding count of isolated paired squares), this leaves $p^{-\omega e/2-h}$ before the combinatorial factors. For sufficiently small $\kappa$ these factors are at most $p^{\omega e/4+h/2}$ for all sufficiently large $n$. Sum over $h$, blocks and patterns, decreasing $\gamma$ if necessary. The zero-weight original pattern gives the identity after rescaling. Symmetrizing the resulting matrix preserves the bounds.

Finally, the recorded constraint terms before rescaling have at most $O(T+r)$ vertex labels, with at most $O(T+r)$ steps and $O(T)$ remaining Gaussian degree. Expanding them entrywise costs at most $n^{C(T+r)}$ in number, coefficients and fixed Gaussian norms, by the same branch count and the Hermite formula. On the constraint side of the sandwich apply \eqref{gres}, and on the other side use the moment bound on $M$. H\"older's inequality with, for instance, exponents $12,12,12$ for those two factors and the remaining polynomial proves \eqref{sandwich}. Transposition makes no change.
\end{proof}

\subsection{Proof of Theorem~\ref{test}}
We give the parameter order to clarify how the degree remains linear. Take an accuracy exponent $B=100(K+10)$. Choose first $T=C_1r$ so that the tail $M_{T'}-M_T$ has $L^{12}$ Frobenius norm below $n^{-20Br}$ by \eqref{smalltail}. Next take $T'=C_2r\ge T$ (the equality chooses the higher truncation as a fixed multiple of the relaxation level; the inequality makes it contain the first truncation) sufficiently large for \eqref{sandwich} and \eqref{gres} to be below $n^{-20Br}$. Round truncations up to integers. Put $M=M_{T'}$. By the triangle inequality and H\"older,
\[
     \big\|\|M(M-N)M\|_{\F}\big\|_4\le n^{-10Br}.
\]
The inequality combines the higher-truncation tail with the recorded-constraint estimate by the triangle inequality and H\"older's inequality, using the chosen truncation depths.

For a unit eigenvector $w$ of $M$ with eigenvalue $\lambda<0$, if $N\succeq0$ then
\begin{equation}\label{negative}
  \big|w^\top M(M-N)Mw\big|
       =\lambda^2|\lambda-w^\top Nw|\ge|\lambda|^3 .
\end{equation}
The equality uses the eigenvector relation on both outer copies of the moment matrix. The inequality uses nonnegativity of the comparison matrix and negativity of the selected eigenvalue.

In particular no condition number for the nullspace of the constraints enters the test.

Write $a_e$ for the homogeneous Hermite layer of order $e$ in $L_{T'}(1)-1$. For each positive layer index $e$, choose the integer $q_e=\lceil C_3r/e\rceil$, which defines its trace-power parameter; choose $C_3$ sufficiently large after $C_1,C_2$. Define $\cP$ as the sum of the following nonnegative polynomials.
\begin{align*}
 & n^{4Br}\left(\fnorm{M(M-N)M}^2+
                \sum_{u,|I|\le2r-2} L_{T'}(g_uv_I)^2\right),\\
 & (2T'a_e)^{2q_e} \qquad (1\le e\le T'),\\
 & (4T)^{2q_e}\tr[(R_e R_e^\top)^{q_e}]
                    \qquad(1\le e\le T).
\end{align*}
The first degree restriction leaves room for each quadratic constraint. The next lower bound excludes the constant normalization layer. Its upper bound includes every layer in the higher truncation. The final lower bound excludes the identity comparison layer. Its upper bound includes every nonconstant comparison layer.

The first line has $L^2$ norm at most $n^{-5Br}$ by the preceding estimates. Each term on the second line has norm at most $(2T'p^{-\zeta e})^{2q_e}$ by \eqref{smalltail}. The norm of each last term is at most
$n^{2r}(4T p^{-\gamma e})^{2q_e}$ by \eqref{Rsmall}, since the dimension is at most $n^{2r}$. Choose $\kappa$ sufficiently small for $4T'\le p^{\min(\gamma,\zeta)/2}$ (by taking the relaxation-level exponent sufficiently small after fixing the truncation constants) and the moment bounds already used. These estimates give total $L^2$ norm at most $n^{-Kr}$, and $\max_e eq_e\le C_3r+T'$. Thus the degree is $O_K(r)$.

If $\cP\le1$, then $\|R_e\|_{\op}\le1/(4T)$ because its nonnegative trace-power term is at most one, so $N\succeq0$ by summing the operator norms of the comparison layers, and $\sum_{e\le T'} |a_e|\le1/2$ (the index bound includes every nonconstant normalization layer; the sum bound follows from their nonnegative powers in the failure polynomial), giving $L_{T'}(1)\in[1/2,3/2]$. The first line and \eqref{negative} give $\lambda_{\min}(M)\ge-n^{-2Br/3}$ by the accepted bound on the sandwiched error and the negative-eigenvalue cubic estimate. Add $n^{-Br/2}$ times the uniform scaled-sign functional, whose matrix is $\Delta^2\succeq p^{-r} I$ because the smallest diagonal weight in the reduced monomial basis is the highest-degree weight, and normalize the value at one. This gives positivity. Under $\max |H_{ui}|\le n^2$, the added functional changes the residuals by at most $O(n^6)n^{-Br/2}$ before normalization. This proves Theorem~\ref{test}.

\section{Conditional densities and the proof of Theorem~\ref{adapt}}\label{app:haar}
We return to the signed eigenframe and observation model of Section~\ref{sec:oracle}.
\subsection{Conditional comparison after the spectrum is revealed}
Let $\lambda$ denote an ordered spectral parameter. Let $\pi$ be the null spectral law, $H_n$ Haar probability on the orthogonal group, and let $\mu_\lambda$ be the following unnormalized measure on frames. Disintegrate the joint law of $(\Lambda,U)$ on $\mathcal{E}$ against $\pi(\dd\lambda)$, writing it as $\pi(\dd\lambda)\mu_\lambda(\dd U)$. The last Gaussian increments ensure absolute continuity. For an orthonormal basis $\phi_i$ in $L^2(H_n)$ of the restrictions of polynomials of degree at most $2k$ define
\[
   \Delta(\lambda)^2=
    \sum_i\left|\int\phi_i\,\dd(\mu_\lambda-H_n)\right|^2.
\]
This equality defines the conditional squared discrepancy by its coefficients in an orthonormal basis. The basis is finite because the angular polynomial degree is bounded.

Then
\begin{equation}\label{conditional}
       \|\Delta\|_{L^2(\pi)}\le\chi_D+e^{-b_0 d_*}.
\end{equation}
The inequality is Hilbert-space duality applied to the angular comparison, first for bounded spectral coefficient vectors and then by monotone convergence.

Indeed apply \eqref{angularineq} to all linear combinations with bounded measurable coefficients in $\lambda$, after averaging the signs. That averaging contracts the null $L^2$ norm and both measures are sign invariant. Duality, first with truncated coefficient vectors and then by monotone convergence, gives \eqref{conditional}. In particular for almost every spectrum \emph{all} polynomials $P$ of degree at most $2k$ in $U$ satisfy
\[
     \left|\int P\,\dd(\mu_\lambda-H_n)\right|
                      \le\Delta(\lambda)\|P\|_{L^2(H_n)}.
\]
The inequality is Cauchy--Schwarz in the finite vector of angular polynomial coefficients and the definition of the conditional discrepancy.

This simultaneous assertion is important because directions chosen from past observations need not have a finite range.

\subsection{Uniform density bounds for projections of a block}
We work at a fixed such $\lambda$ with $\|\lambda\|_\infty\le3$ (this spectral restriction bounds the coefficients of the conditional likelihood) and $\Delta(\lambda)\le1$ (this discrepancy restriction bounds the mass of the conditional frame measure). The discarded spectral mass under the null is at most $2e^{-cn}+\|\Delta\|_2^2$ by \eqref{normtail} and Markov. Fix any two orthonormal $m$-frames $R,S$ and put
\[
                   B=\sqrt n\,R^\top U S\in\R^{m\times m}.
\]
The equality defines the scaled rectangular block, and the stated matrix space specifies its dimensions.

Identify this space with $\R^{m^2}$ using the Frobenius inner product. Let $L$ be any map to $\R^m$ with orthonormal rows. We shall compare densities of $LB$ uniformly over $R,S,L$. The comparison uses a common smooth cutoff on $B$ supported in $\|B\|_{\F}<\sqrt n/3$ and equal to one in $\|B\|_{\F}\le\sqrt n/5$.

\smalltitle{Haar block and conditional density.}
Let $c_{n,m}$ be the positive normalizing constant. Under $H_n$ the density of the block in its interior is
\begin{equation}\label{haardens}
            h(B)=c_{n,m}\det(I-B^\top B/n)^{(n-2m-1)/2},
             \qquad B^\top B<nI .
\end{equation}
The equality specifies the Haar block density, derived below by successive spherical conditioning. The matrix inequality gives its support, since the block must be a contraction after normalization.

To see this, expose the first $m$ columns in a basis with the given frames first. Write $b_i$ for the previously exposed scaled columns and let $j$ be the current column index. For a uniform sphere vector in dimension $n-j+1$, let $z$ consist of its first $m$ coordinates. The conditional law of $b_j$ is that of $\sqrt n\,P^{1/2}z$, where $P=I-\sum_{i<j}b_i b_i^\top/n$. Indeed the projection of the remaining orthogonal complement into the specified $m$ coordinates has row Gram matrix $P$. The sphere density follows by Gaussian polar integration. The conditional density is proportional to $\det(P)^{-1/2}(1-b_j^\top P^{-1} b_j/n)^{(n-j-m-1)/2}$. The determinant lemma telescopes these factors to \eqref{haardens}.
\par

Under $\mu_\lambda$ the density is $h(B)$ times an average of the conditional likelihood over the Haar fiber with fixed $B$. This fiber is an orbit under left and right rotations fixing $R,S$, respectively. Indeed a left rotation aligns the lower parts of the specified columns since their Gram matrices agree. A right rotation then aligns the remaining columns. Haar averaging on that orbit gives a conditional probability kernel. In bases starting with $R,S$, a representative on the first $2m$ coordinates is
\[
        O(B)=\begin{pmatrix}
             B/\sqrt n &(I-BB^\top/n)^{1/2}\\
             (I-B^\top B/n)^{1/2}&-B^\top/\sqrt n
             \end{pmatrix},
\]
The equality defines an orthogonal completion of the prescribed block. The square roots are the positive matrix square roots, and direct block multiplication verifies orthogonality on the interior of the contraction domain.

The completion is extended by the identity on the remaining coordinates. The orbit average may thus be taken with rotations independent of $B$.

On $\mathcal{E}$, the intermediate matrix $X=Y_2$ has $\|X\|_{\op}\le3$ (because the intermediate rigidity ball lies inside this norm bound for large dimension) for large $n$. Conditional on it and the earlier randomness, $Y_4$ is $\alpha^2 X+\sqrt{1-\alpha^4}W'$. The GOE density is proportional to $\exp(-n\tr(W^2)/4)$. Expanding the translated square therefore gives the cross-term coefficient $nc_\rho$, where $c_\rho=\alpha^2/(2(1-\alpha^4))$. In each orbit component, let $D_1,D_2$ denote the symmetric matrices obtained from $X$ and $\operatorname{diag}(\lambda)$ by the chosen changes of basis and orbit rotations. Their operator norms are at most three. Dividing the conditional density by the GOE density shows that the block density under $\mu_\lambda$ is a positive mixture of
\begin{equation}\label{tilt}
      h(B)\exp\left(c_\rho n\tr(D_1 O(B)D_2 O(B)^\top)\right)
\end{equation}
All factors independent of $B$ are included in the mixing measure; the displayed expression contains its entire dependence on the observed block. This also gives a continuous version of the frame likelihood for every such spectrum. The Haar case itself uses zero tilt.

\smalltitle{A derivative bound independent of the block dimension.}
Write $f$ for either block density. For every real unit Frobenius direction $V$ and $1\le j\le k$ one has
\begin{equation}\label{localder}
 \int_{\|B\|_{\F}\le\sqrt n/3} |\partial_V^j f(B)|\,\dd B
                          \le (C\sqrt j)^j .
\end{equation}
The integration inequality restricts to the inner contraction domain where the density is analytic. The norm bound follows from Cauchy's formula along a complex line, a uniform bound on the logarithmic second derivative, and positive mixing.

For each component of \eqref{tilt}, continue its logarithm in the scalar $z$ along $B+zV$ using transpose without conjugation. On $\|B+zV\|_{\F}\le \sqrt n/2$ (this domain keeps the matrix square-root and logarithm series absolutely convergent) its complex second derivative has modulus at most $C_\rho$. Here are the dimension bounds. Expand the square roots and log determinant by their absolutely convergent series. In a term of degree $l$ each derivative replaces one normalized factor by $V/\sqrt n$ or its transpose. Two replacements in a trace cost at most $1/n$ by the Frobenius inequality and the remaining normalized factors have operator norm at most $1/2$. The $O(l^2)$ choices sum against the geometric decay. For the matrix root the same estimate holds in nuclear norm for two derivatives, and one derivative has Frobenius norm $O(1/\sqrt n)$. Undifferentiated $O(B)$ has bounded operator norm. This proves the claim after the outer factor $O(n)$ in both logarithms.

At real $B$ the first derivative of the logarithm is real. Integration in the imaginary direction therefore bounds the modulus at $B+zV$ by $\exp(C|\Im z|^2)$ times the value at $B+(\Re z)V$. Use Cauchy's integral formula at radius $\sqrt j$, integrate over the real ball, and translate the real part. The total real mass is at most two, since the constant polynomial gives $|\mu_\lambda(1)-1|\le\Delta(\lambda)$ by applying the conditional comparison to the constant polynomial. This gives $2j!j^{-j/2}e^{Cj}$ and proves \eqref{localder} by positive mixing.

Let $\psi$ be a real smooth scalar cutoff, to be specified by the following conditions. Choose the cutoff $\eta(B)=\psi(\|B\|_{\F}^2/n)$ with $0\le\psi\le1$ (nonnegativity preserves positive masses; the upper bound ensures that truncation can only remove mass), equal to one up to $1/25$ and zero from $1/9$ onwards, with $\|\psi^{(j)}\|_\infty\le(Ck)^j$ (by the repeated convolution construction described next) for $j\le k$. For example convolve a step at the midpoint with $k+2$ uniform densities of width $c/k$ for small $c$, then convolve once with a smooth probability density supported on $[-c,c]$. Choose $c$ so the full convolution stays within the transition interval. For the derivative of order $j$, differentiate $j$ distinct uniform factors. Each differentiated factor is a signed measure of total variation $2k/c$, and the final smooth convolution cannot increase the supremum bound. The chain rule gives $|\partial_V^j\eta|\le (C k^2/\sqrt n)^j\le1$ (the first bound is the chain rule and the derivative bound for the scalar cutoff; the second follows from the sufficiently small capped-degree exponent) for $1\le j\le k$, since the inner quadratic has first and second derivatives $O(n^{-1/2})$ and $O(n^{-1})$ on the transition region. We take the power $a_4$ smaller than $1/20$. Hence the same bound as \eqref{localder}, up to constants, holds on all space for $\eta f$. The removed mass is at most $e^{-c k\log n}$ under both measures. Indeed for each entry use the $2k$th moment and threshold $\sqrt n/(5m)$, then take a union bound. The null $4k$th moment to the power $1/(4k)$ is $O(\sqrt k)$ by the sphere law, and the comparison after \eqref{conditional} applies to its $2k$th power.

\smalltitle{Fourier comparison.}
Let $p_1,p_0$ be the projected densities under $\mu_\lambda,H_n$, both with cutoff $\eta$. For every unit $t\in\R^m$ we have the null moment bound
\begin{equation}\label{haarlin}
            \|\langle t,LB\rangle\|_{L^{4k}(H_n)}\le C\sqrt k
\end{equation}
The inequality follows by exposing Haar columns successively, multiplying their conditional Gaussian-type moment-generating-function bounds, and integrating the resulting tail.

Expose the Haar columns successively. Write $a_j$ for column $j$ of the reshaped coefficient matrix $L^\top t$, and let $z$ be real. The contribution from that column has conditional moment generating function bounded by $\exp(C z^2\|a_j\|^2)$. This follows from the even sphere moments in dimension $n-j+1$, since the projection onto the remaining subspace can only shorten the coefficient vector. Multiply these bounds using $\sum_j\|a_j\|^2=1$ because the reshaped coefficient vector has unit Frobenius norm and integrate the resulting Gaussian tail.

Let $y$ denote a point of the observation space and $\xi$ its Fourier variable, both in $\R^m$. Use Fourier transform $\int e^{i\langle \xi,y\rangle}p(y)\,\dd y$. Let $u$ be a small positive Fourier-radius fraction. For $\|\xi\|\le u\sqrt k$, with $u>0$ sufficiently small, the difference of the transforms has modulus at most
\begin{equation}\label{lowfourier}
                       2\Delta(\lambda)+C e^{-c_1 k}.
\end{equation}
This is the sum of the polynomial-comparison contribution and the Taylor remainder. The remainder is bounded by its degree-$2k$ nonnegative majorant, whose null second norm is exponentially small for the chosen radius.

First restore the removed mass. Taylor expand through degree $2k-1$. The remainder is bounded in absolute value by $|\langle\xi,LB\rangle|^{2k}/(2k)!$. Its null $L^2$ norm is at most $(Cu)^{2k}$ by \eqref{haarlin}. Its expectation under either measure is bounded by twice this quantity using the polynomial majorant and \eqref{conditional}. Consequently the Taylor polynomial has null $L^2$ norm at most two, and \eqref{conditional} proves \eqref{lowfourier}. Complex coefficients follow by the same Euclidean duality.

Let $v$ be a small positive derivative fraction. For $\|\xi\|>u\sqrt k$ integrate by parts $q=\lfloor v k\rfloor$ times in direction $L^\top\xi/\|\xi\|$. By \eqref{localder} with cutoff the bound for either transform is
\[
                    (C\sqrt q/\|\xi\|)^q.
\]
Choose $v>0$ (this leaves a positive linear number of derivatives) small enough that $C\sqrt v/u\le1/4$ (this choice makes the high-frequency derivative bound contract geometrically) and then $a<v/3$ (this makes the observation dimension smaller than the integration order). Write $\mathbb{B}_m(r)$ for the Euclidean ball of radius $r$ in the observation space. Polar integration bounds the high-frequency integral by $2\operatorname{vol}(\mathbb{B}_m(u\sqrt k))4^{-q}$, using $q>2m$ by the chosen observation fraction, for sufficiently large truncation order. Fourier inversion thus gives the uniform pointwise estimate
\begin{equation}\label{pointwise}
  \sup_y |p_1(y)-p_0(y)|
       \le (C\sqrt{k/m})^m\big(\Delta(\lambda)+e^{-c_2 k}\big).
\end{equation}
The inequality is Fourier inversion after integrating the low-frequency discrepancy and the high-frequency derivative bound; the power of the radius is the volume of the frequency ball.

All the estimates hold simultaneously for every pair of frames and every map $L$ as above. We use the continuous projection density given by integration on the affine fiber, which is continuous because the cutoff restricts us to a compact subset of the interior.

\subsection{Passing from fixed projections to adaptive observations}
Fix the spectrum and private randomness. We may pad a stopping rule by ignored observations to a fixed positive $m\le\lfloor ak\rfloor$, since $k$ is sufficiently large. The unpadded transcript is a measurable function of the padded one. We give the details of this step because a bound on total variation for every fixed query list alone would not control an adaptive observer.

At step $i$ augment the previous left and right frames by one unit vector each so that they contain the two requested vectors in their respective spans. Use a deterministic measurable orthonormal completion if no new vector is needed. In these coordinates the new query is a linear form in the leading $i$-by-$i$ block. Orthogonalize that form against the preceding ones, using the Frobenius metric and normalizing to unit length. In case of dependence expose any further orthogonal unit form in the leading block and ignore its value for purposes of the original algorithm. Thus we can simulate the transcript from $m$ normalized observations $y_i$ made on the scaled block. Their coefficient vectors are orthonormal and chosen as functions of earlier observations only. In particular after $y$ is specified, the final frames $R(y),S(y)$ and map $L(y)$ are fixed.

Under Haar measure the adaptively exposed full block has precisely the fixed block law \eqref{haardens}. Conditional on that block the remaining matrix has the Haar orbit law in the selected frames. To verify both assertions induct on $i$, revealing the entire leading block to the proof at each step. Given the preceding block, the orbit law is invariant under rotations fixing the previous frames. Those rotations can move the next two directions to any prescribed pair in the complements. The transition law of the enlarged block is therefore exactly the fixed-frame transition. Conditioning on its entries leaves the invariant orbit law for the enlarged frames by transitivity. This constructs a conditional kernel at each step, valid also for measurable choices from the smaller observed history. Weighting this construction by the alternative likelihood relative to Haar gives the adaptive full-block density at $B$ as the fixed-frame density evaluated with the frames selected along that history.

Finally the observation density with cutoff at $y$ is exactly the corresponding fixed-frame, fixed-map density $p_j(y)$ evaluated with $R(y),S(y),L(y)$. One way to see the absence of a Jacobian from the choices is to start with an $m$-by-$m$ matrix of independent standard Gaussians. Successive orthogonal observations give independent standard normals. Conditional on their values the residual is standard Gaussian in the orthogonal complement of their span, by induction using one-dimensional Gaussian conditioning. Reweighting by the adaptive block density with cutoff divided by the Gaussian density now integrates that density over precisely the affine fiber $L(y)B=y$ (this equation specifies the block fiber compatible with the transcript). On that fiber all preceding choices are fixed by induction. This proves the assertion for almost every $y$, with no regularity needed for the policy.

Let $M$ be a sufficiently large positive radius multiplier. We need only control the null probability outside $\mathbb{B}_m(M\sqrt k)$ for a sufficiently large absolute $M$. For completeness, \eqref{haardens} is bounded by twice the standard Gaussian block density for large $n$ here. Drop the normalizing constants. For eigenvalues $t_i$ of $B^\top B/n$ in $[0,1)$ the log ratio is
\[
 \tfrac12\sum_i\big[(n-2m-1)\log(1-t_i)+nt_i\big]\le C m^3/n
\]
The inequality follows by the quadratic upper bound for the logarithm and maximization over each squared singular value.

Use $\log(1-t)\le-t-t^2/2$ by the power series for the logarithm on the contraction interval. Under the Gaussian law the event $\|B\|_{\F}^2\le 10m^2$ (this event has the stated probability by Markov's inequality for the Gaussian Frobenius norm) has probability at least $9/10$, and the same expression is bounded below by $-C m^4/n$ there. These estimates imply the factor two after normalization. The Gaussian observation law is standard as proved above, so the null tail is at most $e^{-c_3 k}$.

The mass removed by the cutoff under the adaptive null is still at most $e^{-c k\log n}$ by the full-block identity. For any transcript event, bound the null probability minus the alternative probability from above by discarding the alternative outside the ball and replacing it by its cutoff submeasure inside. The error inside the ball is bounded by \eqref{pointwise} times its volume, hence by
\[
                 (C_M k/m)^m\big(\Delta(\lambda)+e^{-c_2 k}\big).
\]
Decrease $a$ so $a\log(C_M/a)<c_2/2$ (this choice lets the frequency-error exponent dominate the transcript-volume factor). Integrate against $\pi$, restore the discarded null spectra and use \eqref{conditional}. Since $k\le c d_*/\log n$ (by the assumed angular budget), the exponential error in \eqref{conditional} is absorbed. A one-sided bound for every event gives total variation between the original probability laws by taking complements. Randomized policies follow by averaging. This proves Theorem~\ref{adapt}.

\section{Choice of parameters}\label{app:parameters}
The proof uses fixed constants depending on the smoothing correlation, followed by sufficiently small positive exponents. We collect the coupled requirements and give a common order of choice. All small exponents are fixed before the dimension tends to infinity. Constants implicit in logarithmic factors are fixed before the logarithmic reserve used to contradict them.

\begin{center}
\small
\begin{tabular}{p{.20\textwidth}p{.39\textwidth}p{.31\textwidth}}
\hline
Stage & Coupled requirements & Order of choice\\\hline
Polynomial comparison & Tensor expansions and trace moments must remain in Lemma~\ref{tri}; smoothing must dominate angular dimension and exceptional-event leakage. & Fix the intermediate correlation, trace allowance, and leakage cutoff; choose the angular budget last.\\
Spectral closure & The truncation exponent is below one tenth of the comparison exponent; the capped exponent is below one hundredth of the truncation exponent and below one twentieth. & Decrease exponents in this order. The trace moment order then fits the rigidity slack.\\
Growing-degree moments & Two truncation depths and layer trace powers suppress residuals, while graph-counting losses stay below the strict dimension saving. & Fix accuracy and truncation constants first; decrease the level exponent last.\\
Polynomial sketch & Filter and level exponents fit the concentration and comparison ranges; their sum is below the comparison exponent. & Choose the filter exponent below every upstream ceiling, then choose the level exponent smaller still.\\
Exact degree four & The sample reserve absorbs logarithmic graph losses; the truncation and trace powers give fixed inverse-polynomial accuracy. & Fix the desired accuracy, choose truncation constants, then enlarge the sample reserve to absorb their fixed powers.\\
Degree-four obstruction & The basic dimension lies between powers $0.45$ and $1/2$ of ambient dimension; twice the logarithmic reserve exceeds the final norm-bound power. & Fix norm-bound powers, then choose the reserve. For power slack, choose dimension loss below $0.05$, then a smaller norm-loss exponent.\\\hline
\end{tabular}
\end{center}

These choices are compatible because every downstream exponent condition is a strict upper bound by an already positive quantity. After fixing the comparison exponent, choose a positive truncation exponent below one tenth of it; choose the capped exponent below one hundredth of that truncation exponent and one twentieth. The rigidity slack is one twentieth of the truncation exponent, so twice the capped exponent is smaller than that slack. The Gaussian mean-change cost has half the truncation exponent, while the chaos cutoff has the full exponent; its cost is therefore negligible compared with chaos-tail decay. The angular dimension cost has the capped exponent and is negligible for the same reason.

For the polynomial sketch, choose the filter exponent below one quarter of each relevant upstream ceiling, including the sketch-concentration and affine-plane level ceilings. Choose the final level exponent below that filter exponent and below one tenth. Their sum stays below the comparison ceiling; the last restriction permits the independent-sign positivity repair. In the raw case, decrease the level exponent below the spectral trace-test exponent as well. No lower bound prevents these decreases.

The auxiliary dimensions serve different constructions. The polynomial sketch uses the four-fifths power of ambient dimension, which admits a fixed constraint exponent strictly between one and three halves. The growing-degree spectral construction uses exponent two thirds plus positive slack, whose reciprocal is strictly below three halves. The exact degree-four construction uses square-root dimension with a positive logarithmic reserve, or with fixed positive exponent slack. The upper-bound construction instead divides square-root dimension by a logarithmic reserve. For any fixed reserve, this last dimension eventually exceeds power $0.45$, so it stays in the standing range of Lemma~\ref{lem:ppt}. No extension below that range is used.

For the power-slack upper bound, choose the positive dimension loss below both $0.05$ and three halves of the desired loss exponent. Choose the two-block norm-loss exponent smaller than this dimension loss. The basic dimension remains in the lemma's range, and the squared lower norm has strictly larger exponent than the upper norm. Its spectral loss is larger than the claimed loss, up to a fixed constant, because the dimension loss was chosen strictly below three halves of the target slack. This verifies the compatibility of the advertised choices.

\section*{AI Use Statement}
The authors used Google's Gemini 4 Neon and OpenAI's ChatGPT 6.3 Astra to assist with manuscript organization, exposition, literature searches, and technical review. ChatGPT also assisted in developing and checking extensions of the mathematical arguments.
\bibliographystyle{plain}
\bibliography{Gaussian_SOS_Transfer}

@inproceedings{hk,
  author={Jun-Ting Hsieh and Daniel M. Kane and Pravesh K. Kothari and Jerry Li and Sidhanth Mohanty and Stefan Tiegel},
  title={Rigorous Implications of the Low-Degree Heuristic},
  booktitle={Proceedings of the 58th Annual ACM Symposium on Theory of Computing},
  year={2026}, pages={1763--1770},
  doi={10.1145/3798129.3800883},
  eprint={2601.05850}, archivePrefix={arXiv}, url={https://arxiv.org/abs/2601.05850}
}

@misc{cl,
  author={Xuan Chen and Shuangping Li},
  title={Low-degree hardness rules out eigenvalue tests but not eigenvector tests},
  year={2026}, note={arXiv:2611.34728}, eprint={2611.34728}, archivePrefix={arXiv}, url={https://arxiv.org/abs/2611.34728}
}

@article{kb,
  author={Dmitriy Kunisky and Afonso S. Bandeira},
  title={A Tight Degree 4 Sum-of-Squares Lower Bound for the {Sherrington--Kirkpatrick} Hamiltonian},
  journal={Mathematical Programming}, volume={190}, number={1}, pages={721--759}, year={2021},
  doi={10.1007/s10107-020-01558-2}, url={https://arxiv.org/abs/1907.11686}
}

@inproceedings{mrx,
  author={Sidhanth Mohanty and Prasad Raghavendra and Jeff Xu},
  title={Lifting Sum-of-Squares Lower Bounds: Degree-2 to Degree-4},
  booktitle={Proceedings of the ACM Symposium on Theory of Computing}, year={2020},
  url={https://arxiv.org/abs/1911.01411}
}

@inproceedings{gj,
  author={Mrinalkanti Ghosh and Fernando Granha Jeronimo and Chris Jones and Aaron Potechin and Goutham Rajendran},
  title={Sum-of-Squares Lower Bounds for {Sherrington--Kirkpatrick} via Planted Affine Planes},
  booktitle={Proceedings of the IEEE Symposium on Foundations of Computer Science}, year={2020}, pages={954--965}, doi={10.1109/FOCS46700.2020.00093},
  url={https://arxiv.org/abs/2009.01874}
}

@misc{ngca,
  author={Ilias Diakonikolas and Sushrut Karmalkar and Shuo Pang and Aaron Potechin},
  title={Sum-of-squares lower bounds for Non-Gaussian Component Analysis},
  year={2024}, note={arXiv:2410.21426}, eprint={2410.21426}, archivePrefix={arXiv}, url={https://arxiv.org/abs/2410.21426}
}

@book{od,
  author={Ryan O'Donnell}, title={Analysis of Boolean Functions},
  publisher={Cambridge University Press}, year={2014}
}

@article{tropp,
  author={Joel A. Tropp}, title={An Introduction to Matrix Concentration Inequalities},
  journal={Foundations and Trends in Machine Learning}, volume={8}, number={1--2},
  pages={1--230}, year={2015}, doi={10.1561/2200000048},
  url={https://users.cms.caltech.edu/~jtropp/books/Tro14-Introduction-Matrix-FnTML-rev.pdf}
}

@book{blm,
  author={St{\'e}phane Boucheron and G{\'a}bor Lugosi and Pascal Massart},
  title={Concentration Inequalities: A Nonasymptotic Theory of Independence},
  publisher={Oxford University Press}, year={2013}
}

@article{lssy,
  author={Ji Oon Lee and Kevin Schnelli and Ben Stetler and Horng-Tzer Yau},
  title={Bulk Universality for Deformed Wigner Matrices},
  journal={Annals of Probability}, volume={44}, number={3}, pages={2349--2425}, year={2016},
  doi={10.1214/15-AOP1023}, url={https://arxiv.org/abs/1405.6634}
}

@article{eyy,
  author={L{\'a}szl{\'o} Erd{\H o}s and Horng-Tzer Yau and Jun Yin},
  title={Rigidity of Eigenvalues of Generalized Wigner Matrices},
  journal={Advances in Mathematics}, volume={229}, number={3}, pages={1435--1515}, year={2012},
  url={https://arxiv.org/abs/1007.4652}
}

@article{biane,
  author={Philippe Biane}, title={On the Free Convolution with a Semi-Circular Distribution},
  journal={Indiana University Mathematics Journal}, volume={46}, number={3}, pages={705--718}, year={1997}
}

@inproceedings{ms,
 author={Andrea Montanari and Subhabrata Sen},
 title={Semidefinite Programs on Sparse Random Graphs and Their Application to Community Detection},
 booktitle={Proceedings of the ACM Symposium on Theory of Computing},
 year={2016}, pages={814--827}, doi={10.1145/2897518.2897548},
 url={https://arxiv.org/abs/1504.05910}
}

@article{bhkkmp,
 author={Boaz Barak and Samuel Hopkins and Jonathan Kelner and Pravesh K. Kothari and Ankur Moitra and Aaron Potechin},
 title={A Nearly Tight Sum-of-Squares Lower Bound for the Planted Clique Problem},
 journal={SIAM Journal on Computing}, volume={48}, number={2}, pages={687--735}, year={2019},
 doi={10.1137/17M1138236}, url={https://arxiv.org/abs/1604.03084}
}

@inproceedings{jss,
 author={David Jekel and Juspreet Singh Sandhu and Jonathan Shi},
 title={Potential Hessian Ascent: The {Sherrington--Kirkpatrick} Model},
 booktitle={Proceedings of the ACM-SIAM Symposium on Discrete Algorithms},
 year={2025}, pages={5307--5387}, doi={10.1137/1.9781611978322.182},
 url={https://arxiv.org/abs/2408.02360}
}

@misc{ss,
 author={Juspreet Singh Sandhu and Jonathan Shi},
 title={Sum-of-Squares \& {Gaussian} Processes {I}: Certification},
 year={2024}, note={arXiv:2401.14383v3}, eprint={2401.14383}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/2401.14383v3}
}

@inproceedings{bbhksz,
 author={Boaz Barak and Fernando G. S. L. Brand{\~a}o and Aram W. Harrow and Jonathan Kelner and David Steurer and Yuan Zhou},
 title={Hypercontractivity, Sum-of-Squares Proofs, and Their Applications},
 booktitle={Proceedings of the ACM Symposium on Theory of Computing}, year={2012},
 url={https://arxiv.org/abs/1205.4484}
}

@misc{mw2026,
  author = {Theodor Misiakiewicz and Garrett G. Wen},
  title = {The sharp {SAT/UNSAT} phase transition in random ellipsoid fitting},
  year = {2026},
  eprint = {2608.10184},
  archivePrefix = {arXiv},
  note = {arXiv:2608.10184v1},
  url = {https://arxiv.org/abs/2608.10184}
}

@misc{ks,author={Koehler, Frederic and Sohn, Youngtak},title={Universality and Sharp Thresholds for Ellipsoid Fitting},year={2026},note={arXiv:2608.27372v1},url={https://arxiv.org/abs/2608.27372}}
\end{document}